\documentclass[runningheads,envcountsame,orivec,a4paper]{llncs}
\usepackage[a4paper,hmargin=25mm,vmargin=22mm]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[hidelinks,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Quantum CVP in Time 2\string^(0.57n + o(n))},
pdfauthor={Thijs Laarhoven},pdfsubject={Quantum algorithms for the closest vector problem},
pdfkeywords={CVP, lattices, discrete Gaussian sampling, quantum backtracking}}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Lam}{\Lambda}
\newcommand{\eps}{\varepsilon}
\newcommand{\T}{^{\mathsf T}}

\newcommand{\sg}{\Sigma}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\op}{\operatorname{op}}
\newcommand{\Vor}{\operatorname{Vor}}
\newcommand{\F}{\mathbb F}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\LL}{\mathcal L}
\begin{document}
\title{Quantum CVP in Time \texorpdfstring{$2^{0.57n + o(n)}$}{2\string^(0.57n + o(n))}}
\titlerunning{Quantum CVP in Time \texorpdfstring{$2^{0.57n + o(n)}$}{2\string^(0.57n + o(n))}}
\author{Thijs Laarhoven}
\authorrunning{T. Laarhoven}
\institute{15 December 2026}
\maketitle
\begin{abstract}
We give a bounded-error quantum algorithm for exact Euclidean CVP
on any rational lattice of rank $n$ and any rational target. Assuming the
Shapira--Weiss inequality $\mu(J)^2\le p/4$ for the covering radius
of every stable lattice $J$ of rank $p$, the running time is
$2^{.5699n+o(n)}$, including preprocessing. With the covering bound
proved here we obtain $2^{.57286n+o(n)}$ unconditionally.
The algorithm uses
$2^{n/2+o(n)}$ classical space and polynomial quantum workspace.
An optional variant needs coherent read access to only
$2^{.48n+o(n)}$ classical records at the same time bounds.

We estimate a change of metric from discrete Gaussian covariances.
Quantum backtracking then searches for a sum of samples on random
lattice cosets. A second moment argument handles tuples that use
the same random cosets, including tuples with no repeated labels.
To bound the number of complete candidates, we analyze the
transformed closest vector together with the Gaussian mass. The length estimate uses the closest-point inequality at two
successive midpoints. A spectral comparison lets each eigenvalue
of the precision matrix stop at its own threshold. A moving average
of the covariance controls the error in this comparison.
\end{abstract}
\noindent\hspace*{1cm}%
\begin{minipage}{\dimexpr\linewidth-2cm\relax}
\small
\textbf{AI disclosure.} AI systems, primarily \mbox{OpenAI ChatGPT 6.3 Astra},
carried out most of the work reported in this paper. This included developing
the proofs, deriving the numerical bounds, writing and running the verification
code, and drafting the manuscript. The author has not yet independently
verified all parts of this work.
\end{minipage}\par

\section{Introduction}
Given a rational lattice basis $B$ of rank $n$ and a rational target $t$,
the exact Euclidean closest vector problem (CVP) asks for $y_*\in L=B\Z^n$
minimizing $\norm{t-y_*}$. We allow ties and seek one minimizer. An input
can have directions of very different scales. For example, in
$\Z^{n-1}\oplus D\Z$ a target halfway between two layers has distance
at least $D/2$, although the error in each of the first $n-1$ coordinates
need never exceed $1/2$. A single Euclidean search radius can consequently
be a poor guide to the number of candidates.

A lattice $J$ is weakly stable if every nonzero sublattice has
covolume at least one in its span, and stable if in addition $\det J=1$.
Write $\mu(J)$ for its covering radius and $M(J)$ for the mean squared
distance to $J$ of a uniform point modulo $J$.

\begin{theorem}\label{main}
There is a quantum algorithm that solves exact Euclidean CVP for every
rational lattice basis of rank $n$ and every rational target with success
probability at least $2/3$. Its two parameter choices give the following
time bounds using the indicated estimates for stable lattices $J$ of
every rank $p\ge1$. We prove the first estimate here. The second row is conditional.
\[
 \begin{array}{l@{\qquad}c@{\qquad}c}
   &\text{Covering estimate}&\text{Quantum time}\\[3pt]
   \text{I. Second moment}&\mu(J)^2\le 0.25597683p&
      \boxed{\;2^{0.57286n+o(n)}\;}\\[6pt]
   \text{II. Shapira--Weiss}&\mu(J)^2\le p/4&
      \boxed{\;2^{0.5699n+o(n)}\;}
 \end{array}
\]
Both cases include preprocessing for one target and use $2^{n/2+o(n)}$
classical space, polynomial quantum workspace and read-only quantum
access to the completed tables. We suppress polynomial factors in the
input length. In the variant of Appendix~\ref{qramsmall}, at most
$2^{.48n+o(n)}$ classical records require coherent access.
\end{theorem}

\paragraph{Geometric inputs.}
Stability is needed only for auxiliary lattices. We use
\begin{equation}\label{eq:geom}
 M(J)\le Cp,\qquad \mu(J)^2\le\gamma p,
 \qquad C=.08532561,\quad \gamma_{\rm I}=3C,\quad \gamma_{\rm II}=1/4 .
\end{equation}
Appendix~\ref{transport} proves the mean bound for both cases.
Case I uses the inequality $\mu^2\le3M$ of Autissier~\cite[Lemma~2.2]{Au}
and Magazinov~\cite{Mag}. For the torus argument of Klartag,
Ordentlich and Weiss, fix $z$ and
take independent uniform classes $U,V$. The classes $U,V,z-U-V$ are
pairwise independent and uniform. Their shortest lifts have mean zero
by symmetry, so their sum represents $z$ with expected squared length
$3M$. Maximize over $z$ to obtain the bound.
Case II takes $\mu(J)^2\le p/4$ in every rank as a hypothesis.
Shapira and Weiss~\cite[Eq.~(1.5) and Corollary~5.1]{SW13} identified
this inequality for stable lattices as a sufficient condition for
Minkowski's conjecture on products of linear forms.

\subsection{Where the improvement comes from}
Fix a closest point $y_*$ and put $w=t-y_*$. The problem is to
generate a small set of candidates that includes a closest point.
For an invertible linear map $A$ and $a>0$, our search cost depends
on the sum
\begin{equation}\label{goal}
                 a\norm{Aw}^2+\log\sum_{v\in L}e^{-a\norm{Av}^2}.
\end{equation}
The first term controls how often a fixed answer occurs. The second
bounds the expected number of candidates. Making $A$ larger in any
direction pushes these terms in opposite directions.

We start from the covariance $\sg_L(b)$ of a centered discrete Gaussian
at precision $b$, and set $C_b=2b\sg_L(b)$. Its eigenvalues lie in $[0,1]$.
To give more weight to directions with large eigenvalues, we apply
a resolvent before integrating over $b$. For $0<r<1$ put
\begin{equation}\label{defH}
 f_r(t)=\frac{t}{1-(1-r)t},\qquad
 H_r=\int_0^\infty f_r(C_b)\dd b,\qquad
 c_r=\exp\left(2+\frac{2r\log r}{1-r}\right).
\end{equation}
The multiplier $f_r(t)/t$ increases from $1$ to $1/r$.
We use $A^{\mathsf T}A\simeq H_r/(\pi c_r)$. An inequality for
exponential moments, obtained by conditioning two samples on their sum
modulo $2L$, explains this choice of function. The same quadratic lower bound
can be used twice, once for each sample in a cross term. Its matrix
also enters the determinant at the next parity step. In the first
two steps we can vary the precision along a lattice filtration while
keeping the final metric fixed. The resulting lattice in the exact
normalized metric is weakly stable.

\paragraph{Why take two midpoints?}
If two points in a quotient lattice have the same parity, their midpoint
$Z$ and half-difference $U$ both lie in that lattice. The squared
distance identity splits the excess over the closest-point bound
into $\norm U^2$ and the remaining excess at $Z$. Given the original
parity and $U$, the parity of $Z$ is known. We can therefore pair
two independent draws from this conditional law and apply the same
identity once more. This explains the two precisions in the first
entropy estimate of Appendix~\ref{as:update}.

The second entropy estimate keeps the middle coordinates and outer
coordinates on a single lattice. This lets a negative term from
Poisson summation absorb a dual mass term that a blockwise bound
would charge separately. The shifted Gaussian inequality of Regev
and Stephens-Davidowitz~\cite[Theorem~2.1]{RS} also lets us include
the prefix for part of this estimate. All these pairings take place
in the proof. For sampling, the search uses the conditional product law
given the selected cosets. Appendix~\ref{match} quantifies the three
changes at a common parameter choice.

\paragraph{How the search uses the metric.}
We take $a=\pi x$ with $x$ just above $.50$.
The embedded lattice contains the desired vector $(Aw,1)$.
For a fixed tuple of labels, the probability of sum $z$ on the finest
lattice is within constant factors of $\Delta e^{-a\norm z^2}$.
The density parameter $\Delta$ is chosen using a guessed upper
bound $nB$ for $a\norm{Aw}^2$, up to additive $O(1)$. This makes
the expected number of hits grow with $n$. The logarithm of the
expected number of complete candidates is at most
$nB+\log\sum_{v\in L}e^{-a\norm{Av}^2}+o(n)$.
Thus we need a bound on~\eqref{goal} in which the first term can
be replaced by $nB$. A second moment argument shows that a hit
occurs with constant probability. Random cosets also keep the
expected number of surviving partial sums small at every level.

\begin{center}
\begin{tabular}{@{}llc@{}}
\hline
Operation & Method & Time exponent at most\\
\hline
Estimate the metric & Centered Gaussian samples & $.500$\\
Build the lists & Batch sampling, height rejection & $.5698$\\
Search internal levels & Quantum backtracking & $.5698$\\
Search complete tuples & Same backtracking call & $.57286$ or $.5699$\\
\hline
\end{tabular}
\end{center}
The last two rows refer to different parts of the same tree.
For the ordinary schedule, each list contains $2^{n/2+o(n)}$
entries. The list construction is charged in full, even for one target.
Only the backtracking step requires a quantum computer.

\paragraph{What fixes the exponent?}
Balancing list generation with the internal tree gives
$(1+(B+h(4x))/\log2)/3<.569704$ by~\eqref{listbalance}.
The larger exponent comes from complete sums. To see the scale
of the answer, write the resulting bound as
\begin{equation}\label{timeparts}
 T_{\rm sum}(x)=
 \underbrace{\frac{xE}{2\log2}}_{\text{length}}
 -\underbrace{\frac{\log x}{4\log2}}_{\text{normalization}}
 +\underbrace{\frac{\max\{P(x),S(x)\}}{2\log2}}_{\text{joint correction}}.
\end{equation}
Here $E$ bounds the constant part of the transformed length per
dimension and unit of $x$. Poisson summation supplies the middle
term. The last term accounts for the covariance profile and mass
together, using separate bounds on a lattice section and its
quotient. With the Shapira--Weiss bound and $x=.504942$,
the three contributions are approximately
$.315960+.246453+.007486$. Near the optimum, increasing $x$ lowers the total cost for the section and raises it for the quotient. Their intersection determines
the best $x$ with the other parameters fixed. We certify this in
Appendices~\ref{arith} and~\ref{match}. The simpler estimate already
gives $.57322$ and $.57026$. 

The improvement comes from changing the path along which we compare
two precision matrices. One eigenvalue may need a much smaller change
than another. Letting each eigenvalue stop as soon as it reaches its
destination improves the main term but weakens the error bound.
Appendix~\ref{match} controls this error by averaging the covariance
matrix at nearby precisions. This changes only the analysis of the
metric. The search uses the same lists and tree.
In case II, fixing $x=1/2$ would leave the section bound above
$.57001$ even after this refinement. This limitation concerns
the chosen estimates and parameters. It gives no lower bound for CVP.

The proof also explains several simple constants. A parity step
multiplies the loss already accumulated by four. In the quadratic
approximation, the cheapest way to distribute a small remaining
change across many steps is therefore to reduce it by a factor
of four per step. Appendix~\ref{sec:parity} sums the entire remaining tail with the limiting quadratic coefficient $3/4$.
The algorithm needs only the resulting metric, scale and time cap. It never constructs the stable factors or evaluates the mass in~\eqref{goal}.

\paragraph{Related work.}
Micciancio and Voulgaris~\cite{MV} solve exact CVP by computing the
facets of the Voronoi cell. Aggarwal, Dadush, Regev and
Stephens-Davidowitz~\cite{ADRS} developed discrete Gaussian sampling
algorithms for lattice problems. Aggarwal, Dadush and
Stephens-Davidowitz~\cite{ADS} use samples on the shifted lattice
$L-t$ to find clusters of near-closest vectors and obtain a classical
$2^{n+o(n)}$-time algorithm for exact CVP.

Here parity classes enter the analysis of the metric. The algorithm
embeds the target once and searches for a sum of samples on nested
superlattices by quantum backtracking~\cite{Mont}. The use of random
prime-index superlattices builds on ideas of Minki Hhan, Jiseung Kim,
Sunyeop Kim and Thijs Laarhoven. We use Jiseung Kim's idea of
recovering a sample at arbitrary width by filtering a batch on a
superlattice. Section~\ref{sampling} gives the reduction in full.
In the search we draw a separate random translate at each of nine
levels and reuse it throughout a list. Our second moment calculation
accounts for the resulting dependence even between tuples with disjoint
sets of labels.

\paragraph{Computational model.}
Sections~\ref{sampling} and~\ref{tree} state
the sampling and detection guarantees used in the proof.
A coherent read of a polynomial-bit record at a polynomial-bit address
costs polynomial time. We charge for building the tables and analyze
one target. We suppress polynomial input factors. All fixed decimal
parameters are exact rationals.

\paragraph{Input coordinates.}
It suffices to treat a nonsingular $n\times n$ rational basis. Indeed,
clear denominators of the input basis and target together, so all original
squared distances are integers. In a larger ambient space, project $t$
to the lattice span. Its basis coordinates are
$u=G^{-1}B^{\mathsf T}t$ with $G=B^{\mathsf T}B$. The omitted squared distance is constant. Approximate
$G$ by $B_0^{\mathsf T}B_0$ within relative error
$\epsilon=1/(8(1+\norm t^2))$ in positive semidefinite order, using a
rational $LDL^{\mathsf T}$ factorization and rational approximations to
the diagonal square roots. The basis $B_0$ is square and has polynomial
bit length. Use $t_0=B_0u$ as the new target. A minimizer in the
new metric increases the original squared
distance by at most $2\epsilon\norm t^2/(1-\epsilon)<1$, by comparison
with the zero lattice point. Integrality makes this an exact reduction. Clear the denominators of $B_0,t_0$ together. Below, the original metric means the Euclidean metric of this
square instance, before the change of metric by $A$.

\section{Gaussian estimates}\label{geom}

For a positive definite form $Q$ write $Q[x]=x\T Qx$ and
\[
 Z_J(Q)=\sum_{x\in J}e^{-Q[x]},\qquad G_J(Q)=\log Z_J(Q).
\]
Here $J$ has rank $p$, its dual is $J^*$, and $G_{\{0\}}=0$.
Scalar arguments denote multiples of the identity. Write $\sg_J(Q)$ for the covariance with these normalized weights and $C_J(a)=2a\sg_J(a)$ for $a>0$. We work in the span, and $\log$ denotes the natural logarithm. Poisson summation gives
\begin{equation}\label{ps}
 G_J(a)=\tfrac p2\log(\pi/a)-\log\det J+G_{J^*}(\pi^2/a),
 \qquad C_J(a)=I-C_{J^*}(\pi^2/a).
\end{equation}
The second identity follows by differentiating the shifted sum twice at zero. In fact, for
$z\in\operatorname{span}J$,
\[
 Z_{J+z}(a)=\frac{(\pi/a)^{p/2}}{\det J}
     \sum_{v\in J^*}e^{-\pi^2\norm v^2/a}\cos(2\pi\ip vz).
\] In particular $0\preceq C_J(a)\preceq I$. A shifted lattice has Gaussian mass at most the centered mass for every positive definite form.

\paragraph{Two covariance inequalities.}\label{gauss:cov}
We give the parity proof of the inequalities of Regev and
Stephens-Davidowitz~\cite[Theorem~2.1, Corollary~3.2 and Proposition~3.3]{RS}.
Fix $Q\succ0$ and write
\[
 F(h)=\sum_{x\in J}e^{-Q[x]+\ip hx},\qquad K(h)=\log F(h),\qquad
 A_c(h)=\sum_{z\in 2J+c}e^{(-Q[z]+\ip hz)/2}.
\]
All derivatives below converge locally uniformly by Gaussian decay.
The map $(x,y)\mapsto(x+y,x-y)$ bijects $J^2$ with the pairs
of lattice points in the same class modulo $2J$. Consequently
\[
 F(h)F(k)=\sum_{c\in J/2J}A_c(h+k)A_c(h-k),\qquad
 \sum_c A_c(h)^2=F(h)F(0).
\]
Cauchy--Schwarz gives
$2K(h)+2K(k)\le K(h+k)+K(h-k)+2K(0)$.
Equality holds at $k=0$, so differentiation twice there yields
$\nabla^2 K(h)\succeq\nabla^2 K(0)$. These Hessians are covariances.
Completing the square identifies the tilted law, up to translation,
with the Gaussian on $J-\tfrac12Q^{-1}h$. This proves that every shift
has covariance at least $\sg_J(Q)$.

For a centered sample $X$ put $U=\ip uX$ and $V=\ip vX$.
The function $t\mapsto u^{\mathsf T}\nabla^2K(tv)u$ has a minimum at
zero. Expanding its second derivative there, using symmetry, gives
\[
 0\le \E U^2 V^2-\E U^2\,\E V^2-2(\E UV)^2.
\]
In particular $\Cov(U^2,V^2)\ge0$ for every pair of linear forms.

\paragraph{Section and quotient.}
For a primitive section $D=J\cap W$ with $W=\operatorname{span}D$ and $Q_0=\Pi_{W^\perp}J$, conditioning on the projection to $W^\perp$ and using total covariance and the shift bound above gives
\begin{equation}\label{comparison}
 \sg_J(a)\succeq\sg_D(a)\quad\text{(extended by zero)},\qquad
 \Pi_{W^\perp}\sg_J(a)\Pi_{W^\perp}\preceq\sg_{Q_0}(a).
\end{equation}
The second inequality follows by applying the first to $J^*\cap W^\perp=Q_0^*$ and using~\eqref{ps}. If the form is block diagonal with scalar coefficient $a$ on $W^\perp$, the second inequality still holds. Transform the other block to make the form scalar, without changing the projected lattice.

\paragraph{Filtration.}
To obtain a refinement of the canonical filtration~\cite[Section~2]{RSD}, take a nonzero sublattice minimizing normalized covolume $(\det D)^{1/\dim D}$ and repeat in the orthogonal quotient. Existence follows from discreteness of exterior powers and primitivity from saturation. The resulting orthogonal factor spaces $E_i$ carry quotient lattices $\sigma_i J_i$ with $J_i$ stable of rank $p_i$. The scales are nondecreasing by minimality on lifting the next factor. The dual has the reversed flag with reciprocal scales and factors $J_i^*$. This follows by dualizing a block upper triangular basis. Dual stability follows from the complementary primitive section identity at covolume one. Weak stability passes to extensions. Indeed, for any sublattice $U$ of
$J$ and any section space $W$ as above,
\[
       \det U\ge \det(U\cap W)\,\det(\Pi_{W^\perp}U).
\]
Use determinant one for the zero lattice. The volume identity first
projects complementary generators orthogonally to $\operatorname{span}(U\cap W)$.
Further projection onto $W^\perp$ can only reduce the volume.
Consequently, after rescaling, consecutive equal-scale factors
can be merged into a single stable factor.

\subsection{The geometric bound used by the algorithm}
For the metric in~\eqref{defH} put $H(L)=H_r/(\pi c_r)$,
$K=H(L)^{1/2}L$ and
\[
 h(y)=\tfrac19
  \exp\left(-\tfrac94(y-1)-\tfrac{(y-1)^2}{30y}\right)
 \quad(y\ge1),\qquad h(y)=-\tfrac12\log y+h(1/y)\quad(0<y<1).
\]
Here is the sole geometric input to the search.
\begin{lemma}\label{geometryinterface}
Take $(r,x)$ as specified in Appendix~\ref{arith}, and let
$T=.57322$ in case I or $T=.57026$ in case II. In either case
$.50<x<.52$ and $0<r<1$. Every full-rank lattice $L$ admits
a number $\mathcal B\in(.40,.48)$ such that
\begin{align}
  \pi x H(L)[w]&\le n\mathcal B\quad(w\in\Vor(L)),\label{guarantee1}\\
  \mathcal B+G_K(\pi x)/n&<2T\log 2,\label{guarantee2}\\
  \det K&\ge1,\qquad G_K(\pi y)\le nh(y)\quad(y>0).\label{guarantee3}
\end{align}
Here $\Vor(L)$ is the closed Voronoi cell of zero.
\end{lemma}
The proof occupies the appendices. Appendix~\ref{match} gives the same lemma with the improved choices $(x_c,T)$ in Theorem~\ref{main}. Appendix~\ref{transport} proves
the second-moment and Laplace transform bounds.
Appendix~\ref{gaussianappendix} develops the parity inequality and proves
the mass bound for weakly stable lattices.
Appendix~\ref{sec:radius} bounds the length by a constant plus an
integral of a function of $C_b$. Appendix~\ref{joint} proves weak
stability of $K$ and bounds that same integral together with $G_K$.
Appendix~\ref{arith} collects the parameters and finishes the proof.
Keeping the integral in both estimates is important because separate
upper bounds can charge the same directions twice.

\section{Computing the metric}\label{sampling}

\paragraph{Sampling guarantees.}
Write $\rho_b(S)=\sum_{x\in S}\exp(-\pi\norm x^2/b^2)$
and let $D_{J,b}$ use these weights on $J$, normalized by $\rho_b(J)$.

\begin{lemma}[Discrete Gaussian sampling]\label{lem:sample}
For a nonsingular rational basis of rank $m$ and rational $b^2>0$,
the following two classical procedures use $2^{m/2+o(m)}$ expected
bit operations and at most that many bits of space on every run,
up to polynomial input factors.
\begin{itemize}
\item At any width, one sample has total variation error
$e^{-\Omega(m^3)}$ from $D_{J,b}$.
\item If $\rho_{\sqrt2/b}(J^*)<3/2$, a batch of
$\lceil2^{m/2}\rceil$ samples has joint error $e^{-\Omega(m^2)}$
from independent $D_{J,b}$ samples.
The cost bounds hold even if the dual mass condition fails.
\end{itemize}
\end{lemma}
The batch guarantee is the smooth sampling theorem of Aggarwal,
Dadush, Regev and Stephens-Davidowitz~\cite[Theorem~2]{ADRS}.
Appendix~\ref{bitbatch} states its precise form, treats bit complexity
and derives the first assertion by filtering batches. Neither procedure
needs to test the dual mass condition.

For an ideal sample $X$ put $z=\pi\norm X^2/b^2$. Poisson summation gives
$\E e^{z/2}=\rho_{\sqrt2b}(J)/\rho_b(J)\le2^{m/2}$.
Hence $\E z^4=O(m^4)$ by tail integration and $z>m^2$ has probability
$e^{-\Omega(m^2)}$. Below this threshold the rational inverse basis
gives a polynomial bit bound on the coefficients. Abort on exceeding
that bound, at an additional cost of $e^{-\Omega(m^2)}$ in error
even for a full batch.

\paragraph{Prime-index extensions.}
For $J=F\Z^m$ and prime $p$, take a uniform nonzero
$v\in\F_p^m$, normalize a nonzero coordinate to one and lift it
to one over $\Z$. Replacing that column of $F$ by $Fv/p$ gives
a basis of $\Gamma=J+\Z Fv/p$, with $[\Gamma:J]=p$. For $t>0$,
\begin{equation}\label{primebound}
 \E[\rho_{1/t}(\Gamma^*)-1]\le 2\rho_{1/t}(J^*)/p .
\end{equation}
Indeed, each vector of $J^*\setminus pJ^*$ survives one linear
equation with probability $(p^{m-1}-1)/(p^m-1)\le1/p$.
The nonzero mass on $pJ^*$ is at most $1/p$ of that on $J^*$,
by grouping multiples on each primitive ray in consecutive blocks
of $p$. On each ray the Gaussian weights decrease, so each block
has mass at least $p$ times the weight of its last point.

To attain a prescribed index up to a constant factor, round it up
to a power of two $R\ge2$ and test $m^2\log_2 R$ uniform integers
in $[R,2R)$ for primality~\cite{AKS}. By the prime number theorem
and Bertrand's postulate the density is $\Omega(1/\log R)$.
Allow $m^2$ rejection attempts per uniform digit modulo $p$
from the next power of two and $m^2$ trials for a nonzero vector.
The total failure probability is $e^{-\Omega(m^2)}$.

\begin{lemma}\label{compute}
Fix a rational $0<r<1$. Given a nonsingular rational basis $B$ of $L$,
one can construct a rational invertible $A$ satisfying
\[
 (1-O(n^{-3}))\frac{H_r}{\pi c_r}
 \preceq A\T A\preceq
 (1+O(n^{-3}))\frac{H_r}{\pi c_r}
\]
with probability $1-o(1)$ in classical time and space $2^{n/2+o(n)}$
up to polynomial input factors.
\end{lemma}
\begin{proof}
Put $H=H_r$, $C(a)=2a\sg_L(a)$ and $s=1-r$. Clearing denominators
lets us assume $L\subseteq\Z^n$, since scaling $L$ by $d$ scales
$H$ by $d^{-2}$. Multiply the output factor by $d$ on return.

\paragraph{A bound for individual samples.}
At precision $a$ let $X$ have Gaussian law $P$ on $L$.
For $x\in L$, the ratio $R=P(X-x)/P(X)$ satisfies
$\E XR=x$ and $\E R^2=e^{2a\norm x^2}$ by shifting by $2x$.
Thus $e^{-2a\norm x^2}xx\T\preceq\sg_L(a)$ by Cauchy--Schwarz.
Multiply by $2a$, integrate, and then sum over basis columns to get
\[
 xx\T\preceq2\norm x^4 H,\qquad
 H\succeq\ell_0 I,\qquad
 \ell_0=\Big(2\norm{B^{-1}}_F^2\sum_i\norm{b_i}^4\Big)^{-1}.
\]
Here $C(a)\preceq f_r(C(a))\preceq C(a)/r$.

\paragraph{Quadrature.}
Use $a_0=\pi\min(1,\ell_0)n^{-5}/4$, $a_{i+1}=\alpha a_i$,
$\alpha=1+n^{-5}$, stopping when $a_J\ge\pi n^2$.
There are polynomially many intervals. The lower tail is at most
$a_0I/r$. The upper tail is $o(n^{-5})H$, since
\[
 f_r(C(a))\preceq (4/r)a\E\norm X^4 H
 \preceq O_r(2^{n/2}a^{-1}e^{-a/4})H .
\]
Indeed $z=a\norm X^2$ is zero or at least $a$, so
$z^2\ll e^{z/2-a/4}$.

The covariance $\sg_L(a)$ decreases in matrix order by differentiation
and nonnegative covariance of squared linear forms (Section~\ref{geom}).
Thus on $[a_i,a_{i+1}]$ we have
$\alpha^{-1}C(a)\preceq C(a_i)\preceq\alpha C(a/\alpha)$.
The identity $f_r(T)=((I-sT)^{-1}-I)/s$ shows that $f_r$ preserves
order below $I/s$. Scaling $0\preceq T\preceq I$ by $\alpha^{\pm1}$
changes $f_r(T)$ by relative $O_r(n^{-5})$ on each eigenvalue.
Integrating the two comparisons and substituting $a/\alpha$
in the upper bound shows that the left endpoint sum approximates
$H$ to relative $O_r(n^{-5})$ in matrix order.

\paragraph{Estimation.}
At each $a=a_i$ estimate $T=C(a)$ by the average $\widehat T$ of
$N=\lceil n^{16}J^3\rceil$ independent copies of $2aXX\T$.
For analysis only, put $M=(I+aH^{-1})^{-1}$. The sample bound gives
\[
 \norm{2aM^{-1/2}XX\T M^{-1/2}}_F=2aM^{-1}[X]\le 2z+4z^2.
\]
Thus $\E\norm{M^{-1/2}(\widehat T-T)M^{-1/2}}_F^2=O(n^4/N)$.
By Markov's inequality and a union bound we have
$-\eps M\preceq\widehat T-T\preceq\eps M$ at all nodes with probability
$1-o(1)$, where $\eps=n^{-3}/J$.

For either ordering $(U,V)$ of $(T,\widehat T)$ put $\eta=r/2$.
Monotonicity gives $H\succeq\int_0^a2b\sg_L(a)\dd b=aT/2$.
Since $M\preceq I$ and $M\preceq H/a$,
$V+\eta M\preceq(1+\eps+\eta)I$ and $V+\eta M\preceq3H/a$
for large $n$. Thus $f_r(V+\eta M)\preceq O_r(1)H/a$.
The function $f_r$ is operator convex, since for positive $P$
each quadratic form $P^{-1}[x]=\sup_y(2\ip xy-P[y])$ is convex in $P$.
Consequently
\[
 f_r(U)\preceq f_r(V+\eps M)
 \preceq f_r(V)+(\eps/\eta)f_r(V+\eta M)
 \preceq f_r(V)+O_r(\eps)H/a.
\]
Weighting both inequalities by interval lengths and summing gives
relative error $O_r(n^{-3})$.

\paragraph{Implementation.}
The squared widths $\pi/a_i$ are rational. Apply the one-sample
guarantee independently, appending $\Z^{\lceil\log_2(e+1)\rceil}$
orthogonally for input bit length $e$ and discarding these coordinates.
This preserves the ideal marginal by independence. At the padded rank
$m=n+\lceil\log_2(e+1)\rceil$ the total error including bit cutoffs is
$\operatorname{poly}(n,e)e^{-\Omega(m^2)}=o(1)$.
A single timeout at $n$ times the upper bound on total expected
time costs $O(1/n)$ in failure probability and preserves the stated rate.

Use rational lengths $(a_{i+1}-a_i)/\pi$ and approximate $\pi$ in
$\widehat T$ and $c_r$ in the normalization to relative $O(n^{-5})$.
The eigenvalue comparison above applies since $\widehat T\preceq(1+\eps)I$.
Rational inversion, summation and $LDL^{\mathsf T}$ factorization
take polynomial time by the determinant bit bounds. Abort on failed
positive definiteness tests. Rounding the positive diagonal square
roots to relative $O(n^{-5})$ yields the rational factor.\qed
\end{proof}

\subsection{Embedding the target}
Use the rational $A$ of Lemma~\ref{compute} and put
\[
  N=n+1,\qquad
  \Lam=(AL\times\{0\})+\Z(At,1),\qquad w_0=(Aw,1)\in\Lam .
\]
For a sum $(z,1)\in\Lam$ we can recover $y=t-A^{-1}z\in L$ and
evaluate its distance in the input metric. Thus the change of metric
need only preserve the opportunity to find one fixed answer.

On the good event of Lemma~\ref{compute}, for every fixed $b>0$,
\begin{equation}\label{embeddedmass}
 G_\Lam(b)\le G_{AL}(b)+G_\Z(b)\le G_K(b)+O(1).
\end{equation}
The first inequality sums over the last coordinate, bounding each
shifted mass by its centered value. The second follows by matrix
comparison and $0\le-bG_K'(b)=\tr(C_K(b))/2\le n/2$, so the perturbation
of $G_K$ costs only $O(n^{-2})$. The bound is uniform for $b\ge\pi$ since $G_\Z(b)\le G_\Z(\pi)$.

\section{Searching lists on random cosets}\label{search}\label{shiftsearch}
Put $a=\pi x$, $s^2=1/x$. The search uses the following bounds for
a prescribed but unknown $w_0=(Aw,1)\in\Lam$, with $N=n+1$.
\begin{equation}\label{randominput}
\begin{gathered}
 .50\le x\le .52,\qquad .40\le B\le .48,\qquad
 a\norm{w_0}^2\le Bn+O(1),\qquad \det\Lam\ge e^{-O(1)},\\
 G_\Lam(\pi y)\le nh(y)+O(1)
 \qquad(y\ge1).
\end{gathered}
\end{equation}
The list construction and internal search levels admit the common
time exponent
\begin{equation}\label{listbalance}
 \tau_*=\frac{1}{3}\left(1+\frac{B+h(4x)}{\log 2}\right)
 \le\frac{1}{3}\left(1+\frac{.48+h(2)}{\log 2}\right)<.569704 .
\end{equation}
We use $\tau=.5698$ throughout the twelve-list construction. For any efficiently computable choice
$\tau_*\le\tau\le.57$ the search works with a known time exponent
$T$ satisfying
\begin{equation}\label{randomtime}
 T\ge\max\left\{\tau,\,
 \frac{B+G_\Lam(a)/n}{2\log 2}\right\}.
\end{equation}
The algorithm searches for a sum of twelve entries. Each of the
first nine lists is sampled on its own random coset, chosen once
for the entire list. Each entry then looks like a sample on the
same fine lattice, up to constant factors. For a pair of tuples
the shared cosets create dependencies even when no labels agree.
We analyze the difference and the midpoint on separate lattices.
Simple inequalities on suffix weights account for all overlaps.

\subsection{The extensions and the lists}
Take half the weight on the first list, halve the subsequent weights
and flatten the tail. With $\alpha=64/65$ the following weights sum
to one.
\[
 t_1=1/2,\qquad
 t_i=\alpha\,2^{-i}\quad(2\le i\le8),\qquad
 t_9=t_{10}=t_{11}=t_{12}=12\alpha\,2^{-12}.
\]
Define $\sigma=2\tau-B/\log 2$ and prescribe ten lattice levels,
\[
 d_i=t_i,\quad D_i=i/2+\sigma\quad(1\le i\le9),
 \qquad d_{10}=t_{12}/4,\quad D_{10}=6-B/\log 2 .
\]
As in Section~\ref{sampling}, take successive random prime-index
extensions $\Gamma_0=\Lam\subset\cdots\subset\Gamma_{10}$.
Choose the indices $p_i=[\Gamma_i:\Gamma_{i-1}]$ in advance with
\[
 p_1\asymp(\det\Lam)s^{-N}2^{D_1n},\qquad
 p_i\asymp2^{(D_i-D_{i-1})n}\quad(i>1).
\]
Here $\asymp$ allows constant factors independent of inputs, rank
and shifts. Thus $\Delta_i=\det(\Gamma_i)/s^N\asymp2^{-D_in}$.
Rounding logarithms to within one bit suffices, so even at $\tau=\tau_*$ we only need additive $O(1/n)$ precision in $\tau$. All indices
are at least $2^{.35n}$ for large $n$, since
$D_1-.5=\sigma\ge(2-.48/\log 2)/3>.43$ and
$D_{10}-D_9=3/2-2\tau\ge.36$.

With probability $1-e^{-\Omega(n)}$, simultaneously for
$r_i=s\sqrt{d_i}$,
\begin{equation}\label{randomsmooth}
 \rho_{1/r_i}(\Gamma_i^*)\le5/4,\qquad
 \rho_b(\Gamma_i+z)=(1\pm1/4)b^N/\det\Gamma_i
 \qquad(b\ge r_i,\ z\in\R^N).
\end{equation}
Indeed, for $0<d\le1/2$ apply~\eqref{primebound} successively
to $H_d(J)=\rho_{1/(s\sqrt d)}(J^*)$. By Poisson summation,
\begin{align}
 \E[H_d(\Gamma_i)-1]
 &\le \sum_{j=2}^i\frac{2^{i-j+1}}{p_j\cdots p_i}
       +\frac{2^iH_d(\Lam)}{p_1\cdots p_i}\notag\\
 &\le O\left(2^{-.35n}+
 \exp\{n(h(x/d)-D_i\log 2-\tfrac12\log d)\}\right)
 \label{dualaverage}
\end{align}
for each fixed $d$. At $d=d_i$ the exponent in parentheses is below
$-.04$. For $i\le9$ use $h(1)-.43\log2-\tfrac12\log\alpha$ as
an upper bound. For $i=10$ use $h(2)+.48-\tfrac12\log(3\alpha)$.
Markov's inequality and a union bound, then Poisson summation,
give~\eqref{randomsmooth}.

Write $e(i)=\min(i,10)$. Independently choose uniform
$h_i\in\Gamma_{10}/\Gamma_{e(i)}$ by taking independent uniform
digits in the successive prime quotients. Thus $h_i=0$ on the
last three lists. Conditional on the shifts, take
$M=2^{\lceil n/2+\sqrt n\rceil}$ independent labeled samples
per list, all lists independent. In list $i$ the probabilities on
$\Gamma_{e(i)}+h_i$ are proportional to $\exp(-a\norm z^2/t_i)$.
Keep duplicate entries.

\paragraph{Sampling a random coset.}
We use the height embedding of Aggarwal et al.~\cite[full version,
Sect.~5.4]{ADRS} with a random shift shared by an entire list.
The last three lists use the batch theorem directly since
$\min t_i=4d_{10}$. For $i\le9$ put $b=s\sqrt{t_i}$,
$r=b/\sqrt2$ and $c=2^{-\lceil(\tau-1/2)n+\sqrt n\rceil}$.
Apply the batch theorem at width $b$ in rank $N+1$ on
\[
 \widehat\Gamma=(\Gamma_i,0)+\Z(h_i,c).
\]
Over each $v\in\Gamma_i^*$ the last dual coordinate is
$(m-\ip v{h_i})/c$ for $m\in\Z$. On~\eqref{randomsmooth},
the contribution of $v\in\Gamma_{10}^*$ to the dual mass
at width $1/r$ is at most $(5/4)\rho_{c/r}(\Z)<1.26$ for
large $n$ since $r\ge r_{10}$.
For other $v$, the character $\ip v{h_i}\bmod 1$ is uniform
on a nontrivial cyclic subgroup of order $p\ge2^{.35n}$, since
$p$ divides $\prod_{j=i+1}^{10}p_j$. Its average fiber factor is
$\rho_{pc/r}(\Z)/p\le 1/p+c/r=O(c)$ by comparison with the integral.

\paragraph{Balancing the two costs.}
The expected contribution from these other fibers, averaged over
both the extensions and the shift before conditioning, is at most
$O(c)\E[H_{t_i/2}(\Gamma_i)-1]$. Write $a_i=2^it_i$. The exponential
term in~\eqref{dualaverage} has coefficient
\[
  (1/2-\sigma)\log2+h(2x/t_i)-\tfrac12\log a_i
 \le (1/2-\sigma)\log2+h(4x).
\]
Equality holds at $i=1$. At $i\ge2$ use
$h(4)-\frac12\log\alpha<h(2.08)$, as checked in \texttt{lists.py}.
Thus the expected contribution is $O(2^{-\sqrt n})$ provided
the exponential rate in this upper bound is nonpositive, i.e.,
\[
 \tau\ge 1-\sigma+h(4x)/\log2 .
\]
The internal search exponent below is $(\sigma+B/\log2)/2=\tau$.
Equating these two bounds gives~\eqref{listbalance}. The extra
$\sqrt n$ in the height exponent covers equality.
Markov's inequality and a union bound now give
$\rho_{1/r}(\widehat\Gamma^*)<3/2$ for all nine lists with
probability $1-o(1)$. Retain the first coordinates at height $c$.
They have the desired ideal law and acceptance probability
\[
 \frac{e^{-\pi c^2/b^2}\rho_b(\Gamma_i+h_i)}
      {\rho_b(\widehat\Gamma)}=\Omega(c)
\]
by~\eqref{randomsmooth}, $\det\widehat\Gamma=c\det\Gamma_i$,
Poisson summation and $.05<r<b<2$.

Use at most $2^{\lceil(\tau-1/2)n+3\sqrt n\rceil}$ independent batches
per list. Each good ideal batch has $2^{N/2+O(1)}$ entries, so a
binomial tail bound gives $M$ accepted samples except with probability
$o(1)$. The first $M$ successes of the uncapped ideal process
are independent given the shift. Discard batches as they are used,
apply the bit-length caps of Section~\ref{sampling} and impose a
single timeout at $n^2$ times the upper bound on total expected time.
The total failure probability, including bad shifts, timeouts
and the sum of all $e^{-\Omega(n^2)}$ implementation errors, is $o(1)$.
Thus the lists cost time $2^{\tau n+o(n)}$ and space $2^{n/2+o(n)}$.
In the rest of the proof we use ideal lists and average over
\emph{all} shifts, adding this coupling error only at the end.

\paragraph{Why take half first?}
For a first weight $t\le 1/2$ the rejection bound would contain
$g(t)=h(2x/t)-\frac12\log(2t)$ in place of $h(4x)$.
Here $tg'(t)=-zh'(z)-1/2$ with $z=2x/t\ge2$.
Since $zh(z)$ is decreasing there,
$-zh'(z)\le 3zh(z)\le6h(2)<1/2$.
Thus the largest first weight allowed by the simple suffix
inequalities also gives the smallest first-list bound.
The remaining weights make the rejection estimate smaller on the later shifted lists.
This identifies the optimum of the displayed estimates under
these suffix inequalities, without implying a lower bound for
the algorithm.
\subsection{One tuple}
Fix the extensions satisfying~\eqref{randomsmooth}. Use the kernel
$K_{i,t}(y)=\Delta_i t^{-N/2}\exp(-a\norm y^2/t)$.
On each coset, the conditional entry law is comparable to
$K_{e(i),t_i}$ by~\eqref{randomsmooth}. Since each
$y\in\Gamma_{10}$ belongs to the selected coset with probability
$\Delta_{10}/\Delta_{e(i)}$, a single entry has marginal law
comparable to $K_{10,t_i}$ on $\Gamma_{10}$. Different positions
of one tuple are independent.

Two kernels of weights $t,b$ supported on cosets of
$\Gamma_i,\Gamma_k$ with $i\le k$ convolve on their sum coset
to within constant factors of $K_{k,t+b}$ if $q=tb/(t+b)\ge d_i$.
Indeed, for fixed sum $y$, square completion leaves
$\norm{z-ty/(t+b)}^2/q$ on the first coset, so apply~\eqref{randomsmooth}.
Otherwise the upper bound holds with extra factor
$\max(1,d_i/q)^{N/2}$ by enlarging the width.
For one tuple all merges are on $\Gamma_{10}$ with
$q\ge(\min t_i)/2=2d_{10}$. Thus any nonempty subsum of total
weight $u$ has probabilities comparable to $K_{10,u}$ and the hit
probability satisfies
\[
 P=\Pr[\textstyle\sum_i X_i=w_0]\asymp\Delta_{10}e^{-a\norm{w_0}^2},
 \qquad M^{12}P\to\infty .
\]

Count only hits for which every nonempty proper subsum $Y$ of
weight $u$ satisfies
\begin{equation}\label{randomtest}
 a\norm Y^2\ge u^2a\norm{w_0}^2+u(1-u)N/2-n^{4/5}.
\end{equation}
Given a hit, the law of $Y$ is comparable by square completion to
a Gaussian on $\Gamma_{10}$ centered at $uw_0$ of weight $q=u(1-u)$.
With $\lambda=n^{-1/4}$, also $q/(1+\lambda q)>d_{10}$ for large $n$.
Completing the square once more gives
\[
 \E[e^{-\lambda a\norm Y^2}\mid\text{hit}]
 \le O(1)(1+\lambda q)^{-N/2}
 \exp\left(-\frac{\lambda u^2 a\norm{w_0}^2}{1+\lambda q}\right).
\]
The conditional probability of failure is therefore at most
$O(1)\exp(-\lambda n^{4/5}+O(n\lambda^2))=o(1)$ by Markov's
inequality. A union bound over the constant number of tests gives
counted probability $(1-o(1))P$. The algorithm need not run the tests.

\subsection{Two tuples}
Fix the entries at the shared labels. The remaining positions
$i_1<\cdots<i_r=\ell$ still have independent uniform shifts.
Let $u_j=\sum_{h=j}^r t_{i_h}$, $u=u_1$, $k=e(\ell)$,
$q_j=t_{i_j}u_{j+1}/u_j$ for $j<r$, and
\[
 F=\prod_{j<r}\max\left(1,\frac{d_{e(i_j)}}{2q_j}\right).
\]
If $P_1(y)$ is the probability that the remaining entries sum to
$y$ in one tuple and $P_2(y)$ the probability that both sums equal
$y$, then for $r\ge1$ and $y\in\Gamma_{10}$
\begin{equation}\label{randomsecond}
 P_1(y)\asymp K_{10,u}(y),\qquad
 P_2(y)\le O(1)F^{N/2}K_{k,2u}(0)K_{10,u/2}(y).
\end{equation}
For the second bound transform each remaining pair to its difference
$v=X_i-X_i'\in\Gamma_{e(i)}$ and midpoint
$z=(X_i+X_i')/2\in\Gamma_{10}+v/2$. These variables determine the
pair. The probability of the required coset is
$\Delta_{10}/\Delta_{e(i)}$. Multiplying by the two conditional
kernels at $z\pm v/2$ gives at most
$O(1)K_{e(i),2t_i}(v)K_{10,t_i/2}(z)$ by the parallelogram identity.
Fix differences summing to zero and convolve the midpoint kernels
backwards to $y$. Their cosets add to $\Gamma_{10}$ and every
$q_j/2\ge(\min t_i)/4=d_{10}$. The bound is uniform in the differences.
Now convolve the difference kernels backwards to zero. Their merge
weights $2q_j$ give exactly the inflation $F^{N/2}$.

\paragraph{All overlaps at once.}
Set $b_i=\sum_{h=i}^{12} t_h$. Then $b_{i+1}/b_i\ge1/2$ for
$i<12$, and $b_\ell/t_\ell\le4$ for $\ell\le9$ while
$b_\ell/t_\ell=13-\ell\le2^{12-\ell}$ otherwise.
Restoring omitted later positions only increases $u_{j+1}/u_j$.
Since $d_{e(i)}/(2t_i)\le 1/2$, telescoping gives
\[
 \frac Fu=\frac1{t_\ell}\prod_{j<r}
 \max\left(\frac{u_{j+1}}{u_j},\frac{d_{e(i_j)}}{2t_{i_j}}\right)
 \le\frac{b_\ell}{t_\ell}\,2^{\ell-r}
 \le 2^{12-r-(10-k)} .
\]
Each retained factor is at most $b_{i_j+1}/b_{i_j}$ and removing
the $\ell-r$ missing factors costs at most two per factor.
For disjoint tuples this gives $F=1$, hence $P_2(w_0)=O(P^2)$
even though the tuples share shifts.

For nonempty proper overlap put $y=w_0$ minus the shared sum.
A counted pair requires~\eqref{randomtest} for $y$. Using it
in~\eqref{randomsecond} gives
\[
 \frac{P_2(y)}{P_1(y)P}\le
 O(1)\frac{\Delta_k}{\Delta_{10}}(F/u)^{N/2}
 e^{a\norm{w_0}^2-a\norm y^2/u}
 \le 2^{n((12-r)/2-\Omega(1))}.
\]
Indeed $2(D_{10}-D_k)\le10-k$, using $\tau\ge1/2$ when $k<10$. The ordinary exponential contributes
at most $\exp(-(1-u)(.5-B)n+o(n))$. This gives strict slack because $u<1$ and $B\le.48$.
Averaging over the shared entries uses $\E P_1(y)=P$.
There are at most $M^{12+r}$ ordered pairs of this overlap type.
Thus if $Z$ counts labeled hits passing the tests, all nonempty
proper overlaps contribute $o((\E Z)^2)$ to $\E Z^2$. The diagonal
contributes $\E Z=o((\E Z)^2)$ and disjoint pairs contribute
$O((\E Z)^2)$. Cauchy--Schwarz gives $\Pr[Z>0]=\Omega(1)$.

\subsection{The implicit tree}\label{tree}\label{shifttree}
Choose entries in reverse order. The first two indices are free.
After choosing $m=3,\dots,12$ entries set $i=12-m$ and require
\[
 \sum_{j>i}X_j\in\Gamma_i-\sum_{j\le i}h_j .
\]
Every hit passes. Sort list $i+1$ by coset modulo $\Gamma_i$.
The partial sum and shifts determine the required coset.
Reversible binary search using fractional basis coordinates and
read-only quantum access finds the matching interval. Bisect it
recursively, terminating empty intervals immediately. The binary
tree has depth $O(\log M)$ per list and size polynomial in $n$
times the number of surviving prefixes, including the root.
Paths record the bisections, allowing parent and child operations
in polynomial time and workspace. Sorting preserves all prefix
and hit counts.

For $1\le i\le9$ condition on the suffix entries and the shifts
$h_j$ for $j<i$. For each tuple of labels before sorting, $h_i$
remains uniform, so membership has probability
$\Delta_{10}/\Delta_i$. Ignoring earlier tests, the expected
number of surviving prefixes at this depth is at most
\[
 M^{12-i}\Delta_{10}/\Delta_i
 =2^{(\sigma+B/\log 2)n+o(n)}
 =2^{2\tau n+o(n)} .
\]
The free levels cost $O(M^2)$ vertices. At the last level the
single-tuple law gives expected count
$O(1)M^{12}\Delta_{10} Z_\Lam(a)$. By~\eqref{randomtime} and
Markov's inequality the tree has size at most
$U=2^{\lceil2Tn+n^{3/4}\rceil}$ except with probability $o(1)$.
This and existence of a hit hold together with probability $\Omega(1)$.

At a complete tuple check for a sum $(z,1)\in\Lam$ and evaluate
the original squared distance of $t-A^{-1}z\in L$ exactly.
Montanaro's detection theorem~\cite[Theorem~1.1]{Mont} on a
binary tree of depth $D$ and size at most $U$ takes
$O(\sqrt{UD}\log(1/\varepsilon))$ calls to the predicate and
branching rule, with error at most $\varepsilon$ and polynomial
workspace in the depth. Use the same cap on every subtree.
Binary search on scaled integer distances up to the cost of zero,
then detection in successive subtrees, recovers a minimizing leaf
in polynomially many calls. Amplify each call to give total error
$o(1)$. Cap every trial, including incorrect guesses. Summing
operator norm errors over the time cap shows that polynomial
precision bits suffice. After $n$ independent trials the success
probability on a correct parameter guess is $1-o(1)$. Keep the best
verified candidate, with zero as a fallback.

\section{Putting the algorithm together}\label{params}
\begin{proof}[Proof of Theorem~\ref{main}]
Take the parameters from Lemma~\ref{geometryinterface}, using its refinement in Appendix~\ref{match} for the advertised times. First compute
$A$ using Lemma~\ref{compute} and embed the target. On the good
event, $\det\Lam=\det(AL)\ge e^{-O(1)}$ by~\eqref{guarantee3}.
Equations~\eqref{embeddedmass} and~\eqref{guarantee3} give the
mass estimates in~\eqref{randominput}.

For each multiple of $1/n$ in $[.40,.48]$ use it as $B$ and perform
the search of Section~\ref{search}. For large $n$ one such guess has
$\mathcal B\le B<\mathcal B+1/n$. For this guess
$a\norm{w_0}^2\le n\mathcal B+O(1)$ by~\eqref{guarantee1}, and
\[
 B+G_\Lam(a)/n\le\mathcal B+G_K(a)/n+O(1/n)<2T\log 2 .
\]
The last inequality uses the uniform strict slack certified in
Appendices~\ref{arith} and~\ref{match}. Thus~\eqref{randominput} and~\eqref{randomtime}
hold for this guess. With probability $1-o(1)$ we recover a closest
point. Verifying distances in the original metric makes all other
guesses harmless.

Classical preprocessing takes $2^{.5698n+o(n)}$ time, and backtracking
takes $2^{Tn+o(n)}$ time. At each trial we store a constant number
of lists of size $2^{n/2+o(n)}$, with polynomially many bits per
record. A polynomial number of guesses and repetitions preserves
the bounds. For the finitely many small ranks use~\cite{ADS},
which takes polynomial time in the input length at fixed rank,
with amplification if needed. The alternative table-size bound is
proved in Appendix~\ref{qramsmall}.\qed
\end{proof}

\clearpage
\appendix
\section{A second-moment bound for stable lattices}\label{transport}
We prove the mean bound used in both cases of Theorem~\ref{main}.
The Gaussian transport identity is due to Kipp and Milman.
The choice of matrix tests and normalization builds on ideas of
Klartag, Ordentlich and Weiss. We derive the identity, prove the
two estimates in the generality needed here and give a finite
certificate for the constant.

\begingroup
For a symmetric convex body $K=-K$ of positive volume define
$L_K=(\det\Cov(X))^{1/(2n)}/\vol(K)^{1/n}$, where $X$ is uniform
in $K$. We prove
\begin{equation}\label{tr:main}
 L_K^2\le\frac{\exp(2c-2)}{2\pi}<.08532561,\quad c=.6882982,
 \qquad M(J)\le .08532561n\quad(J\ \text{stable}).
\end{equation}
All notation in this appendix is local.
\subsection{Testing the transport identity}

Take an even probability measure $\nu$ of density $e^{-V}$ with $V$ smooth and
$0<\alpha I\preceq\nabla^2V\preceq\beta I<\infty$. Let $\mathcal T$ be the Brenier map from standard Gaussian measure $\gamma$ to $\nu$, and let $\tau=D\mathcal T$. Expectations unless specified are under $\gamma$. Both measures have finite second moments,
so Brenier's theorem~\cite{Bre} gives a transport that is unique
among gradients of convex functions up to null sets. The densities are smooth and strictly positive on
$\R^n$, with locally bounded reciprocals. Hence $\mathcal T$ is a smooth
diffeomorphism by~\cite[Theorem~1]{CF} for $n\ge2$ and by quantile
inversion for $n=1$. Uniqueness under reflection makes $\mathcal T$ odd,
so $\tau$ is even. Applying Caffarelli's contraction theorem~\cite{Caf}
in the form of~\cite[Theorem~1]{CP} to the forward and inverse maps gives
$\beta^{-1/2}I\preceq\tau\preceq\alpha^{-1/2}I$. For compactly supported smooth $f,g$ and the operator $\LL g=-\tr(\tau^{-1}\nabla^2g)+\langle\nabla V(\mathcal T),\nabla g\rangle$, the relevant identities are
\begin{align}
  I&=P+Q+\LL\tau,\qquad P=\tau(\nabla^2 V\circ \mathcal T)\tau\succeq0,\label{tr:identity}\\
  Q_{ij}&=\tr(\tau^{-1}\partial_i\tau\,\tau^{-1}\partial_j\tau),\qquad
 \E f\LL g=\E\ip{\nabla f}{\tau^{-1}\nabla g}.\nonumber
\end{align}
To see the identity, differentiate $\log\det\tau=V(\mathcal T)-\|x\|^2/2+\mathrm{const}$ twice. In entry $ij$ the two second derivatives are
\[
  \tr(\tau^{-1}\nabla^2\tau_{ij})-Q_{ij}
  =P_{ij}+\ip{\nabla V(\mathcal T)}{\nabla\tau_{ij}}-\delta_{ij}
\]
by symmetry of the derivatives of the convex potential. The matrix $Q$ is the Gram matrix of $\tau^{-1/2}(\partial_i\tau)\tau^{-1/2}$. The rows of $(\det\tau)\tau^{-1}$ are divergence free by cancellation of mixed partials in the cofactor expansion. Multiplying this matrix by $e^{-V(\mathcal T)}$ and using the change of variables gives $\LL g=-\rho^{-1}\operatorname{div}(\rho\tau^{-1}\nabla g)$ for the Gaussian density $\rho$.

Take a smooth cutoff $0\le\phi_R\le1$ equal to one on the radius-$R$ ball, supported on the radius-$2R$ ball, with $\|\nabla\phi_R\|\le C/R$. Test the identity with $\phi_R^2\tau$ and drop the two nonnegative traces against $P,Q$. Writing $|\cdot|_{\tau^{-1}}$ for the norm on gradient indices and summing squared norms over matrix entries, we obtain by Cauchy--Schwarz
\[
 J_R=\E\phi_R^2 |\nabla\tau|_{\tau^{-1}}^2
 \le\E\tr\tau+2\sqrt{J_R}\big(\E\|\tau\|_{\HS}^2 |\nabla\phi_R|_{\tau^{-1}}^2\big)^{1/2}.
\]
The spectral bounds give a uniform bound on $J_R$ for $R\ge1$, so $\nabla\tau$ is square-integrable by Fatou's lemma. Thus a $C^1$ function of $\tau$ can be used as a matrix test in~\eqref{tr:identity}. Indeed the function and its matrix derivative are bounded on this compact spectral range. Inserting a cutoff equal to one on the radius-$R$ ball, supported on the radius-$2R$ ball and with gradient $O(1/R)$, the term differentiating the cutoff tends to zero by Cauchy--Schwarz. For the remaining terms, $P$ is bounded,
$\|Q\|_{\HS}\le C\|\nabla\tau\|_{\HS}^2$ and
$\|\nabla g(\tau)\|_{\HS}\le C_g\|\nabla\tau\|_{\HS}$ for the test function
$g$. These bounds give integrable majorants. The integration by parts
identity needs only the test to be compactly supported, since we can
localize the other factor on a neighbourhood of its support.

The test of Klartag, Ordentlich and Weiss with
$h(t)=a\log t+bt$, $a,b\ge0$, gives
$\theta(t)=a^2+abt+b^2t^2/3$.

\begin{lemma}\label{tr:test}
Let $h:(0,\infty)\to\R$ be $C^1$ with $th'(t)$ nonnegative and nondecreasing. Define
\[
       \theta(t)=\frac1t\int_0^t x^2 h'(x)^2\,dx.
\]
With the Hilbert--Schmidt norm and squared norms summed over derivative directions,
\[
 2\E\|h(\tau)-\E h(\tau)\|_{\HS}^2
       \le \E\|\nabla h(\tau)\|_{\HS}^2
       \le \E\tr\theta(\tau).
\]
\end{lemma}
\begin{proof}
The first bound is the Gaussian Poincar\'e inequality for even functions. In the orthonormal Hermite expansion, the gradient energy of a scalar function is $\sum_{j\ge1}j\|f_j\|_2^2$ for the degree-$j$ components $f_j$, by the Hermite derivative formula and Parseval. Apply this entrywise to $h(\tau)$, whose degree-one part vanishes. For the second, put $F(t)=t\theta(t)$. It is convex by hypothesis. For a function $g$ use $g[x,y]=(g(x)-g(y))/(x-y)$ with the derivative at coincident arguments. By the integral Cauchy--Schwarz inequality, using the factors $t h'(t)$ and $1/t$ on the interval between $x$ and $y$,
\begin{equation}\label{tr:div}
                       h[x,y]^2\le\frac{F[x,y]}{xy}.
\end{equation}
At a fixed point use orthonormal coordinates diagonalizing $\tau$, with eigenvalues $\lambda_i$, and write $C_{ijk}=\partial_k\tau_{ij}$. This tensor is symmetric since $\mathcal T$ is a gradient. For a $C^1$ scalar function $g$ one has $\partial_k g(\tau)_{ij}=g[\lambda_i,\lambda_j]C_{ijk}$, by the product rule for polynomials and $C^1$ approximation on the spectral interval. The integrand on the middle side of the lemma is therefore a sum of $C_{ijk}^2$ times $h[x,y]^2$, where $(x,y,z)=(\lambda_i,\lambda_j,\lambda_k)$.

Test~\eqref{tr:identity} by $\theta(\tau)$ and drop the nonnegative trace against $P$. The right side in the lemma is at least the expectation of the sum of $C_{ijk}^2$ times
\[
             \frac{\theta(z)}{xy}+\frac{\theta[x,y]}{z}.
\]
It suffices by symmetry to compare the cyclic sums of these coefficients and those in~\eqref{tr:div}. For three distinct positive arguments, interpolate $F$ at $x,y,z$
by a quadratic. The constant and linear terms cancel on the left,
and its quadratic coefficient is the second divided difference. This gives
\[
 \begin{aligned}
 &xyz\sum_{\rm cyc}\left(\frac{\theta(z)}{xy}
       +\frac{\theta[x,y]}{z}-\frac{F[x,y]}{xy}\right)\\
 &\qquad=(x^2+y^2+z^2-xy-yz-zx)\frac{F[x,y]-F[y,z]}{x-z}.
 \end{aligned}
\]
This is nonnegative by convexity. The left side is continuous, so repeated eigenvalues cause no difficulty.\qed
\end{proof}

\subsection{The choice of position}

We choose a linear image in which the matrix average of the test
function vanishes.

\begin{lemma}\label{tr:norm}
Suppose $g$ is continuous on the positive half-line and there are constants $p,q,r>0$ with
\[
       p\log t-r\le g(t)\le p\log t+r+qt\qquad(t>0).
\]
Some invertible linear image of $\nu$ has $\E g(\tau)=0$ for its Gaussian transport.
\end{lemma}
\begin{proof}
For $A\succ0$ write $\mathcal T_A,\tau_A$ for the corresponding transport and derivative to $A_\#\nu$ and put $G(A)=\E g(\tau_A)$. On a compact interval $\delta I\preceq A\preceq N I$ all spectra of $\tau_A$ lie in $[\delta/\sqrt\beta,N/\sqrt\alpha]$. If $A_j\to A$, the maps converge locally uniformly by oddness, the common Lipschitz bound and uniqueness of the gradient transport. In detail, any locally uniform subsequential limit is a gradient of a convex function by integrating along line segments and sends $\gamma$ to $A_\#\nu$. The derivatives thus converge weakly in $L^2(\gamma)$ by distributional convergence and boundedness. Also $\E\log\det\tau_{A_j}\to\E\log\det\tau_A$ by change of variables, since target entropy changes by $\log\det A$. For $0\prec X\preceq b I$ and symmetric $Y$, the negative second differential of $\log\det X$ in direction $Y$ is $\tr(X^{-1}Y X^{-1}Y)\ge b^{-2}\|Y\|_{\HS}^2$. The tangent plane at $\tau_A$ therefore bounds $\log\det\tau_{A_j}$ from above with a quadratic remainder of size at least $\alpha\|\tau_{A_j}-\tau_A\|_{\HS}^2/(2N^2)$. After integration the linear term tends to zero by weak convergence, so convergence is strong in $L^2$. The continuous functional calculus is bounded
and uniformly continuous on this compact set of matrices, proving
continuity of $G$.

For a unit eigenvector $u$ of $A$ with eigenvalue $a$, Gaussian integration by parts gives
\[
   \E u^{\mathsf T}\tau_Au\le a\left(\int\|x\|^2\,d\nu(x)\right)^{1/2}.
\]
Indeed the left side is $\E\ip{Z}{u}\ip{\mathcal T_A(Z)}{u}$ for $Z\sim\gamma$. Integration by parts with the inverse map under $A_\#\nu$ gives
\[
 \E u^{\mathsf T}\tau_A^{-1}u
     =a^{-1}\E\big[\ip{Z}{u}\,\partial_u V(A^{-1}\mathcal T_A(Z))\big]
     \le\sqrt\beta/a
\]
since $\int(\partial_u V)^2\,d\nu=\int\partial_{uu}V\,d\nu\le\beta$. The bounds on the Hessian and transports justify these integrations by Gaussian tails. Jensen applied to the spectral measures in direction $u$ and then to expectation shows that $u^{\mathsf T}G(A)u$ is positive for $a=N$ sufficiently large and negative for $a=\delta$ sufficiently small. In fact, writing $m_2^2=\int\|x\|^2\,d\nu(x)$ and using $\log t=-\log(1/t)$ gives
\[
  p\log(a/\sqrt\beta)-r\ \le\ u^{\mathsf T}G(A)u\ \le\
  p\log(a m_2)+r+qa m_2.
\]

Take a Brouwer fixed point of the map projecting $A-G(A)$ in Hilbert--Schmidt distance onto the compact convex matrix interval. At a fixed point $\tr(G(A)(B-A))\ge0$ for all $B$ in this interval. Choosing $B-A$ a small inward multiple of $uu^{\mathsf T}$ excludes both boundary cases. Thus the fixed point is interior and $G(A)=0$.\qed
\end{proof}

\subsection{Directional means and the covariance bound}
We retain the mean derivative in each eigendirection. The following argument and the certificate
in Section~\ref{cert} give the required constant directly.
Put $\ell=.074263$, $c=.6882982$ and $g(t)=h(t)+\ell(t-1)$.

\begin{lemma}\label{tr:scalar}
There is a function $h$ satisfying Lemma~\ref{tr:test}, logarithmic
with positive coefficient near zero and affine with positive slope
near infinity, with the following property. For every $m>0$ there
exist $a,d\in\R$ and $p>0$ such that for every $t>0$
\begin{equation}\label{tr:F}
\begin{aligned}
 F_m(t)={}&c+\log t-\theta(t)+2h(t)^2-2\ell^2(m-1)^2\\
 &+a(t-m)+d g(t)-p(2m^2+t^2)/6+\tfrac12\log p>0.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}[\eqref{tr:main} given Lemma~\ref{tr:scalar}]
The growth of $g$ allows us to apply Lemma~\ref{tr:norm}. Choose
the position with $\E g(\tau)=0$, so $\E h(\tau)=\ell(I-\E\tau)$.
Use an orthonormal eigenbasis $e_i$ of $\E\tau$, with eigenvalues
$m_i$, and probability measures $\omega_i$ given by
$\int f(t)\,d\omega_i(t)=\E\ip{f(\tau)e_i}{e_i}$. These measures
satisfy $\int t\,d\omega_i(t)=m_i$ and $\int g\,d\omega_i=0$.

Write $D=\Cov(\nu)$ in this basis. For standard Gaussian $Z$ the
linear part of $\ip{\mathcal T(Z)}{e_i}$ is $m_i\ip Z{e_i}$ by
Gaussian integration by parts. The remainder is odd with all Hermite
degrees at least three. Bounding its variance by one third of its
gradient energy gives
\[
 D_{ii}\le m_i^2+\tfrac13\left(\int t^2\,d\omega_i(t)-m_i^2\right).
\]
Choose $a_i,d_i,p_i$ from Lemma~\ref{tr:scalar} for $m_i$. Integrate
\eqref{tr:F} against $\omega_i$ and sum over $i$. The terms with
$a_i,d_i$ vanish, and the total of the terms with $h,\ell^2,\theta$
is $2\E\|h(\tau)-\E h(\tau)\|_{\HS}^2-\E\tr\theta(\tau)\le0$ by
Lemma~\ref{tr:test}. Consequently
\[
 cn+\E\log\det\tau
 \ge \tfrac12\sum_i(p_iD_{ii}-\log p_i)
 \ge \tfrac12(n+\log\det D),
\]
using $u\ge1+\log u$ with $u=p_iD_{ii}$ and Hadamard's inequality.
Writing $\mathcal H(\nu)$ for differential entropy, substitution of $\mathcal H(\nu)=\tfrac n2\log(2\pi e)+\E\log\det\tau$ yields
\[
     \mathcal H(\nu)-\tfrac12\log\det\Cov(\nu)
          \ge n\left(\tfrac12\log(2\pi)+1-c\right).
\]

Both $\mathcal H(\nu)$ and $\tfrac12\log\det\Cov(\nu)$ change by $\log|\det A|$ under an invertible linear map $A$, so the bound holds in the original position.

For $K=-K$, convolve the uniform density on $K$ with $N(0,\epsilon I)$, multiply by $e^{-\epsilon\|x\|^2/2}$ and normalize. The negative log density has Hessian between $\epsilon I$ and $(\epsilon+\epsilon^{-1})I$ by Pr\'ekopa's theorem for convolution~\cite[Proposition~3.5]{SaW} and the identity
\[
 -\nabla^2\log(f_K*\varphi_\epsilon)(x)
  =\epsilon^{-1}I-\epsilon^{-2}\Cov(X\mid X+G=x),
\]
where $X$ has the uniform density $f_K$ on $K$, and $G$ is independent with density $\varphi_\epsilon$ of $N(0,\epsilon I)$. The identity follows by differentiating twice under the integral. The second moments and entropies converge by dominated convergence, since boundedness of $K$ gives a common Gaussian tail for $0<\epsilon\le1$, the normalizers tend to one, and $|t\log t|\le C\sqrt t$ on bounded intervals. The limiting entropy is $\log\vol K$. Thus $\log L_K\le c-1-\frac12\log(2\pi)$, giving the body estimate in~\eqref{tr:main}.

For the lattice conclusion we recall the argument of~\cite[Theorem 6.7]{RSD}. Use induction on rank and choose a stable maximizer of $M$ by Mahler's criterion~\cite{Mah}, closedness of the covolume conditions and continuity of nearest-distance integrals. If there is a primitive proper nonzero sublattice of covolume one, the corresponding section and orthogonal quotient are stable by multiplicativity of covolumes. Round in the quotient and then in the section. Given the quotient, the remaining class is uniform modulo the section. Orthogonality therefore bounds $M$ by the sum of the two moments, and induction gives the result. If every proper nonzero section has covolume greater than one, small unimodular deformations remain stable by discreteness of the exterior powers. For a traceless symmetric $D$ and a fixed bounded fundamental
region $F$ of $L$, change variables to write
\[
  M(e^{tD/2}L)=\int_F\min_{v\in L}(x-v)^{\mathsf T}e^{tD}(x-v)\dd x .
\]
For $|t|\le1$ the forms are uniformly comparable to the identity, so
only finitely many $v$ can minimize on $F$. This gives a uniform bound
on difference quotients. The minimizer at zero is unique almost
everywhere. By dominated convergence the derivative at zero equals
$\tr(D\Cov(X))$, with $X$ uniform on the symmetric Voronoi cell.
It vanishes by maximality for every such $D$. Thus the cell is isotropic and $M=n L_{\operatorname{Vor}(L)}^2$. This applies also in rank one.\qed
\end{proof}

\subsection{A finite certificate for Lemma~\ref{tr:scalar}}\label{cert}
\begin{proof}
Put $u=\log t$, $H(u)=h(e^u)$, $H(0)=.049718$ and $b=H'$.
Interpolate $b$ linearly between successive knots in the table,
with abscissae in increasing order across rows.
\[
\begin{array}{c|l}
 u&10^6 b(u)\\\hline
 -8,-7,-6,-5,-4&132569, 143674, 156606, 173446, 198084\\
 -3.5,-3,-2.5,-2&213741, 233260, 257200, 289304\\
 -1.75,-1.5,-1.25,-1&308650, 331144, 357400, 388701\\
 -.8,-.6,-.4,-.2,0&418017, 452045, 491902, 538774, 594078\\
 .2,.4,.5,.75&661030, 741142, 791626, 1191931
\end{array}
\]
Extend $b$ constantly below $-8$ and as $b(u_*)e^{u-u_*}$ above
$u_*=.75$. Thus $th'(t)=b(\log t)$ is continuous, positive and
nondecreasing. Set $\Theta(u)=\theta(e^u)$. Then
$\Theta'=b^2-\Theta$ and $\Theta=b(-8)^2$ below $-8$.

Each row below applies to $m$ from the preceding endpoint (initially
zero) to the indicated upper endpoint $m_+$. For fixed $t,a,p,d$
the expression~\eqref{tr:F} is concave in $m$, so it suffices to
verify both endpoints of each row.
\[
\begin{array}{r|rrr}
 m_+&10^6 a&10^6p&10^6 d\\\hline
 .938&-68329&1137387&-743947\\
 .975&-621669&976420&-14047\\
 .985&-631155&966724&-5145\\
 .999&-635568&961305&-1404\\
 1.013&-640133&954276&1762\\
 1.057&-648272&938402&5683\\
 1.529&-709964&816125&26523
\end{array}
\]
For $m\ge M=1.529$ take $p=.622740$, $a=-2m/3-4\ell^2(m-1)$,
$d=4\ell(m-1)$ and put $q=1+6\ell^2$, $k=2/q$. Expand
\begin{align*}
 F_m(t)={}&c+\log t-\theta(t)+k g(t)^2-\tfrac12t^2
 +\tfrac12\log p+(1-p)(2m^2+t^2)/6\\
 &+\tfrac q3(t-m-6\ell g(t)/q)^2 .
\end{align*}
Discard the last square and replace $m^2$ by $M^2$. This gives one
more inequality to check. All 15 checks now have the form
\[
 f(u)=D+u+A H^2+B H+(C H+E)e^u+F e^{2u}-\Theta>0
\]
with coefficients obtained by expansion, $A>0$, $C\ge0$, $F<0$.

On $u\le-10$, $C H+E<0$. Replacing the exponentials by their values
at $-10$ gives a quadratic in $-10-u$ with positive linear and
leading coefficients. On $u\ge u_*$ put $y=e^{u-u_*}$ and write
$b_*=b(u_*)$. Here $H=H_*+b_*(y-1)$ and
$\Theta=b_*^2y^2/3+(\Theta_*-b_*^2/3)/y$. Hence, as a function of $y$,
$f$ has second derivative at least $2K$ for
\[
 K=A b_*^2+C b_* e^{u_*}+F e^{2u_*}-b_*^2/3
      -1/2-(\Theta_*-b_*^2/3)_+ .
\]
The checks $K>0$ and $4K f(u_*)>\min(0,f'(u_*))^2$ imply positivity
by Taylor's inequality, since $dy/du=1$ at the endpoint.

On each remaining interval, including $[-10,-8]$, let $s=b'$
be its constant slope. At distance $z$ from the left endpoint $u_i$
we have
\[
 H=H_i+b_i z+sz^2/2,\qquad
 \Theta=V(b_i+sz)+(\Theta_i-V(b_i))e^{-z},\quad
 V(v)=v^2-2sv+2s^2.
\]
Use the rational intervals of Appendix~\ref{arith}. On any subinterval
$[x,y]$, $b,H,\Theta,e^u$ are nondecreasing, since
$\Theta\le b^2$ by its integral formula. Use these ranges to bound
\[
 f''=(2A+1)b^2+(2AH+B-2b)s-\Theta
      +(C(H+2b+s)+E)e^u+4F e^{2u}
\]
from above by $J$. Accept if $\min(f(x),f(y))>J_+(y-x)^2/8$,
by linear interpolation, and otherwise bisect. The 15 tests require
1270 accepted intervals in total, with at most seven bisection levels.
All tail and interpolation checks are implemented in
\texttt{transport} in the supplied verifier.\qed
\end{proof}

\subsection{An entropy correction and the Laplace transform of quantization error}
\label{app:laplace}
We retain the term involving $P$ in~\eqref{tr:identity}. In this
subsection put $C=.08532561$ and use the same test $h$, normalization
$g$ and function $\theta$ as in Lemma~\ref{tr:scalar}.

\begin{lemma}\label{tr:entropytilt}
Let $\nu$ have smooth even density $e^{-V}$ with
$0\prec B\preceq\nabla^2V\preceq\beta I$ and covariance $S$.
Then
\begin{equation}\label{eq:entropytilt}
 \mathcal H(\nu)-\tfrac12\log\det S
       \ge -\tfrac n2\log C+.18\tr(BS).
\end{equation}
This holds also for the density proportional to $e^{-B[x]/2}$
on any origin-symmetric convex body.
\end{lemma}
\begin{proof}
First, our scalar test satisfies
\begin{equation}\label{eq:theta-extra}
  t^2(\theta(t)-.18)\ge.196g(t)\qquad(t>0).
\end{equation}
We certify this on $u=\log t\in[-.8,.75]$ by $310$ equal intervals of
length $1/200$. On a knot interval starting at $u_0$ with
$b(u_0+s)=b_0+rs$, put $p(s)=(b_0+rs)^2-2r(b_0+rs)+2r^2$.
Then $\Theta(u_0+s)=p(s)+(\Theta(u_0)-p(0))e^{-s}$
and $H(u_0+s)=H(u_0)+b_0s+rs^2/2$.
At each endpoint $u_i$ use these formulas and the degree-$16$
Taylor polynomial for $e^x$ with absolute error at most $3/17!$
for $|x|\le1$ to compute lower bounds $L_i$ on $\theta(e^{u_i})$
and upper bounds $U_i$ on $g(e^{u_i})$. Since both functions are
nondecreasing, it suffices to check
\[
   \min(e^{2u_i}(L_i-.18),e^{2u_{i+1}}(L_i-.18))>.196 U_{i+1}
\]
on each interval. The script \texttt{laplace\_check.py} checks these
inequalities using rational arithmetic. For $u\le-.8$ use
$\theta\ge0$ and $g\le-.385$. Above $u=.75$ use $\theta\ge.459$ and
$g(t)\le.64t$, the latter by the affine continuation.

Let $A$ put $\nu$ in the position of Lemma~\ref{tr:norm}.
The Hessian of its new potential is at least $B'=A^{-\mathsf T}BA^{-1}$.
Keeping the previously discarded term in Lemma~\ref{tr:test}
improves its final upper bound to
\[
  \E\tr\theta(\tau)-\E\tr(\theta(\tau)P)
  \le\E\tr\theta(\tau)-\tr\big(B'\E[\tau^2\theta(\tau)]\big).
\]
By~\eqref{eq:theta-extra}, $\E g(\tau)=0$, and the Gaussian
Poincar\'e inequality applied to each linear functional of $\mathcal T$,
\[
  \E[\tau^2\theta(\tau)]\succeq.18\E\tau^2
             \succeq.18 A S A^{\mathsf T}.
\]
Thus in the proof of~\eqref{tr:main} the entropy lower bound gains
$.18\tr(BS)$, proving~\eqref{eq:entropytilt}.
For a symmetric body, convolve its uniform density with the centered
Gaussian of covariance $\epsilon I$ and multiply by $e^{-B[x]/2}$
before normalizing. The same Hessian bounds and dominated convergence
argument as for~\eqref{tr:main} apply with lower bound $B$ and upper
bound $B+\epsilon^{-1}I$.\qed
\end{proof}

\begin{lemma}\label{tr:laplace}
Let $N$ be weakly stable, $H\succ0$, and $U$ a uniform representative
modulo $N^*$ minimizing $H[U]$. For $s\ge0$ with $s\norm H_{\op}\le4$,
\begin{equation}\label{eq:laplacerational}
 -\log\E e^{-sH[U]}\le Cs\tr\big(H(I+.36CsH)^{-1}\big).
\end{equation}
\end{lemma}
\begin{proof}
First take $U$ uniform on the Voronoi cell of a stable lattice $J$
of rank $p$. Set $L_J(s)=-\log\E e^{-s\norm U^2}$ and
$f(s)=Cs/(1+.36Cs)$. If $L_J(s)/p-f(s)$ is ever positive,
maximize it on $[0,4]$ over stable lattices up to some rank
exhibiting a violation. Compactness and continuity apply as in
the proof of~\eqref{tr:main}. Choose a maximizer of least rank.
It has $s>0$. A proper nonzero primitive section of determinant
one would give $L_J(s)$ at most the sum of the corresponding functions
on two stable factors. Indeed, round first in the quotient and then
in the section. The remaining shift is uniform modulo the section
conditional on the quotient and the squared errors add.
After division by $p$ this gives a weighted average, contradicting
minimality of the rank.

Small unimodular deformations therefore preserve stability.
For traceless symmetric $D$, the derivative at $t=0$ of
$L_{\exp(tD/2)J}(s)$ equals $s\tr(DS)$, where $S$ is the covariance
of the density proportional to $e^{-s\norm x^2}$ on the cell.
As before, the closest lift is unique almost everywhere, so dominated
convergence applies. Thus $S=mI$, also in rank one. Concavity gives
$m=L'_J(s)/p\le M(J)/p\le C$. Maximality gives $m\ge f'(s)$,
using the left derivative at $s=4$. The cell has unit volume,
so that density has entropy $psm-L_J(s)$. Apply
Lemma~\ref{tr:entropytilt} with $B=2sI$ to obtain
\[
 f(s)<.64sm-\tfrac12\log(m/C)
       \le .64sf'(s)-\tfrac12\log(f'(s)/C),
\]
since $.64s-1/(2m)<0$ for $m\le C$ and $s\le4$.
This is impossible. Indeed, for $x=.36Cs\in(0,.123)$,
$f'(s)=C/(1+x)^2$ and
\[
 f(s)-.64sf'(s)=\frac{x+x^2/.36}{(1+x)^2}\ge x>\log(1+x).
\]

For general $H$ take the squared scales $r_j$ of $H^{1/2}N^*$,
with multiplicities. By the proof of Lemma~\ref{theta},
$(\log r_j)_j$ is weakly majorized by $(\log\lambda_j(H))_j$.
Thus $sr_j\le s\norm H_{\op}\le4$ and successive rounding gives
the upper bound $\sum_j f(sr_j)$ as above. The function
$u\mapsto f(se^u)$ is increasing and convex for $se^u\le4$,
since $.36Cse^u<1$. Apply the same positive-part inequalities
to bound the sum by $\sum_j f(s\lambda_j(H))$, as required.
Indeed, on a compact interval a convex increasing function is
the sum of an affine function with nonnegative slope and an
integral of positive parts against the increments of its right
derivative.\qed
\end{proof}

\endgroup

\subsection{How far can the transport test go?}\label{transportfloor}

The cube suggests $C=1/12$. The following obstruction applies to
the scalar proof of Lemma~\ref{tr:scalar} with its degree-three
variance estimate. It is independent of the number of knots and
the choice of multipliers.

\begin{proposition}
If the test in~\eqref{tr:F} holds, then
$e^{2c-2}/(2\pi)>.0853145$.
\end{proposition}
\begin{proof}
It suffices to find a positive random variable $Y$ satisfying
$2\operatorname{Var} h(aY)\le\E\theta(aY)$ for every scale $a>0$
and every admissible $h$. Choose $a$ so $\E g(aY)=0$, which
is possible by the growth assumptions, and take $m=\E aY$.
Average~\eqref{tr:F} at $t=aY$. The terms with $h,\ell^2,\theta$
sum to a nonpositive quantity since $\E h(aY)=\ell(1-m)$.
Using $z-\log z\ge1$ at $z=pa^2D$ gives the scale-free inequality
\[
 c>\tfrac12+\tfrac12\log D-\E\log Y,\qquad
 D=\big(2(\E Y)^2+\E Y^2\big)/3.                         \tag{*}
\]
The law need only pass these tests. It need not be the derivative
of an actual transport.

Put $s=7/5$ and, for $x>0$, set
\[
 f=\tfrac1{2s}-\log(1+x/s),\quad b=-f'=1/(s+x),\quad
 q=b-2f,\quad r=(b+b^2)/q.
\]
We have $q(0)=0$ and $q'=2b-b^2>0$. Let $R>0$ solve
$R'=(r-1)R$ and normalize $\int_0^\infty R=1$. Indeed
$r(x)=4/(3x)+O(1)$ near zero and $r\to0$ at infinity, so $R$
vanishes at both ends, with exponential decay at infinity.
Then $p=R'+R=rR$ is a probability density. Its construction gives
the identity
\[
                 -(Rf')'=2pf .
\]
Let $X$ have density $p$ and $Y=e^{-X}$. For $H(x)=h(a e^{-x})$,
changing variables in $\theta$ gives
$\E\theta(aY)=\int_0^\infty R H'^2$ because
$R(y)=\int_0^y e^{x-y}p(x)\dd x$.
Subtract from $H$ its value at the unique zero of $f$, obtaining $G$.
On each side of the zero, completing a square gives
\[
 RH'^2-2pG^2=Rf^2((G/f)')^2+(Rf'G^2/f)' .
\]
The boundary term vanishes at the zero since it is simple, and
at both ends by the decay of $R$ and the at most linear growth
of $H$. Integration proves the required variance estimate.

Here are details of the scalar check in \texttt{lawcert.py}.
Take $a_0=2^{-18}$ and use the equivalent scale $Y=e^{a_0-X}$.
Write $M_j=\int_0^\infty e^{j(a_0-x)}R(x)\dd x$ and
$Z=\int_0^\infty xR(x)\dd x$.
Integration by parts gives $\E Y=2M_1$, $\E Y^2=3M_2$,
$\E\log Y=1+a_0-Z$. Thus~$(*)$ yields
\[
 \frac{e^{2c-2}}{2\pi}>
 \frac{8M_1^2+3M_2}{6\pi}\exp(2Z-3-2a_0)>.0853145 .
\]
For reproducibility, rescale to $R(a_0)=1$ and divide all moments
by $\int R$ at the end. On $[0,a_0]$ each of
$R_j=e^{j(a_0-x)}R$ for $j=0,1,2$ is at most two,
since $r$ decreases and $r(a_0)>3$.
For $x\ge32$ it is at most $R_j(32)e^{-(x-32)/2}$.
Split each dyadic interval of $[a_0,32]$ into 32 equal panels.
Propagate and integrate $R_j$ by Taylor expansion through degree ten,
using $R_j'=(r-1-j)R_j$. To bound the degree-eleven remainder,
the same derivative recursion encloses $R_j^{(11)}/(11!\,R_j)$
using the endpoint ranges of $b,q$ on each panel. Multiply by
$[0,2]R_j(x)$ for left endpoint $x$ and panel length $h$,
since $hr(x)\le1/2$. Arithmetic rounds outwards on a grid of
spacing $10^{-160}$. For the logarithm and exponential use the
series in Appendix~\ref{arith}, taking 60 logarithm terms and
allowing $10^{-54}$ error in each reduced series.\qed
\end{proof}

\section{Gaussian mass and exponential moments}\label{gaussianappendix}
\subsection{A differential inequality}
Write $D=2\pi C$ for the scalar $C$ in~\eqref{eq:geom}.
\begin{lemma}\label{theta}
For every weakly stable $J$ and $a>0$, $G_J(a)\le-\pi D G_J'(a)$.
\end{lemma}
\begin{proof}
For $X$ on $J$ at precision $a$, set $\sg=\sg_J(a)$, $A=\sg^{1/2}$. Its characteristic function
\[
 f(z)=\E e^{2\pi i\ip Xz}=Z_{J^*+z}(\pi^2/a)/Z_{J^*}(\pi^2/a)>0
\]
satisfies $\nabla^2\log f(z)\succeq-4\pi^2\sg$ by the shifted covariance inequality. Indeed the Hessian is $-2cI$ plus $4c^2$ times the covariance on $J^*+z$ at $c=\pi^2/a$, and at zero it equals $-4\pi^2\sg$. Thus $-\log f(z)\le2\pi^2\sg[z]$. For a uniform representative $U$ modulo $J^*$ minimizing $\norm{AU}$, character orthogonality gives $\E f(U)=1/Z_J(a)$. Jensen's inequality gives $G_J(a)\le2\pi^2M(AJ^*)$.

Let $r_i$ be the squared scales of $AJ^*$ in decreasing order, with multiplicities. Rounding in successive quotients from the last to the first gives $M(AJ^*)\le C\sum r_i$, since each conditional residual is uniform modulo the section. At a block boundary $\prod_{i\le j}r_i$ is the squared determinant of a rank-$j$ quotient. More explicitly, if $W$ is the prefix space of codimension $j$ in $AJ^*$, put $V=A^{-1}W$. The quotient $\Pi_{V^\perp}J^*$ has determinant at most one since its dual is $J\cap V^\perp$ and $J$ is weakly stable. The induced map from this quotient onto $\Pi_{W^\perp}AJ^*$ is $\Pi_{W^\perp}A|_{V^\perp}$. Its squared volume expansion is at most the product of the $j$ largest eigenvalues $\lambda_i$ of $\sg$, by the singular value bound on exterior powers. Hence $\sum_{i\le j}\log r_i\le\sum_{i\le j}\log\lambda_i$ at boundaries, and everywhere by concavity on the right. Maximizing after subtracting $jt$ gives
$\sum_i(\log r_i-t)_+\le\sum_i(\log\lambda_i-t)_+$.
Integrating against $e^t\dd t$ over the real line gives
$\sum r_i\le\sum\lambda_i=-G'_J(a)$. This proves the differential inequality.\qed
\end{proof}

\subsection{A parity inequality for exponential moments}\label{sec:parity}
Let $X_A$ have the centered discrete Gaussian law on $L$ with weights
$e^{-A[z]}$, and write
\[
 g_A(z)=\log\E e^{2\ip{Az}{X_A}},\qquad C_b=C_L(b)=2b\sg_L(b).
\]
For scalar $b>0$, the shifted covariance inequality of Section~\ref{geom}
implies $g_b(y)\ge bC_b[y]$. Indeed the Hessian is $4b^2$ times the
covariance under a linear tilt, which by completing squares is the
covariance on a translate of $L$. Integrate twice from zero.

We use one rule to propagate this bound to other precisions.
Fix $b,\zeta>0$ and start at precision $b/\zeta$.
Here $C$ denotes a covariance matrix.
Put $C=C_{b/\zeta}$ and $X_0=I/\zeta$. For $X\succ0$ define
\[
\begin{aligned}
 R_X&=(X+\zeta^{-1}(C^{-1}-I))^{-1},
 &N_X(v)&=\sum_{x\in L}e^{-bX[x]+2b\ip vx},\\
 \mathcal L(X)&=\log\frac{\det R_{X_0}}{\det R_X},
 &W_X&=N_{X_0}(0)e^{-\mathcal L(X)/2},\\
 \mathcal D(X)&=2G_L(bX)+\mathcal L(X),
 &\Delta_X&=\log(N_X(0)/W_X).
\end{aligned}
\]
Thus $\mathcal L(X)=\log\det(I+\zeta C^{1/2}(X-X_0)C^{1/2})$
and $2\Delta_X=\mathcal D(X)-\mathcal D(X_0)$. A loss $E_X$ is
admissible if for every $v$,
\[
 N_X(v)\ge W_X e^{bR_X[v]-E_X^\circ},\qquad
 E_X^\circ=E_X-\Delta_X .
\]
Equivalently, $g_{bX}(X^{-1}v)\ge bR_X[v]-E_X$.
Since $R_{X_0}=\zeta C$, we may start at $E_{X_0}=0$.

\begin{lemma}\label{lem:reuse}
Take $A=B+Q$ with $0\preceq Q\prec B$ and put
$J=B-Q$, $Y=B-QR_BQ$. Given admissible losses at
$X\succeq B$, $X'\succeq Y$, an admissible loss at $A$ is
\begin{equation}\label{as:transport}
\begin{aligned}
 E_A^\circ&=\Delta_A+2\Delta_J+2E_X^\circ+2E_{X'}^\circ,\\
 E_A&=\mathcal D(A)+\mathcal D(J)
            +2E_X-\mathcal D(X)+2E_{X'}-\mathcal D(X').
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
A bound at $X$ transfers to any $0\prec B\preceq X$ with
$E_B^\circ=E_X^\circ$. Replace $v$ by $v$ plus a centered Gaussian
of covariance $(X-B)/(2b)$ and average. On the left this gives
$N_B(v)$. On the right Gaussian integration changes $R_X$ to
$(R_X^{-1}-(X-B))^{-1}=R_B$ and supplies the factor
$(\det R_B/\det R_X)^{1/2}=W_B/W_X$.

For independent $S,T$ of law $X_{bA}$ put
$U=(S+T)/\sqrt2$ and $V=(S-T)/\sqrt2$.
Conditional on $S+T\equiv c\bmod 2L$, these are independent copies
on $\sqrt2 L+c/\sqrt2$ at precision $bA$. The change of variables
is a bijection onto the product of those two cosets and preserves
the total quadratic form. For $a(u)=e^{2\sqrt2b\ip vu}$ and
$d(u)=e^{2bQ[u]}$, Cauchy--Schwarz on the conditional expectations
gives $(\E a(U)d(V))^2\le\E[a(U)a(V)]\,\E[d(U)d(V)]$.
Expanding in the original variables yields
\[
 N_A(2v)N_A(0)N_J(0)^2\ge
 \left(\sum_{s,t\in L}
 e^{-bB[s]-bB[t]+2b(\ip v{s+t}-\ip s{Qt})}\right)^2 .
\]
Use the bound transferred from $X$ on the sum over $s$, with
tilt $v-Qt$. The remaining sum has precision $bY$ with
$Y\succ0$ since $R_B\preceq B^{-1}$. Transfer the bound from $X'$
to $Y$. The expression inside parentheses is at least
\[
 W_B W_Y \exp\big(bR_B[v]+bR_Y[(I-QR_B)v]-E_X^\circ-E_{X'}^\circ\big).
\]
The block matrix with diagonal blocks $R_B^{-1}$ and off-diagonal
blocks $Q$ is diagonalized by the sum and difference rotation,
giving $R_A^{-1},R_J^{-1}$. Eliminating the first block instead
gives $R_Y^{-1}$. Comparing determinants and inverse quadratic
forms on $(v,v)$ yields $W_BW_Y=W_AW_J$ and
$R_B[v]+R_Y[(I-QR_B)v]=2R_A[v]$. Substitution proves both
formulas.\qed
\end{proof}

\paragraph{Scalar iteration.}
For $q_1,\ldots,q_j\in(0,1)$ let $P_i=\prod_{k=1}^i(1+q_k)$,
$P=P_j$, $w_i=P/P_i$ and $b_i=a/P_i$. Set
$\Phi_s(t)=st/(1+(s-1)t)$ and $M_i=\Phi_{w_i}(C_{a/P})$.
Starting from precision $a/P$, apply Lemma~\ref{lem:reuse} in
reverse order with $b=b_i$, $\zeta=w_i$, $B=X=X'=I$, $Q=q_i I$.
This is allowed since $Y\preceq I$. Then $R_I=M_i$ and
$(1+q_i)R_A=\Phi_{1+q_i}(M_i)$, so the quadratic is in the
required form for the next step. The new loss is four times
the previous loss plus $\mathcal D(A)+\mathcal D(J)-2\mathcal D(I)$.
Factoring the two determinants with opposite signs gives
\begin{align*}
 \widetilde D_i&=2G_L(b_i(1+q_i))+2G_L(b_i(1-q_i))-4G_L(b_i)
                         +\log\det(I-q_i^2M_i^2).
\end{align*}
Thus, since $\Phi_s(\Phi_t(M))=\Phi_{st}(M)$,
\begin{equation}\label{eq:parity-iterate}
 g_a(x)\ge a\Phi_P(C_{a/P})[x]-\sum_{i=1}^j4^{i-1}\widetilde D_i .
\end{equation}

\paragraph{Integrated loss.}
Define
\begin{align*}
 L_i&=\tfrac12\big(\log^2(1-q_i)+\log^2(1+q_i)\big)
                   +\log(1-q_i^2)\log w_i,\\
 \widetilde\psi_i(t)&=\log(1-q_i^2\Phi_{w_i}(t)^2)-t\log(1-q_i^2),\\
 L_{\rm der}(q)&=2q^2/(1-q^2)+\log(1-q^2).
\end{align*}
The exact identity is
\begin{equation}\label{loss:exact}
 \int_0^\infty \widetilde D_i\frac{\dd a}a
 =nL_i+\int_0^\infty\tr\widetilde\psi_i(C_b)\frac{\dd b}b .
\end{equation}
Write $T(u)=\tr C_{e^u}$. Since $2\frac{\mathrm d}{\mathrm du}G_L(e^u)=-T(u)$,
for each real $\delta$ we have
\[
 \int_{\R}\left(2G_L(e^{u+\delta})-2G_L(e^u)+\delta T(u)\right)\dd u
 =\int_0^\delta\int_{\R}(T(u)-T(u+s))\dd u\dd s
 =\frac{n\delta^2}{2}.
\]
The inner integral is $ns$ by translation on truncated intervals,
since $T(-\infty)=n$ and $T(+\infty)=0$. Gaussian decay at infinity
and Poisson summation at zero give integrable tails uniformly for
bounded $s$. Apply this identity at $\delta=\log(1\pm q_i)$ and add.
In the determinant contribution add and subtract
$\tr(C_{b_i/w_i})\log(1-q_i^2)$. The integral of
$\tr(C_{b_i/w_i}-C_{b_i})$ against $\dd b_i/b_i$ is $n\log w_i$ by
the same translation argument. Substitution of $b=b_i/w_i$ for the
remaining term proves~\eqref{loss:exact}. The additional constant
$\log(1-q_i^2)\log w_i$ is nonpositive.

For $1\le w=w_i\le3/2$, $\Phi_w(t)^2$ is convex on $[0,1]$,
with second derivative $2w^2(1-2(w-1)t)/(1+(w-1)t)^4$.
Consequently $\widetilde\psi_i$ is concave, and it vanishes at both
endpoints. Its endpoint derivatives are $-\log(1-q_i^2)$ and
$-2q_i^2/(w_i(1-q_i^2))-\log(1-q_i^2)$. Thus
$|\widetilde\psi_i'|\le L_{\rm der}(q_i)$, using $-\log(1-u)\le u/(1-u)$.

We also need the pointwise envelope
\[
 0\le\widetilde\psi_i(t)
 \le\log(1-q_i^2t^2)-t\log(1-q_i^2)
 =\sum_{m\ge1}\frac{q_i^{2m}}m(t-t^{2m})
 \le L_{\rm der}(q_i)t(1-t).
\]
Here $\Phi_{w_i}(t)\ge t$, and $t-t^{2m}\le(2m-1)t(1-t)$.

\paragraph{Why the ratio one quarter?}
The scalar losses are second differences. Write
$\Delta_d F(s)=F(s+d)+F(s-d)-2F(s)$ and $d_i=q_iw_i=w_{i-1}-w_i$.
Then directly
\[
 L_i=\Delta_{d_i} F(w_i),\quad F(s)=\tfrac12\log^2 s,\qquad
 \widetilde\psi_i(t)=\Delta_{d_i} F_t(w_i),\quad
 F_t(s)=\log(1+t(s-1))-t\log s.
\]
Prescribe an excess product $h=w_j-1=\sum_{i=j+1}^{j+m}d_i$
in the last $m$ steps of a schedule of length $j+m$, so $w_{j+m}=1$.
For small $h$, $L_i$ and $L_{\rm der}(q_i)$ are both
$d_i^2(1+O(h))$, while
$\widetilde\psi_i(t)=d_i^2(t(1-t)+O(h))$ uniformly for $0\le t\le1$.
Indeed $F''(1)=1$ and $F_t''(1)=t(1-t)$, with uniformly bounded
third derivatives near one. Removing the common factor $4^j$,
the leading tail cost satisfies
\[
 \sum_{i=1}^m 4^{i-1}d_{j+i}^2\ge
 \frac{3h^2}{4(1-4^{-m})}
\]
by Cauchy--Schwarz, with equality exactly for successive ratio $1/4$.
Thus the limiting quadratic coefficient is $3/4$. Equivalently it
is the positive solution of
\[
 C=\min_{0\le a\le1}\{(1-a)^2+4Ca^2\}=\frac{4C}{1+4C},
\]
where $a$ is the fraction of $h$ left for the next step.
This gives more than a rule for choosing small steps. We can
take the limit in the proof and eliminate the remaining levels.

\paragraph{Summing the whole tail.}
Suppose $0<h=w_j-1\le.001$. After the first $j$ steps the
remaining integrated loss, including its factor $4^j$, can be
bounded by
\begin{equation}\label{inftail}
 C_{\rm tail}\left(n+\int_0^\infty\tr(C_b(I-C_b))\frac{\dd b}b\right),
 \qquad C_{\rm tail}=\tfrac34\,4^j h^2 .
\end{equation}
To see this using only finite parity inequalities, set
$w_{j+i}=1+h4^{-i}$ for $1\le i\le m$ and $w_{j+m+1}=1$.
Define each $q_i$ by $1+q_i=w_{i-1}/w_i$ on this tail.
The product remains exactly $1+h$, so all preceding matrices,
precisions and losses stay fixed.

At a nonfinal step put $a=h4^{-i}$, so $d_{j+i}=3a$ and
$q=q_{j+i}=3a/(1+a)$. For $0<q\le.001$,
\[
 L_{j+i},\, L_{\rm der}(q)\le q^2(1+3q^2)\le(3a)^2 .
\]
Indeed the term involving $\log w_{j+i}$ is nonpositive.
In the even part of $\log^2(1+q)$ the first coefficient is one
and the coefficient of $q^{2k}$ is
$\sum_{s=1}^{2k-1}1/(s(2k-s))<2$.
Also $L_{\rm der}(q)\le q^2+2q^4/(1-q^2)$.
Finally $3q^2\le27a^2\le 2a$.
The profile term is bounded by the same coefficient times $t(1-t)$.
The closing step $q_{j+m+1}=h4^{-m}$ contributes at most
$2\cdot4^{j-m}h^2$ to each coefficient. Let $m$ tend to infinity
in these upper bounds, using
$\sum_{i\ge1}4^{i-1}(3h4^{-i})^2=3h^2/4$.
The common integral is finite by Gaussian decay and duality.
This proves~\eqref{inftail} without applying an infinite recursion
to a random variable. In particular $3/4$ is sharp to quadratic
order for this allocation problem.

\subsection{A sharper Gaussian mass bound}\label{heat}
Since $C=.08532561$ in both cases, $D=2\pi C<.53614$. Define for $y\ge1$
\[
 h_{c,b}(y)=\frac c4\exp\left(-\frac{y-1}{c}
                                   -b\frac{(y-1)^2}y\right)
\]
and extend below one by $h_{c,b}(y)=-\frac12\log y+h_{c,b}(1/y)$.
\begin{lemma}\label{lem:newtheta}
For every weakly stable lattice $J$ of rank $p$ and every $y>0$,
\begin{equation}\label{heatclaim}
              G_J(\pi y)\le p h_{4/9,1/30}(y).
\end{equation}
\end{lemma}
\begin{proof}
Put $c=4/9$, $b=1/30$ and $h=h_{c,b}$. By the filtration argument
it suffices to treat stable lattices. Indeed all scales of a weakly
stable lattice are at least one, so summing centered upper bounds on
the fibers gives $G_J(a)\le\sum_i G_{J_i}(a\sigma_i^2)\le\sum_i G_{J_i}(a)$.

\paragraph{An additive maximum.}
Maximize the
difference $F_J(y)-h(y)$, where $F_J(y)=G_J(\pi y)/p$, over stable
lattices up to some fixed rank and all $y>0$. Suppose a positive
value occurs. The difference is invariant under $(J,y)\mapsto(J^*,1/y)$
by~\eqref{ps}. It tends uniformly to zero as $y\to\infty$, since a
stable lattice has minimum at least one and disjoint balls of radius
$1/2$ bound its point count up to radius $R$ by $(1+2R)^p$.
Hence a positive maximum exists by Mahler's compactness criterion~\cite{Mah}.
Choose a maximizer of least rank with $y\ge1$ and write $F=F_J$.

A nonzero proper primitive section of covolume one would give two
stable factors, one of which attains at least the same difference by
centered fiber domination. Thus small unimodular deformations preserve
stability, by discreteness of the exterior powers. For each traceless
symmetric $H$ we have
$\frac{\mathrm d}{\mathrm du}G_{\exp(uH)J}(\pi y)|_{u=0}
=-\tr(H C_J(\pi y))=0$. Hence $C_J(\pi y)=tI$.
The two derivatives of $h$ at one both equal $-1/4$. Thus even at
$y=1$ stationarity in $y$ and maximality give
\begin{equation}\label{heatstation}
 t=2\ell y h(y),\qquad \ell=1/c+b(1-y^{-2}),\qquad
 F(z)-F(y)\le h(z)-h(y)\quad(z>0).
\end{equation}
In particular $0<t\le(1/c+b)c/2<.51$ since $y e^{-(y-1)/c}\le1$.

\paragraph{Keeping the change of precision.}
Apply Lemma~\ref{lem:reuse} on $J^*$ with unit $a=\pi/y$
in place of $b$, and $\zeta=1$. Below, scalar arguments denote
multiples of the identity. By duality $C_{J^*}(a)=(1-t)I$.
Thus $R_X=(X+t/(1-t))^{-1}I$ and~\eqref{ps} gives
\begin{equation}\label{heatdelta}
 \Delta_X/p=F(y/X)-F(y)+\tfrac12\log(1-t(1-1/X)).
\end{equation}
For $X/2<B\le X$ use $Q=X-B$ and
$Y=B-(X-B)^2/(B+t/(1-t))$. Taking both child precisions
exactly in~\eqref{as:transport} gives
\begin{equation}\label{heatstep}
 E_X^\circ=\Delta_X+2\Delta_{2B-X}+2E_B^\circ+2E_Y^\circ .
\end{equation}
For any $X\le1$ we can take $E_X^\circ=0$ by transfer from 1.

\paragraph{Five levels.}
Write $s=1/y$, $X=1+sr$, $q=r/(1+sr)$ and
$L(u)=-\log(1-u)/u$ with $L(0)=1$. By~\eqref{heatstation}
and~\eqref{heatdelta}, for any $r$ with $X>0$ we have
\[
 \Delta_X/(p h(y))\le P_s(r)
 :=h(y-q)/h(y)-1-\ell qL(tsq).
\]
For $0\le r\le.2$, apply~\eqref{heatstep} recursively with
\[
 (\kappa_1,\ldots,\kappa_5)=(1/4,1/4,1/4,1/4,0).
\]
At level $i$ set $m=\kappa_i r$, $B=1+sm$, and
$n=m-s(r-m)^2(1-t)/(1+sm(1-t))$, so $Y=1+sn$.
For $i<5$ we have $0\le n\le m\le r$, since
$m\ge.2r\ge r^2$. At level five $Y\le B=1$ so both losses may be
taken zero. Also $X/2<B$ throughout. Thus an admissible loss at
$X=1+sr$ satisfies $E_X^\circ/(p h(y))\le U_1(r)$, where $U_6\equiv0$ and
\[
 U_i(r)=P_s(r)+2P_s(2m-r)+2U_{i+1}(m)+2U_{i+1}(n).
\]

\paragraph{Averaging.}
Let $u$ be uniform on the Voronoi cell of $J^*$. Averaging the
shifted sum over a fundamental region and using~\eqref{ps} gives
\[
 e^{-pF(y/X)}
 =\E\frac{e^{-aX\norm u^2}N_X(Xu)}{N_X(0)}
 \ge e^{-E_X^\circ-\Delta_X}\E e^{-A'\norm u^2},
\]
where $A'=a(X-X^2/(X+t/(1-t)))=at/(1-tsq)<\pi$
for $0\le r\le.2$. By~\eqref{eq:laplacerational} with $H=I$,
$-p^{-1}\log\E e^{-A'\norm u^2}\le CA'/(1+.36CA')$.
Substituting~\eqref{heatdelta} cancels $F(y/X)$. Divide by $h(y)$
and increase $D=2\pi C$ to $\bar D=.53614$ in the increasing
rational term to obtain
\[
 1<\frac{F(y)}{h(y)}
 \le \frac{\bar D\ell}{1-(q-.18\bar D)st}
       -\ell qL(tsq)+U_1(r).
\]
For every $s\in[0,1]$ the choice $r=1/5$ makes the right side
less than $1-.0001$, as certified in Appendix~\ref{arith}.
This is a contradiction.\qed
\end{proof}

\paragraph{Why the ratio $1/4$?}
At small displacements the recursion has a simple limit.
For fixed $0<s\le1$, $P_s(r)=a_s r^2+O_s(|r|^3)$ as $r\to0$.
The two definitions of $h$ agree through second order at $y=1$.
Taylor expansion gives
\[
 a_s=\tfrac12\left(\ell^2-2bs^3-\ell ts\right)>0,
\]
since $\ell\ge9/4$ and $t<.51$. For $m=\kappa r$ the other
child satisfies $n=m+O(r^2)$. If the next level has leading
loss $K a_s r^2$, the best leading coefficient one level earlier
is therefore
\[
 \min_{0\le\kappa\le1}
 \{1+2(2\kappa-1)^2+4K\kappa^2\}
 =1+\frac{2K}{2+K}.
\]
The minimizer is $\kappa=1/(2+K)$. Starting with coefficient $3$
for the terminal split, iteration decreases to the positive fixed
point $K=2$. Thus the minimizing ratio tends to $1/4$. This
explains the split at small displacements. The certificate uses
five finite levels and does not rely on an interchange of limits.

From now on $h=h_{4/9,1/30}$. We retain $D=2\pi C$ for the
differential inequality of Lemma~\ref{theta}.

\section{Bounding the transformed closest vector}\label{sec:radius}

Fix $w\in\Vor(L)$. We compare two estimates of the same exponential
moment. The lower estimate is the iterated parity inequality, with
two different choices of precision for the two inputs in
Lemma~\ref{lem:reuse}. The upper estimate uses the minimality of
$\norm w$ in its coset. After optimizing the linear tilt and
integrating over the precision, the quadratic term on the lower
side is exactly $r^2 H_r[w]$. We keep the covariance-dependent
part of the loss for Appendix~\ref{joint}.

\subsection{Two choices of precision}\label{asym}
Use seven explicit steps in each schedule, followed by the tail
of~\eqref{inftail}. Set $q'_1=q_1$, $q'_i=q_i$ for $4\le i\le7$
and take the common remaining product $w_7=1+q_7/3$.
For $i<7$ put $w_i=(1+q_{i+1})w_{i+1}$ and define $w'_i$ likewise
with $w'_7=w_7$. Choose $q'_2$ to give $\zeta=w_1=w'_1$.
During the argument one may use any of the finite tails in the
proof of~\eqref{inftail}. We take the limit only after integration.

Take $0<r_0<1$, $p=1+q_1$, $j=1-q_1$, $r=r_0p\zeta<1$.
Fix $b>0$. Use the notation of Lemma~\ref{lem:reuse}, with
$C=C_{b/\zeta}$, $N=R_I=\Phi_\zeta(C)$ and
\[
 m_X(v)=\log(N_X(v)/N_X(0)),\qquad S_X=2b\sg_L(bX).
\]
In particular $m_X(v)\ge bR_X[v]-E_X$.
\paragraph{Choice of the two arguments.}
Use $A=pI-eF$, where $F$ is a prefix projection specified below,
$0<e<2q_1$, and take $B=I-eF/2$. This gives
$Q=q_1I-eF/2$, $2B-A=jI$, and $Y\succ0$ since $R_B\preceq B^{-1}$.
Set $q=q_1$ temporarily. Completing a square gives
\[
 (I-Y)[x]=\sup_z\{2q\ip xz-N^{-1}[z]+\tfrac e2\norm{F(x-z)}^2\}
             \ge q^2 N[x].
\]
The same calculation holds at $e=0$.

Take $0<\xi<\min\{e/2,2q_2/(1+q_2)\}$, chosen in the two moment tests below. In Lemma~\ref{lem:reuse} we can therefore
take $X=I-\xi F\succeq B$ and $X'=I-q^2N\succeq Y$.
The unprimed schedule supplies the first loss, and the primed
schedule supplies the second. Both start at precision $b/\zeta$.

\paragraph{The first input.}
For $X$ use center $aI-\xi F/2$ with $a=1/(1+q_2)$.
The reflection is $(2a-1)I$, identical to the scalar choice.
In units of $ba$ the preceding square completion applies with
$q_2,\xi/a$ in place of $q_1,e$, using the very same $F$.
Indeed $\xi/a<2q_2$. Thus the next two inputs can be taken to be
$I$ and $I-q_2^2\Phi_{w_2}(C)$ in these units.

\paragraph{One splitting rule for both schedules.}
A shift of precision can be split between the reflection and two
new inputs. The unprimed schedule after the preceding step starts
at level three with the multiset of shifts $\mathcal S_3=\{0,q_2^2\}$.
The primed schedule for $X'$ starts at level two with
$\mathcal S'_2=\{q_1^2\}$. In the following rule suppress primes,
using the parameters of the corresponding schedule throughout.
For each occurrence $d\in\mathcal S_i$ through level seven put
\[
  z=w_{i-1},\quad a=1/(1+q_i),\quad g=2a-1,\quad
  N_i=\Phi_z(C),\quad f=d\,\frac{4^{7-i}-1}{4^{8-i}-1}.
\]
In local units with precision $bz/\zeta$ use
\[
   X_i=I-dN_i,\qquad B_i=aI-fN_i,\qquad
   2B_i-X_i=gI+(d-2f)N_i .
\]
For $i<7$ construct the multiset $\mathcal S_{i+1}$ by
inserting both of the following for every occurrence of $d$.
\[
  \lambda=f/a,\qquad
  \lambda'=\lambda+\big(q_i-(d-f)/a\big)^2.
\]
To see why these suffice, write $N_{i+1}=\Phi_{az}(C)\preceq N_i$.
Then $R_{B_i}\succeq R_{aI}=N_{i+1}/a$ and
$X_i-B_i\succeq(1-a-d+f)I\succ0$ by the scalar checks below.
Since these matrices commute,
\[
 B_i\preceq a(I-\lambda N_{i+1}),\qquad
 B_i-(X_i-B_i)R_{B_i}(X_i-B_i)\preceq a(I-\lambda' N_{i+1}).
\]
Dividing by $a$ gives the next two inputs in their local units.
At $i=7$ the center is scalar, so both next inputs can be taken
to be the identity after rescaling.

\paragraph{Accounting for the changes.}
Write $\bar E$ for the arithmetic mean of the two scalar losses
in~\eqref{eq:parity-iterate} at $a=bp$. Our admissible loss at
$A=pI-eF$ is
\begin{equation}\label{account}
 E_A=\bar E+\mathcal D(A)-\mathcal D(pI)
           +\mathcal D(I-\xi F)-\mathcal D(I)-\mathcal G_b .
\end{equation}
The quantity $\mathcal G_b$ is the sum of 120 gains. Here $d,d'$ are
local shifts, unrelated to the cutoff in Appendix~\ref{joint}. A row $(m,z,q_+,d,d')$ contributes
\[
 m\big[\mathcal D(I)-\mathcal D(I-d\Phi_z(C))
    +2\mathcal D(gI)-2\mathcal D(gI+d'\Phi_z(C))\big],
 \qquad a=1/(1+q_+),\qquad g=2a-1,
\]
where $z$ is the local value of $\zeta$ and $\mathcal D$ uses local
units (actual precision $bz/\zeta$). For both schedules, suppressing primes as above, include one row
for every occurrence of a positive $d\in\mathcal S_i$, given by
\[
 (m,z,q_+,d,d')=(2^{i-2},w_{i-1},q_i,d,d-2f).
\]
A zero shift contributes no gain and generates $0,q_i^2$ at the
next level.

Indeed each occurrence one level deeper has twice the coefficient
by~\eqref{as:transport}. For every row check
$0<d'\le d<1$, $g>0$, $1-d-a+(d-d')/2>0$,
$z(1-d)\ge1$ and $z(g+d')\le1$.

To check~\eqref{account}, first take $X=X'=I$ at $e=0$.
This gives the mean because the two scalar tails enter with
coefficient two instead of four. Changing $A$ leaves its
reflection $jI$ fixed. In $2E_X-\mathcal D(X)$, expanding $E_X$
by~\eqref{as:transport} leaves coefficient one on $\mathcal D(X)$
and two on its reflection. This gives the term for $I-\xi F$,
whose reflection is unchanged. For a change from $I$ to
$I-d\Phi_z(C)$ and from center $aI$ to
$aI-(d-d')\Phi_z(C)/2$ the same calculation gives the displayed
row. Each child has twice the multiplicity of the parent.
Where no further changes are specified, the scalar inputs dominate
the required precisions because the center is scalar and the second
precision is at most the center. Changing $b$ to $ab$, $\zeta$ to $a\zeta$ and $X$ to $X/a$ multiplies both $R_X$ and $R_{X_0}$ by $a$, leaving $\mathcal L$ unchanged.

\subsection{Covariance comparison at two precisions}
In each row use local units, temporarily writing $b$ for the
local precision and $z$ for the local product. Thus $C=C_{b/z}$
is unchanged. For positive semidefinite $E$, the fourth-moment inequality of
Section~\ref{geom} gives
\[
 \frac{\dd}{\dd t}S_{X+tE}\preceq-S_{X+tE} E S_{X+tE},
 \qquad S_{X+E}\preceq(S_X^{-1}+E)^{-1}.
\]
For the first inequality expand $E$ into rank-one terms and keep
$2(\E UV)^2$ in the fourth-moment inequality. For the second,
differentiate and integrate the inverse.
Since $R_{z^{-1}I}=S_{z^{-1}I}$, it follows that
$\nabla\mathcal D(X)=R_X-S_X$ is positive semidefinite above
$z^{-1}I$ and negative semidefinite below it, in the matrix order.

With $N=\Phi_z(C)$, put $u=1-s$, $v=g+s$, $E=s(I-N)$.
The function $T\mapsto(T^{-1}+E)^{-1}$ is matrix concave and
$T\mapsto(T^{-1}-E)^{-1}$ is matrix convex where $T^{-1}\succ E$.
For $E\succ0$ write the first as
$E^{-1}-E^{-1}(T+E^{-1})^{-1}E^{-1}$ and the second as
$E^{-1}(E^{-1}-T)^{-1}E^{-1}-E^{-1}$.
Convexity of inversion follows by differentiating twice along lines.
Use continuity for singular $E$. The differentials take $H$ to
$(I\pm TE)^{-1}H(I\pm ET)^{-1}$. The tangent inequalities at
$R_{uI}$ and $R_{vI}$ and the covariance comparison just proved give
\begin{align*}
 R_{I-sN}-S_{I-sN}&\succeq M_+(R_{uI}-S_{uI})M_+,
 & M_+&=(I+R_{uI}E)^{-1},\\
 S_{gI+sN}-R_{gI+sN}&\succeq M_-(S_{vI}-R_{vI})M_-,
 & M_-&=(I-R_{vI}E)^{-1}.
\end{align*}
For the second inequality use $S_{vI-E}\succeq(S_{vI}^{-1}-E)^{-1}$
and $S_{vI}\preceq I/v$. Both middle factors are positive semidefinite
since $u\ge1-d\ge1/z$ for $0\le s\le d$ and $v\le g+d'\le1/z$ for $0\le s\le d'$.
The outside matrices commute with $C$ and $N$.

\paragraph{Integrating the tangent weights.}
Consider one row with local product $z$. In the first derivative
put $t=\log(zu)$ and in the second put $h=-\log(zv)$. Their
intervals in increasing order are
\[
 I=[\log(z(1-d)),\log z],\qquad J=[-\log(z(g+d')),-\log(zg)].
\]
Write $\delta=1-1/z$, $a_*=2d/(1-d)$ and check $2d'\le\delta$.
For $0\le c\le1$ let $p=\Phi_z(c)$, and define
\[
 W_+(c)=p-2(ze^{-t}-1)p^2(1-p),\qquad
 W_-(c)=p+2(e^{-h}/z-g)p^2(1-p).
\]
We have $M_\pm N M_\pm\succeq W_\pm(C)$. Indeed the corresponding
eigenvalues of $M_+$ and $M_-$ are $(1+sp(1-p)/(1-sp))^{-1}$
and $(1-sp(1-p)/(1-(1-v)p))^{-1}$, respectively. Use
$(1+x)^{-2}\ge1-2x$ for $x>-1$, with $s/(1-s)=ze^{-t}-1$
on the first interval and $s=e^{-h}/z-g$ on the second.
Consequently the derivatives of the row terms are bounded by
\begin{align*}
 -u\frac{\dd}{\dd s}\mathcal D(I-sN)
 &\ge\tr W_+(C)(\Phi_{e^t}(C)-C_{bu}),\\
 -v\frac{\dd}{\dd s}\mathcal D(gI+sN)
 &\ge\tr W_-(C)(C_{bv}-\Phi_{e^{-h}}(C)).
\end{align*}
This follows by taking traces against $N$ in the two matrix
comparisons, since $uR_{uI}=\Phi_{zu}(C)$ and $uS_{uI}=C_{bu}$.

The key derivative bounds are $W_+'\ge1/z$ and $W_-'\le z$.
Indeed $p'=(1+(z-1)(1-p))^2/z=z(1-\delta p)^2$.
For $a=2(ze^{-t}-1)$, the numerical checks
$1<z<1.2$ and $a_*\le z-1/(z(1-d))$ give
\[
 a\le a_*\le\frac{2(z^2-1)}{2z+1}\le\tfrac43(z-1)<\tfrac13.
\]
Using $p(2-3p)\le1-p$ we obtain
\begin{align*}
 zW_+'&=(1+(z-1)(1-p))^2(1-ap(2-3p))\\
 &\ge1+\big(2(z-1)(1-a_*)-a_*\big)(1-p)\ge1.
\end{align*}
Also
$W_-'/z\le(1-\delta p)^2(1+2\delta p)\le1$ by $4d'\le2\delta$.

\paragraph{One autocorrelation estimate.}
Put $M(y)=C_{\exp y}$ and
\[
 D(t)=\frac1n\int_{\mathbb R}
           \|M(y+t)-M(y)\|_{\rm F}^2\dd y,\qquad
 V(t)=D(t)+K(t)t^2,\quad K(t)=493/1200+27t/200 .
\]
We prove $V$ convex on $[0,.16]$, which covers all offsets used.
Write $X=M(y)$, $Y=M(y+t)$, $P(X)=X(I-X)$ and
\[
 H=\tr\left(XY-\frac{X^2Y+XY^2}2+\frac{X^3+Y^3}6\right).
\]
Primes indicate $y$-derivatives. Covariance comparison gives
$X'\preceq P(X)\preceq I/4$, and similarly for $Y$.
Expanding the nonnegative trace of
$(P(X)-X')(P(Y)-Y')$ and differentiating $H$ gives
\[
 \tr(X'Y')\ge H'-\tfrac12\tr((X'+Y')(X-Y)^2)-\tr(P(X)P(Y)).
\]
By~\eqref{leak} below, $\int\tr P(X)\dd y\le .31n$.
Since $\|X-Y\|_{\rm op}\le1$, using the trace norm we get
\[
 nD(t)\le t\int\|X'\|_1\dd y
 \le t\int\tr(2P(X)-X')\dd y\le1.62tn.
\]
Thus differentiation and integration by parts yield
\[
 \tfrac n2 D''(t)=\int\tr(X'Y')\dd y
 \ge -n(1/3+1.62t/4+.31/4)=-\tfrac n2(t^2 K(t))''.
\]
Here $H$ runs from $n/3$ to zero. The operations are justified
by Gaussian decay at high precision and duality at low precision,
also for the derivatives.

For each fixed $t,h$ write $\bar W_\pm=\int_0^1W_\pm(c)\dd c$.
The derivative bounds give
\begin{align*}
 \frac1n\int\tr W_+(M(y))(M(y)-M(y+t))\dd y
 &\ge t\bar W_++D(t)/(2z),\\
 \frac1n\int\tr W_-(M(y))(M(y-h)-M(y))\dd y
 &\ge h\bar W_--zD(h)/2 .
\end{align*}
For example, if $G'=W_+$, then
$\tr(G(Y)-G(X)-W_+(X)(Y-X))\ge\|X-Y\|_{\rm F}^2/(2z)$.
Apply the scalar Taylor bound to each pair of eigenvalues of $X,Y$
and weight by the squared inner product of the associated unit
eigenvectors in orthonormal eigenbases. With $X=M(y), Y=M(y+t)$
the integral of $\tr(G(X)-G(Y))$ equals $nt\bar W_+$ by translation.
The upper Taylor bound with $G'=W_-$ gives the second line.

Group the rows by schedule and level. Within each group the
upper endpoint $h_0=-\log(zg)$ of $J$ is common. Put
\[
  w(y)=\sum_{\rm group}m\big(z^{-1}\mathbf1_I(y)-2z\mathbf1_J(y)\big).
\]
We check that $\inf I\ge\inf J$ in every row and
$\int_0^\infty yw(y)\dd y\ge0$ in every group.
For $y\le h_0$ any $y\in I$ also belongs to $J$, so $w(y)\le0$.
Above $h_0$ we have $w(y)\ge0$. Convexity and $V(0)=0$ imply
that $V(y)/y$ is nondecreasing. Hence
\[
 \int w(y)V(y)\dd y
 \ge \frac{V(h_0)}{h_0}\int yw(y)\dd y\ge0 .
\]
This gives $\int w(y)D(y)\dd y\ge-\int w(y)K(y)y^2\dd y$.
 Below $w$ denotes the sum of these signed weights over the groups.

\paragraph{Collecting the gains.}
Locally in this paragraph write $r=1-e^{-t}$, $s_*=e^h-1$, $x=1-c$.
For $c>0$ we have $p/c=1/(1-\delta x)$ and
$p^2(1-p)/c=xzp(1-\delta p)^2\le x/z$
since $p(1-\delta p)^2$ increases up to $p=1$. Thus
\begin{align*}
 \frac{W_+(c)}{c(1-rx)}
 &\ge\frac{1+(\delta-a/z)x}{1-rx}\ge1+(\delta+r-a/z)x,\\
 \frac{W_-(c)}{c(1+s_*x)}
 &\ge\frac1{(1-\delta x)(1+s_*x)}\ge1+(\delta-s_*)x.
\end{align*}
Here $a\le a_*\le z-e^{-t}$, so $\delta+r-a/z\ge0$,
and we check $s_*\le\delta$. Multiplying these two ratios by
$rc^2x$ and $s_*c^2x$ gives the respective scalar terms
$W_+(c)(\Phi_{e^t}(c)-c)$ and $W_-(c)(c-\Phi_{e^{-h}}(c))$.
Put $F(c)=c^2(1-c)(1+(1-c)/12)$.
Restore the original $b$ and substitute $y=\log(b/\zeta)$
in all rows. Since $\dd t=-\dd s/u$ and $\dd h=-\dd s/v$,
the preceding estimates give
\begin{equation}\label{as:gain}
 \int_0^\infty \mathcal G_b\frac{\dd b}b
 \ge n\chi+\varrho\int_0^\infty\tr F(C_b)\frac{\dd b}b ,
\end{equation}
where
\begin{align*}
 \chi&=\sum_{\rm rows}m\left[
 \int_I(t\bar W_+-K(t)t^2/(2z))\dd t+
 2\int_J(h\bar W_-+K(h)zh^2/2)\dd h\right],\\
 \varrho&=\sum_{\rm rows}m\left[\int_I r\dd t+2\int_J s_*\dd h\right].
\end{align*}
In the last bound we use the numerical check
\[
 \sum_{\rm rows}m\left[\int_I r(\delta+r-a/z)\dd t+
 2\int_J s_*(\delta-s_*)\dd h\right]\ge\varrho/12 .
\]
These integrals use only elementary primitives. In $\bar W_\pm$ the
averages of $p$ and $p^2(1-p)$ over $c$ are respectively
$z(z-1-\log z)/(z-1)^2$ and
$z((2z^2+4z)\log z-5z^2+4z+1)/(2(z-1)^4)$ by substitution.
Finally $\int t e^{-t}\dd t=-(t+1)e^{-t}$ up to a constant.
All offsets are bounded, so the same tail estimates as for $D$
justify interchanging integrations.

\paragraph{Why the quarter reappears}
The propagation rule has its own quadratic explanation. Consider an
ideal geometric tail $q,q/4,q/16,\ldots$ as $q\to0$, with $d=O(q)$.
Then $\log z=4q/3+O(q^2)$ and $-\log(zg)=2q/3+O(q^2)$.
Per unit of multiplicity, the contributions to both $2\chi$ and
$\varrho$ are
\[
 \tfrac43 qd-\tfrac12 d^2
 +\tfrac43 q(d-2f)-(d-2f)^2+O(q^3),
\]
since $\bar W_\pm=1/2+O(q)$ and the two interval lengths are
$d+O(q^2)$ and $d-2f+O(q^2)$.
Both child shifts equal $f+O(q^2)$. With $k$ levels of splitting
including the current level and scalar centering at the last one,
the optimized quadratic expression is $\tfrac83 qd-C_kd^2$.
Indeed the two children each have twice the parent multiplicity,
so their linear terms add to $4\cdot\tfrac83(q/4)f$ and cancel the
parent's $-\tfrac83 qf$. Thus $C_1=3/2$ and for $k\ge2$,
\[
 C_k=\min_{0\le u\le1/2}\left\{\tfrac12+(1-2u)^2+4C_{k-1}u^2\right\}
    =1+\frac{3}{2(4^k-1)} .
\]
The minimizer $u=(4^{k-1}-1)/(4^k-1)$ tends to $1/4$. We take
$f=ud$ with $k=8-i$ even in the initial levels, and certify the
original inequalities at all levels independently of this model.

\subsection{Integrating along a filtration}
Use the filtration of $L$ from Section~\ref{geom}. Given $d>0$, let
$Q_b$ be the orthogonal quotient by the prefix of blocks with
$b\sigma_i^2<\pi d$. Write $S_b$ for projection onto its span.
Then
\begin{equation}\label{tel}
 \int_0^\infty\tr(S_b C_b)\frac{\dd b}b
 \le 2\int_0^\infty -G_{Q_b}'(b)\dd b
 \le 2\sum_i G_{J_i}(\pi d)\le2n h(d).
\end{equation}
Here the derivative holds the quotient fixed. The first step
is~\eqref{comparison}. To see the second, integrate between consecutive
changes of dimension. At zero the quotient is trivial. At infinity
the log mass tends to zero. At each change a block enters the suffix
at $b=\pi d/\sigma_i^2$. The increase in log mass is at most
$G_{J_i}(\pi d)$ by summing fibers with their centered upper bound.
For ties, add blocks in reverse filtration order.

\subsection{One suffix and a family of middle bands}\label{as:update}
We now bound the outer exponential moment from above. The only
lattice rounding takes place on a prefix. On the complementary
suffix we can take a midpoint of two points of equal parity.
This saves a conditional variance, which we spend on entropy
estimates for an intermediate set of blocks.

Write $p=1+q_1$, $\zeta=w_1$, $R=pr_0$, $t_i=b\sigma_i^2/\pi$
and $M=p-R$. Choose $0<e<2q_1$ with $c=p-e>R$.
Let $F_y(b)$ project onto the prefix $t_i<y$.
With a cutoff $\ell_->0$ to be specified, set
$F=F_{\ell_-}(b)$, $S=I-F$ and $A_0=pI-eF$.
We use the same letters for sets of blocks and their projections.

\paragraph{Optimizing the tilt.}
Subtract $b(A_0-RI)^{-1}[v-Rw]$ from $m_{A_0}(v)$.
In its lower bound the supremum of the quadratic difference is
\[
 \sup_v b\big(R_{A_0}[v]-(A_0-RI)^{-1}[v-Rw]\big)
 =bR^2\zeta f_r(C)[w],\qquad C=C_{b/\zeta}.
\]
In fact $P=R_{A_0}^{-1}$ and $Q=A_0-RI$ satisfy
$P-Q=RI+\zeta^{-1}(C^{-1}-I)\succ0$ and $Q\succ0$.
Completing the square gives the maximizer $P(P-Q)^{-1}Rw$ and
value $b(P-Q)^{-1}[Rw]$. As $R\zeta=r$, integration against
$\dd b/b$ gives $r^2 H_r[w]$.

\paragraph{The midpoint on the suffix.}
For a fixed $v$, let $X$ on $L$ have weights proportional to
$\exp(2b\ip vX-bA_0[X])$, mean $m$, covariance $V$ and entropy
$\mathcal H(X)$ in nats. From its log probabilities and completing
the square in $v$,
\begin{align*}
 m_{A_0}(v)-b(A_0-RI)^{-1}[v-Rw]
 &\le \mathcal H(X)-G_L(bA_0)-b\tr(A_0V)\\
 &\qquad+bR(2\ip wm-\norm m^2).
\end{align*}
In the next display and the lifting argument $w_i$ denotes a block of the residual, independently of the scalar tail products. Let $Q_S$ be the projection of $L$ onto the suffix, and write
$D_i=\gamma p_i\sigma_i^2$. Any $u\in Q_S$ has a lift to $L$
whose prefix is within squared distance $\sum_{i\in F}D_i$
of $w_F$, by successive rounding using~\eqref{eq:geom}.
Since $w$ is a closest residual, the lift is at distance at least
$\norm w$ from $w$. Hence
\[
 2\ip{w_S}u\le \norm u^2+\sum_{i\in F}(D_i-\norm{w_i}^2).
\]
Put $\Pi=X_S\bmod 2Q_S$ and keep the nonnegative slack
\[
 d(u)=\norm u^2-2\ip{w_S}u+\sum_{i\in F}(D_i-\norm{w_i}^2)
 \qquad(u\in Q_S).
\]
Using $2\ip{w_F}{m_F}-\norm{m_F}^2\le\norm{w_F}^2$ gives the upper bound
\begin{equation}\label{mid:variance}
 \mathcal H(X)-G_L(bA_0)-b\tr((cF+MS)V)
 -bR\,\E d(X_S)+bR\sum_{i\in F}D_i .
\end{equation}
For two points of equal parity in $Q_S$ their half-difference $U$
and midpoint $Z$ belong to $Q_S$. Their average slack equals
$\norm U^2+d(Z)$. We will apply this identity repeatedly.
The last term in~\eqref{mid:variance} contributes $\pi\gamma R\ell_-$ after integration and
division by $n$, since $i\in F$ precisely for $b<\pi\ell_-/\sigma_i^2$.

\paragraph{How to spend the variance.}
Take $1/3<\theta<\min(1/2,r_0)$,
$\chi_0=(1-\theta)/2$ and $0<\delta<1/3$. Take $d_0=\exp(1)/4$ and put
\[
 b_z=2\min(z,\chi_0),\quad W_z=1-z-b_z,\quad
 f(z)=1-z-\delta W_z,\quad \bar d=(1-\delta)d_0.
\]
Use the cutoffs
\[
 y_z=\frac{d_0}M f(z)\quad(0\le z\le\theta),\qquad
 y_{\max}=\bar d/M,\qquad 0<\ell_-\le y_\theta .
\]
The two linear pieces of $f$ have slopes $-(1-3\delta)$ and
$-(1-\delta)$, and $f(\theta)=1-\theta$.
For $0\le z\le\theta$ split $S$ into the middle band
$B=\{i:\ell_-\le t_i<y_z\}$ and the last suffix $T$.
Let $\lambda(z)=2\mathbf1_{z\le\chi_0}$, so
$\int_0^\theta(1+\lambda(z))\dd z=1$.
Let $\mu_i$ be the length of the set of $z$ with $i\in B$.
Write $D$ and $\widetilde D$ for block scalar matrices with respective
coefficients $d_i$ on $T$ and $\widetilde d_i$ on $B$, given below.
\[
\begin{array}{c|c|c|c}
 t_i &\mu_i&d_i&\widetilde d_i\\ \hline
 {}[\ell_-,y_\theta)&\theta&\text{unused}&M/(1-\theta)\\
 {}[y_\theta,y_{\max})&f^{-1}(Mt_i/d_0)&\bar d/t_i&d_0/t_i\\
 {}[y_{\max},\infty)&0&M&\text{unused}
\end{array}
\]
The choice of $f$ allows the two precisions to differ while
preserving the total variance coefficient.
Write $L_F,L_B,L_T$ for the three consecutive lattice factors,
so $L_T$ is the projection onto $T$ and $L_B$ is the intersection
of $Q_S$ with the middle subspace. A random variable $Y$ on a
translate of $J$ satisfies
\[
 \mathcal H(Y)\le G_J(P)+\tr(P\Cov(Y))\qquad(P\succ0).
\]
This follows from relative entropy against the Gaussian centered
at $\E Y$ and shifted mass domination. First bound
$\mathcal H(X_F\mid X_S)$ on the corresponding translates of $L_F$
at precision $bc$. The cost is at most $G_{L_F}(bc)+bc\tr(FV)$
by total covariance. We give two bounds on $\mathcal H(X_S)$,
with weights $1$ and $\lambda(z)$ integrated over $0\le z\le\theta$.
Put $h_z=\mathcal H(\Pi\mid X_T)$. Given $X_T$, the parity $\Pi$
labels precisely the classes of $X_B$ modulo $2L_B$, since the
intersection of $2Q_S$ with the middle space equals $2L_B$.

\paragraph{First estimate.}
Use the chain rule
\[
 \mathcal H(X_S)=\mathcal H(X_T)+h_z+
                 \mathcal H(X_B\mid\Pi,X_T).
\]
The first term costs at most $G_{L_T}(bD|_T)+b\tr((D|_T)(V|_T))$,
where $V|_T$ denotes the compression. For the last term, given $\Pi$
take two independent copies $Y,Y'$ of $X_S$, and write
$U=(Y-Y')/2$, $Z=(Y+Y')/2$. These laws on the full suffix do not
depend on $z$. The side information $\Pi,U$ fixes the parity of $Z$
since $Z+U=Y$. Taking another pair of conditionally independent
copies of $Z$ given $\Pi,U$ and dropping the nonnegative slack
of their midpoint gives
\[
 \E d(X_S)=\E\norm U^2+\E d(Z)
 \ge \E\norm U^2+\tfrac12\E\tr\Cov(Z\mid\Pi,U).
\]
Here the expected squared norm of the second half-difference is
half the expected conditional variance trace.

The two outer coordinates $Y_T,Y'_T$ determine and are determined
by $U_T,Z_T$. The change of variables on the inner coordinates is
also invertible. Thus
\[
 2\mathcal H(X_B\mid\Pi,X_T)=
 \mathcal H(U_B\mid\Pi,U_T,Z_T)+\mathcal H(Z_B\mid\Pi,U,Z_T).
\]
The first entropy is on translates of $L_B$, the second on translates
of $2L_B$. Use block precisions $2bR/\mu_i$ and $bR/\mu_i$,
respectively. Bound the first expected conditional variance trace
on block $i$ by $\E\norm{U_i}^2$, and the second by
$\E\tr\Cov(Z_i\mid\Pi,U)$. Each block participates for length $\mu_i$.
After division by two and integration in $z$ the total variance
cost is at most $bR\,\E d(X_S)$, canceling the slack term
in~\eqref{mid:variance}. The middle log masses at each $z$ are
\[
 \tfrac12\sum_{a\in\{R,2R\}}
 G_{L_B}\Big(\bigoplus_{i\in B}(2ba/\mu_i)I_{E_i}\Big),
\]
where the factor four for $2L_B$ gives the second precision.

\paragraph{Second estimate.}
Take independent copies $Y,Y'$ of $X_S$, this time without
conditioning on parity. Form
\[
 A^\pm=(Y_B\pm Y'_B,Y_T),\qquad C=Y'_T,\qquad D'=(Y_T,Y'_T).
\]
Choose a lift $r(C)\in Q_S$ of $C$. Given $C$, each $A^\pm$
lies in $q^\pm(C)+Q_S$, where $q^\pm(C)=\pm(r_B(C),0)$,
since $Y'-r(C)\in L_B$. We claim that
\[
 \mathcal H(X_S)\le\tfrac12\sum_\pm\mathcal H(A^\pm\mid C)-h_z/2.
\]
Indeed, given $D'$, subtract $r_B(Y_T)\pm r_B(Y'_T)$ from the
inner outputs. The two results are in $L_B$ and have the same
parity $P'$ modulo $2L_B$. Conditioning further on $Y'_B$ shows
$\mathcal H(P'\mid D')\ge h_z$, since the original parity of
$Y_B-r_B(Y_T)$ is then translated by a known amount. Each output
determines $P'$ given $D'$, and together they determine both inputs.
Conditional subadditivity given $P',D'$ therefore gives
\[
 \sum_\pm\mathcal H(A^\pm_B\mid D')\ge
 \mathcal H(Y_B,Y'_B\mid D')+\mathcal H(P'\mid D').
\]
Use independence and add $2\mathcal H(Y_T)$ to obtain the claim.

The unconditional covariance doubles on each middle block and
stays fixed on each outer block. Use joint precision $bD^\circ$
on $Q_S$, with
\[
 D^\circ_i=d_i\quad(i\in T),\qquad
 D^\circ_i=\widetilde d_i/2\quad(i\in B).
\]
By total covariance, the average of the two conditional entropies
is at most
\[
 G_{Q_S}(bD^\circ)+b\tr((D|_T)(V|_T))+b\tr((\widetilde D|_B)(V|_B)).
\]
In particular, this bound uses one log mass on $Q_S$. We can
apply Poisson summation before separating the blocks.

The integrated weights for the last suffix and the second
middle estimate on block $i$ are $W_v$ and $b_v$, respectively,
where $v=\mu_i$. Their total variance coefficient is exactly $M$,
since on the transition interval
\[
 W_v d_i+b_v\widetilde d_i=\frac{d_0}{t_i}f(v)=M.
\]
The same identity follows directly on the other two intervals
by omitting unused terms. The parity deduction has weight
$\lambda(z)/2=\mathbf1_{z\le\chi_0}$, so the remaining charge is
\[
 \int_{\chi_0}^{\theta}h_z\dd z
 \le \log 2\int_{\chi_0}^{\theta}\operatorname{rank}(L_B)\dd z .
\]
This follows from the number of parity classes in a middle fiber.
After integration in $b$ and division by $n$ it contributes at most
$(C_\theta-C_{\chi_0})\log 2$, where
$C_z=\int_0^z\log(y_v/\ell_-)\dd v$.
Indeed each block participates on a logarithmic interval of length
$\log(y_z/\ell_-)$ at fixed $z$.

\paragraph{Retaining a shifted prefix mass.}
The prefix entropy can be coupled to the second estimate. Let
$\tau:Q_S\to\operatorname{im} F/L_F$ take each suffix point to the
prefix class of any lift to $L$. This is a homomorphism. Put
\[
 Z(x)=\sum_{y\in L_F+x}e^{-bc\norm y^2},\qquad
 g(x)=\log(Z(x)/Z(0))\le0 .
\]
Centering the entropy bound for $X_F$ at the unconditional $m_F$
gives the stronger inequality
\[
 \mathcal H(X_F\mid X_S)
 \le G_{L_F}(bc)+bc\tr(FV)+\E g(\tau(X_S)-m_F).
\]
We use the inequality of Regev and Stephens-Davidowitz
\cite[Theorem~2.1]{RS},
\[
 2g(x)+2g(y)\le g(x+y)+g(x-y).
\]
Indeed, let $H(z)$ list the masses of $2L_F+c'+z$ at precision
$bc/2$ over $c'\in L_F/2L_F$. Taking the sum and difference in
$L_F^2$ gives $Z(x)Z(y)=\ip{H(x+y)}{H(x-y)}$, since both components
have the same parity. Setting $y=0$ gives $\norm{H(x)}^2=Z(x)Z(0)$,
so Cauchy--Schwarz proves the inequality.

Set $g_0=\E g(\tau(X_S)-m_F)$ and put
\[
 \omega^\pm=\tau(Y)-m_F\pm(\tau(Y')-m_F).
\]
By the preceding inequality, $\tfrac12\sum_\pm\E g(\omega^\pm)
\ge 2g_0$. For either sign write $A=A^\pm$, $q=q^\pm(C)$ and
$\omega=\omega^\pm$. Then $\omega=k(C)+\tau(A-q)$, where
$k(C)=-m_F\pm(\tau(r(C))-m_F)$. Consequently
\[
 \mathcal H(A\mid C)+\E g(\omega)
 \le G_L(bcI_F\oplus bD^\circ)-G_{L_F}(bc)
       +b\,\E\tr(D^\circ\Cov(A\mid C)).
\]
Indeed, given $C$, use weights
$Z(\omega)\exp(-bD^\circ[A-\E(A\mid C)])$ on $q+Q_S$.
Their sum is the mass of $L$ translated by
$(k(C),q-\E(A\mid C))$ at the indicated precision, hence at most
the centered mass. Relative entropy gives the displayed bound.

The second estimate has total weight $1-\theta>1/2$. Apply this
improvement on a fraction $1/(2(1-\theta))$ of every such estimate.
The transferred shift terms total at least $\tfrac12(2g_0)=g_0$,
so this substitution preserves an upper bound. On total weight
$\rho_F=1/2$ we have thus replaced
$G_{L_F}(bc)+G_{Q_S}(bD^\circ)$ by $G_L(bcI_F\oplus bD^\circ)$
with the same variance and parity costs. A single sum and difference
suffices. Further doublings would increase the factor multiplying
$g_0$ and leave less weight available for this replacement.

\paragraph{Poisson comparison from scalar precision $p$.}
Put $Y=\zeta/\ell_-$.
The outer parity loss contains $\mathcal D(A_0)$.
Subtract $G_L(bA_0)$ as in~\eqref{mid:variance}. The resulting
change relative to $pI$ in these two terms is
\[
 \mathcal L(A_0)-\mathcal L(pI)+G_L(bA_0)-G_L(bp).
\]
For clarity, define two scalar tails
\begin{align*}
 T(y)&=\frac1{2n}\int_0^\infty
        \tr\big(F_y(b)(I-C_b)\big)\frac{\dd b}b,\\
 S(y)&=\frac1{2n}\int_0^\infty
        \tr\big((I-F_y(b))C_b\big)\frac{\dd b}b.
\end{align*}
By~\eqref{tel} for $L$ and the reversed dual flag and~\eqref{ps},
$S(y)\le h(y)$ and $T(y)\le h(1/y)$. Also
$S(y)-T(y)=-\tfrac12\log y$. Indeed, truncating below at $\epsilon$
gives $2n(S-T)$ in the limit as $\epsilon\downarrow0$ from
$2G_L(\epsilon)-\sum_i p_i\log(\pi y/(\epsilon\sigma_i^2))$,
and $\prod_i\sigma_i^{p_i}=\det L$.
For matrices $P\succeq Q\succ0$,
$\sg_L(P)\preceq\sg_L(Q)$ by differentiating variances along
the segment from $Q$ to $P$ and using nonnegative covariance of
squared linear forms from Section~\ref{geom}. Thus
$\phi(v)=T(1/v)$ is decreasing and convex. By duality, each block
contributes to $n\phi(v)$ the integral of the corresponding block
trace of $\sg_{L^*}(a)$ from $a=\pi v\sigma_i^2$ to infinity,
and this integrand is decreasing.

Put $k=\tr F$. By the determinant lemma and the tangent to
$\log$ at $c/p$ on the range of $F$,
\begin{align*}
 \mathcal L(A_0)-\mathcal L(pI)
 &=\log\det_F(I-eFR_{pI}F)\\
 &\le k\log(c/p)+\frac ec\tr(F(I-pR_{pI}))\\
 &\le k\log(c/p)+\frac ec\tr(F(I-C)).
\end{align*}
Here $pR_{pI}=p\zeta C(I+(p\zeta-1)C)^{-1}\succeq C$.
For the mass term integrate the derivative from $c$ to $p$.
Since $b(pS+uF)\succeq buI$ for $c\le u\le p$, we have
\[
 G_L(bA_0)-G_L(bp)
 =\int_c^p b\tr(F\sg_L(b(pS+uF)))\dd u
 \le\frac k2\log(p/c)-\frac12\int_c^p
        \tr(F(I-C_{bu}))\frac{\dd u}u.
\]
Keep the combined rank term $\tfrac12 k\log(c/p)$ for cancellation
before integration. Integrating the remainder and dividing by $n$
gives at most
\[
 \frac{2e}c\phi(Y)-\int_{1/(p\ell_-)}^{1/(c\ell_-)}
                      \phi(v)\frac{\dd v}v .
\]
For each entropy bound subtract the remaining reference $G_L(bp)$.
By changing coordinates,~\eqref{ps} gives
\[
 G_J(P)=\tfrac12\log\det(\pi P^{-1})-\log\det J+G_{J^*}(\pi^2P^{-1}).
\]
First keep the prefix separate. Apply this to $L_F,L$ and to $L_T$ in the first estimate or
$Q_S$ in the second. The determinant identities are
\[
 \det L=(\det L_F)(\det Q_S),\quad
 \det Q_S=(\det L_B)(\det L_T),\quad
 \det L_B=\prod_{i\in B}\sigma_i^{p_i}.
\]
Both estimates give
$\tfrac12\tr(F)\log(p/c)$, canceling the preceding rank term,
a dual log mass on $L_F^*$ at precision $\pi^2/(bc)$,
a middle volume $\tfrac12\sum_{i\in B}p_i\log(pt_i)$,
and the volume $\tfrac12\sum_{i\in T}p_i\log(p/d_i)$.
The first estimate retains its primal middle log masses.
The second gives an additional middle volume
$\tfrac12\sum_{i\in B}p_i\log(2/(t_i\widetilde d_i))$.
It remains to compare the dual log mass on $L_T^*$ or $Q_S^*$
with $G_{L^*}(\pi^2/(bp))$.

Start at $u=1/p$ and give block $i$ dual precision $\pi^2u_i/b$.
Use $u_i=u$ on $F$, and $u_i=\min(u,1/d_i)$ on $T$.
On $B$ use $u_i=u$ for the first estimate, and
$u_i=\min(u,2/\widetilde d_i)$ for the second.
All coordinates start at $1/p$, since $M\le d_i\le p$ on $T$
and $\widetilde d_i\le M/(1-\theta)\le p$ on $B$.
The limiting masses as $u\to\infty$ are those on $L_T^*$ and
$Q_S^*$ at the indicated finite dual precisions, by dominated
convergence and duality of projection and section.
For the projection $A(u)$ onto the blocks still changing, the
derivative of the dual log mass with respect to $\log u$ is at
most $-\tfrac12\tr(A(u)(I-C_{b/u}))$, by covariance monotonicity
against scalar precision $\pi^2 u/b$ and Poisson summation.
First use the projection for the first estimate. On $T$ the
condition $u<1/d_i$ is equivalent, up to endpoints, to
$u<1/M$ and $t_i>\bar d u$, since $t_i\ge y_z\ge y_\theta$.
Thus for $1/p<u<1/M$ we have
\[
 A(u)=F_{y_z}(b)+I-F_{\max(y_z,\bar d u)}(b).
\]
The second projection also supplies the volume term on $T$ by
integrating half its rank against $\dd u/u$. For $u>1/M$ only
$F_{y_z}(b)$ changes. Combine the volume and derivative before
integrating in $b$. Substituting $b/u$ and dividing by $n$ gives
the bound
\begin{align*}
 &\int_{1/p}^{1/M} S(\max(y_z/u,\bar d))\frac{\dd u}u
     -\int_{1/p}^\infty T(y_z/u)\frac{\dd u}u\\
 &\quad=\tfrac14\big(\log^2(My_{\max})-\log^2(py_z)\big)
 -\tfrac12\log(\bar d)\log(y_{\max}/y_z)\\
 &\qquad+\log(y_{\max}/y_z)\phi(1/\bar d)
       -\int_{1/(My_{\max})}^\infty\phi(v)\frac{\dd v}v .
\end{align*}
Indeed split the first integral at $u=y_z/\bar d\in[1/p,1/M]$.
Use $S(t)-T(t)=-\tfrac12\log t$ and substitute $v=u/y_z$
in the second integral, noting that $My_{\max}=\bar d$.
Both integrals are finite by the bounds on $S,T$.
For the second estimate, correct the preceding derivative bound by
removing the blocks in $B$ whose precisions have stopped increasing.
Put $\alpha_1=2/d_0$ and $s=\log(y_\theta/\ell_-)$. On the
middle band the stopping condition is
\[
 u\ge 2/\widetilde d_i=\alpha_1\max(t_i,y_\theta).
\]
Consequently the removed projection vanishes for
$u<\alpha_1 y_\theta$, and otherwise equals
$F_{\min(y_z,u/\alpha_1)}(b)-F_{\ell_-}(b)$ up to endpoints.
Here $\alpha_1 y_\theta=2(1-\theta)/M>1/M$.
Substituting $b/u$ in the integral of the removed trace gives the
following addition to the upper bound per dimension,
\begin{align*}
 &\int_{\alpha_1 y_\theta}^\infty
 \left(\phi(\max(u/y_z,\alpha_1))-\phi(u/\ell_-)\right)\frac{\dd u}u\\
 &\qquad=\log(y_z/y_\theta)\phi(\alpha_1)
   +\int_{\alpha_1}^{\alpha_1 e^s}\phi(v)\frac{\dd v}v .
\end{align*}
The equality splits the first term at $u=\alpha_1 y_z$.

On the improved weight $\rho_F$ the volumes are unchanged.
There is no separate dual prefix mass, and on $F$ we now stop at
$u_i=\min(u,1/c)$ in the same derivative comparison. Since $c<p$,
the initial precision remains valid. Removing $F_{\ell_-}(b)$
from the changing projection for $u\ge 1/c$ adds, after substituting
$b/u$, the correction
\[
 \rho_F\int_{1/c}^\infty\phi(u/\ell_-)\frac{\dd u}u
 =\rho_F\int_{1/(c\ell_-)}^\infty\phi(v)\frac{\dd v}v .
\]
Put
\[
 C_z=\int_0^z\log(y_v/\ell_-)\dd v
 =z\log(d_0/(M\ell_-))+\int_0^z\log f(v)\dd v .
\]
On a piece $f(v)=A'-B'v$ an antiderivative of $\log f(v)$ is
$-f(v)(\log f(v)-1)/B'$.
Set $A=\log(y_{\max}/\ell_-)-C_\theta-2C_{\chi_0}$,
so $A=\int_0^\theta (1+\lambda(z))\log(y_{\max}/y_z)\dd z$.
Put $P_z=C_z-zs$. Integrating the second-estimate correction with
weight $\lambda(z)$ gives
\[
 \mathcal R=\rho_F\int_{1/(c\ell_-)}^\infty\phi(v)\frac{\dd v}v
 +2P_{\chi_0}\phi(\alpha_1)
 +(1-\theta)\int_{\alpha_1}^{\alpha_1 e^s}\phi(v)\frac{\dd v}v .
\]
In addition to $\mathcal R$, combining the terms in $\phi$ leaves
\begin{gather*}
 A\phi(1/\bar d)+\frac{2e}c\phi(Y)-\int\phi(v)\dd\mathfrak m(v),\\
 \dd\mathfrak m(v)=\big(\mathbf1_{[1/(p\ell_-),1/(c\ell_-)]}(v)
 +\mathbf1_{[1/\bar d,\infty)}(v)\big)\frac{\dd v}v.
\end{gather*}
We check the sign after including the other changes of precision.

\paragraph{Final costs.}
Set $s=\log(y_\theta/\ell_-)$.
In a second estimate using precision $b\widetilde D/2$ on a
middle block, Poisson summation gives volume
$\tfrac12p_i\log(2/(t_i\widetilde d_i))$. With weight two on
$[0,\chi_0]$, its $\log 2$ term contributes $C_{\chi_0}\log 2$
per dimension. Adding the residual parity bound gives
$C_\theta\log 2$ in total.
The basic middle
volume after integration is
$\tfrac14(\log^2(py_z)-\log^2(p\ell_-))$ per dimension.
The additional $-\tfrac12\log(t_i\widetilde d_i)$ on second estimates
contributes $-\tfrac12\log(d_0)\log(y_z/\ell_-)+s^2/4$ per copy,
since $t_i\widetilde d_i=d_0\min(1,t_i/y_\theta)$ on the middle band.

For the remaining log masses let $\mu(t)$ be the middle weight
in the table. Summing centered fibers and using Lemma~\ref{lem:newtheta}
bounds the costs per dimension by
\begin{align*}
 J_F&=\int_{1/(c\ell_-)}^\infty h(v)\frac{\dd v}v,\qquad
 J_B=\tfrac12\big(\mathcal J(R)+\mathcal J(2R)\big),\\
 \mathcal J(a)&=\int_{\ell_-}^{y_{\max}}
   \mu(t)h(2at/\mu(t))\frac{\dd t}t .
\end{align*}
Indeed the dual prefix arguments are $1/(ct_i)$ for $t_i<\ell_-$,
and in the first estimate block $i$ occurs for a set of $z$ of
length $\mu_i$. To evaluate $\mathcal J(a)$, put $a_z=2ay_z/z$
for $z>0$, $a_0=\infty$ and $\kappa_a=2ad_0/M$. On each linear
piece $f(v)=A'-B'v$ put
\[
 K_a(l,r)=\int_{a_r}^{a_l}\frac{A'B'}{(B'+v/\kappa_a)^2}
 h(v)\frac{\dd v}v .
\]
Splitting at $y_\theta,y_{\chi_0}$ gives
\[
 \mathcal J(a)=\theta\int_0^s h(2a\ell_-e^u/\theta)\dd u
 +K_a(\chi_0,\theta)+K_a(0,\chi_0).
\]
Indeed on each transition piece $v=2at/\mu(t)=\kappa_a(A'/\mu(t)-B')$
and $\mu(t)\dd t/t=A'B'\dd v/(v(B'+v/\kappa_a)^2)$.

Subject to the cancellation below, the integrated upper bound per
dimension, including $\mathcal D(A_0)-\mathcal D(pI)$, is
\[
 \begin{aligned}
 &U_{\rm cap}=\pi\gamma R\ell_-+\tfrac14\big(\log^2(My_{\max})-\log^2(p\ell_-)\big)
 -\tfrac12 A\log \bar d\\
 &\qquad+C_\theta\log2-C_{\chi_0}\log d_0+\tfrac12\chi_0s^2
 +(1-\rho_F)J_F+J_B .
 \end{aligned}
\]
All arguments of $h$ in these integrals are at least one.
Use 192 equal trapezoids on each finite log-scale interval.
Indeed for $v=e^u\ge1$ and $H(u)=h(v)$, with
$\alpha=9/4$ and $\beta=1/30$, differentiation gives
\[
 H''(u)/H(u)=((\alpha+\beta)v-\beta/v)^2-(\alpha+\beta)v-\beta/v
 \ge v(\alpha^2-\alpha-2\beta)>0 .
\]
On each finite interval $[a_\theta,a_{\chi_0}]$ in $v$, use 192
equal trapezoids over the whole interval. On $[a,\infty)$ use
192 equal trapezoids on $[a,a+3]$ and add the integrand at $a+3$
divided by the decay rate $\alpha$ of $h$.
The integrands are products of positive decreasing convex
functions, hence convex.

\paragraph{Where $\exp(1)/4$ comes from.}
On $[\ell_-,y_{\max})$ put $v=\mu(t)$ and $D=t\widetilde d(t)$.
The terms $-\tfrac12A\log\bar d+C_\theta\log 2-C_{\chi_0}\log d_0+\chi_0s^2/2$
are the integral against $\dd t/t$ of
\[
 v\log2-\tfrac12b_v\log D-\tfrac12 W_v\log\bar d .
\]
Indeed $A=\int_{\ell_-}^{y_{\max}} W_v\dd t/t$ by exchanging integrations.
Now $b_vD+W_v\bar d=Mt$ and $v+b_v+W_v=1$.
Thus, writing $D_{\rm nat}=\exp(1)/4$ and $\omega(x)=x-1-\log x$,
the integrand equals
\[
 \log 2-\frac{Mt}{2D_{\rm nat}}
 +\frac{b_v}2\omega\Big(\frac D{D_{\rm nat}}\Big)
 +\frac{W_v}2\omega\Big(\frac{\bar d}{D_{\rm nat}}\Big).
\]
The normalization solves $1-\log D_{\rm nat}=2\log2$.
Both penalties are nonnegative and each vanishes at relative
precision one. Taking $d_0=D_{\rm nat}$ eliminates the first penalty
throughout the transition. The second integrates to
$A(-\delta-\log(1-\delta))/2$, quadratic in $\delta$ near zero.
On $[\ell_-,y_\theta)$ we have $D=d_0t/y_\theta$, giving
$\chi_0(1-e^{-s}-s+s^2/2)$ for the first penalty, cubic in $s$
near zero. This explains the choice of scale. The full bound also
involves moving endpoints, heat terms and the prefix comparison.

\subsection{Cancellation on the prefix}
The extra term $\mathcal D(I-\xi F)-\mathcal D(I)$ in~\eqref{account}
has both copies of the log mass. Use the same derivative and determinant
estimates with $p=1$, $e=\xi$. The rank terms now cancel exactly.
After integration and division by $n$ we add at most
\[
 \frac{2\xi}{1-\xi}\phi(Y)
   -2\int_{1/\ell_-}^{1/((1-\xi)\ell_-)}\phi(v)\frac{\dd v}v .
\]
We sharpen just the first determinant estimate to cancel the sum
of all the scalar tails.

\paragraph{The determinant remainder.}
For the first determinant change $\mathcal L(pI-eF)-\mathcal L(pI)$
put $a=e/c$, $\kappa=1/(p\zeta)$ and $h_0=a-\log(1+a)$.
In addition to the rank term $\tr(F)\log(c/p)$ the tangent
bound charged $a\tr(FU)$, where $U=I-C=C_{L^*}(\pi^2\zeta/b)$.
Write $V$ for the normalized covariance at this dual precision
on the section $L^*\cap\operatorname{im}(I-F)$, extended by zero.
For $r_*=a(1-\kappa)$ suppose that
\begin{equation}\label{rem:check}
 0<H<h_0,\qquad (h_0-r_*-aH)^2<4ah_0(r_*-H).
\end{equation}
We can then replace that charge by
\begin{equation}\label{rem:charge}
 (a-2H)\tr(FU)+H\tr(U-V).
\end{equation}

Indeed, put $B=FUF$, $\widehat B=F(I-pR_{pI})F$ on the range of $F$.
By the determinant lemma the exact charge is
$\log\det_F(I+a\widehat B)$. As $I-pR_{pI}=\kappa U(I-(1-\kappa)U)^{-1}$,
\[
 0\preceq\widehat B\preceq B\preceq I,\qquad
 B-\widehat B\succeq(1-\kappa)FU(I-U)F.
\]
Take an orthonormal eigenbasis of $B$. For an eigenvalue $x$
write $d$ for the corresponding diagonal entry of $FU(I-U)F$.
Then $0\le d\le x(1-x)$, since $FU^2F\succeq B^2$.
The log determinant tangent at $I+aB$ bounds the saving over
$a\tr(FU)$ from below by the sum of
\[
 ax-\log(1+ax)+\frac{a(1-\kappa)}{1+ax}d
 \ \ge\ h_0x^2+\frac{a(1-\kappa)}{1+ax}d.
\]
Here $ax-\log(1+ax)=x^2\int_0^a s/(1+sx)\dd s\ge h_0x^2$.
Each summand is at least $H(x^2+d)$. By linearity in $d$ it suffices
to check $d=0$ and $d=x(1-x)$. The first case follows from $H<h_0$.
In the second case the excess over $H(x^2+d)$ is bounded below by
\[
 \frac{x}{1+ax}\big(r_*-H+(h_0-r_*-aH)x+ah_0x^2\big)\ge0
\]
by the negative discriminant in~\eqref{rem:check}.
The total saving is at least
\[
 H\big(\tr(B^2)+\tr(FU(I-U))\big)
 =H\big(\tr(FU)-\tr(SUFUS)\big),\qquad S=I-F.
\]
Section comparison gives $0\preceq U-V\preceq I$ and $FV=0$.
Hence
$SUFUS=S(U-V)F(U-V)S\preceq S(U-V)^2S\preceq S(U-V)S$,
proving~\eqref{rem:charge}.

\paragraph{A bound on the integrated remainder.}
Put $D_*=.53614>2\pi\cdot .08532561$. We claim that
\[
 \frac1{2n}\int_0^\infty\tr(U-V)\frac{\dd b}b
 \le -D_*\phi'(Y),\qquad Y=\zeta/\ell_- .
\]
Write $N_i$ for the successive prefixes of the reversed dual
flag of $N=L^*$, $P_i$ for the individual block projections and
$s_i$ for their scales in increasing order. Put $a_i=\pi Y/s_i^2$,
$a_0=\infty$. In the variable $u=\pi^2\zeta/b$, on
$[a_i,a_{i-1})$ the section defining $V$ is $N_{i-1}$, up to
endpoints. Below the last threshold $V=U$. Integrating
$-(G_N-G_{N_{i-1}})'(u)$ on these intervals telescopes to give
\[
 \tfrac12\int_0^\infty\tr(U-V)\frac{\dd b}b
 =\sum_i\big(G_{N_i}(a_i)-G_{N_{i-1}}(a_i)\big).
\]
For $X$ on $N_i$ at precision $a_i$, the summand is the negative
logarithm of $\Pr[P_iX/s_i=0]$. Apply the characteristic function
argument of Lemma~\ref{theta} to this marginal on the stable
lattice $P_i N_i/s_i$. Indeed, its characteristic function is the
restriction of that of $X$ to arguments in the block divided by
$s_i$, so it has the same Hessian bound with covariance
$\Sigma=\Cov(P_iX/s_i)$. Its average modulo the dual lattice
is the probability just displayed. The same second moment argument
bounds the summand by
\[
 2\pi^2\cdot .08532561\,\tr\Sigma
 \le \frac{D_*}{2Y}\tr(P_i C_N(a_i)),
\]
where we used section comparison. Finally
$n\phi(Y)=\sum_i\int_{a_i}^\infty\tr(P_i C_N(u))\dd u/(2u)$.
Differentiation proves the claim.

\paragraph{The scalar comparison.}
In fact the preceding argument gives $\phi(v)\le-D_*\phi'(v)$
for every $v>0$. Use $\ell_-=\zeta/v$ in the remainder bound
and note that $\tr(U-V)\ge\tr(FU)$ by $U\succeq V$ and $FV=0$.
Consequently
\begin{equation}\label{curved}
 \phi(v)\ge e^{(t-v)/D_*}\phi(t)\qquad(0<v\le t).
\end{equation}
Put $J=1/\bar d$, $E_1=1/(p\ell_-)$, $E_2=1/(c\ell_-)$,
$L_f=1/\ell_-$, $z=1/(1-\xi)$, $a=e/c$.
Applying~\eqref{rem:charge} only to the first determinant,
it suffices to show
\begin{equation}\label{momtests}
 \mathcal R+A\phi(J)+(2a+2z-2-4H)\phi(Y)-2D_*H\phi'(Y)
 \le \int\phi(v)\dd\mu(v)
\end{equation}
for the measure
\[
 \dd\mu(v)=\big(\mathbf1_{[E_1,E_2]}(v)+\mathbf1_{[J,\infty)}(v)
        +2\mathbf1_{[L_f,zL_f]}(v)\big)\frac{\dd v}v .
\]
Here $A=\log f(0)-\int_0^\theta\log f-2\int_0^{\chi_0}\log f$
is positive and independent of $\ell_-$.

\paragraph{Two moment tests.}
Take
\begin{gather*}
 \ell_-=\frac{\bar d}{p\big(\exp(A/2)-\sqrt{\exp(A)-1-A}\big)^2},
 \quad l=\sqrt{E_1J}\exp(A/2),\\
 t=Y-D_*/2,\quad u=Y+D_*/2,\quad z=\frac{u}{L_f+D_*/2}.
\end{gather*}
We check $E_1<J<l<L_f<t<zL_f<Y<u<E_2$.
The restriction of $\mu$ to $(0,l]$ has mass $A$ and first moment
$2l-E_1-J=JA$. The latter identity is the quadratic
$v^2-2\exp(A/2)v+1+A=0$ at $v=\sqrt{E_1/J}<1$,
explaining the smaller root in the choice of $\ell_-$.
By Jensen's inequality this pays $A\phi(J)$.

On $(l,u]$ move all mass below $t$ to a single atom at $t$
using~\eqref{curved}. The new mass and first moment are
\begin{align*}
 m&=m_t+2\log(u/t)+2\log(zL_f/t),\\
 b_2&=tm_t+2(u+zL_f-2t),\\
 m_t&=2\sum_{s\in\{l,L_f\}}\int_s^t e^{(t-v)/D_*}\frac{\dd v}v.
\end{align*}
Set
\begin{equation}\label{autoprefix}
 a=\frac{um-b_2}{D_*}-z+1,\qquad
 e=\frac{pa}{1+a},\qquad H=\frac{2a+2z-2-m}4 .
\end{equation}
Then $b_2=Ym-2D_*H$, so the tangent at $Y$ pays both terms at $Y$
in~\eqref{momtests}. The remaining measure above $u$ pays
$\mathcal R$. Reserve $\rho_F\,\dd v/v$ on $[E_2,\infty)$ for the
prefix correction. We have $u<E_2<\alpha_1$.
After the reservation the remaining density relative to $\dd v/v$
is $2$ up to $E_2$ and $1/2$ thereafter. On
$[\alpha_1,\alpha_1 e^s]$ use that half directly. Bound the
remaining contribution on this interval by
$(1/2-\theta)s\phi(\alpha_1)$ using monotonicity.
On $[u,\alpha_1]$ use~\eqref{curved} to get
$\phi(v)\ge(1+(\alpha_1-v)/D_*)\phi(\alpha_1)$.
Define
\[
 B(a,b)=(1+\alpha_1/D_*)\log(b/a)-(b-a)/D_*.
\]
Integrating the linear bound shows that it suffices to check
\[
 2P_{\chi_0}+(1/2-\theta)s
 \le 2 B(u,E_2)+\tfrac12 B(E_2,\alpha_1).
\]
We also check~\eqref{rem:check}
and all strict side conditions, including $c>R$.
For the atom use the primitive of $e^{-v/D_*}/v$ given by
$\log v+\sum_{j\ge1}(-v/D_*)^j/(j\,j!)$.
Truncating after $j=50$ omits a value between $-5^{51}/51!$
and zero by the alternating series estimate, since $t<5D_*$.

\paragraph{Sharpness of the scalar comparison.}
Fix all parameters except $\ell_-,e,\xi,H$. The choices above
minimize the unrounded $U_{\rm cap}$ if~\eqref{momtests} must hold
for all nonnegative decreasing convex functions satisfying
\eqref{curved} and differentiable at $Y$. This statement concerns
the scalar comparison only. For any competing cutoff the extra
charge $\mathcal R$ is nonnegative, so it may be dropped in deriving
necessary conditions. At the stated parameters it vanishes on the
two unscaled tests below, whose supports end at most at $u$.
Use primes for competing parameters.
The verifier checks, for $x_{\max}=Jy_\theta/\ell_-$,
\[
 A x_{\max}<\min\{D_*-l+E_1,u-x_{\max}\}.
\]
For $\ell_-'<\ell_-$, test $\phi(v)=(l-v)_+$ on $v\ge E_1$.
This satisfies~\eqref{curved} since $l-E_1<D_*$. Extend it
below $E_1$ by an exponential of rate $-1/(l-E_1)$ matching
its value and derivative. The right side in~\eqref{momtests}
drops strictly as $E_1$ increases and $L_f'>l$, while the
left side stays fixed at the original equality since $Y'>l$.

For $\ell_-'=\alpha\ell_-$ with $\alpha\ge1$, test
$\phi(v)=g(\alpha v)$, where $g$ is
\[
 g(v)=
 \begin{cases}
 (u-v)_+,&v\ge t,\\
 D_*e^{(t-v)/D_*},&l\le v\le t,\\
 g(l)(1+(l-v)/(D_*-l+E_1)),&E_1\le v\le l .
 \end{cases}
\]
Extend below $E_1$ by an exponential of rate $-1/D_*$
matching its value and derivative. This convex function obeys
\eqref{curved}, as does $g(\alpha v)$. The terms in $H'$ on the
left sum to $2D_*H'(\alpha-1)\ge0$. Change variables to $s=\alpha v$
on the right. The first interval now starts at $E_1$, and can be
extended up to $u$ if needed. The contribution depending on $z'$
is bounded by its value at $z$ because
\[
 2\int_{L_f}^{z'L_f}g(s)\frac{\dd s}s-D_*(z'-1)
\]
has derivative $2g(z'L_f)/z'-D_*$ vanishing at $z'=z$ and
changing sign from positive to negative.
The remaining dependence on $\alpha$ is through
$\int_x^\infty g(s)\dd s/s-A g(x)$ at $x=\alpha J$.
This decreases on $[J,x_{\max}]$ because
$g(x)/(-g'(x))\ge\min\{D_*-l+E_1,u-x_{\max}\}>Ax$
away from the kink. At $\alpha=1$ all these bounds attain
equality for $g$ and the original $z$, with the affine pieces
giving exact Jensen and tangent bounds and the exponential piece
giving equality in~\eqref{curved}. Hence $D_*a'\le um-b_2-D_*(z-1)$,
so $a'\le a$.

Finally $E_2=(1+a)/(p\ell_-)$, so increasing $\ell_-$ at fixed
$a$ increases $J_F$ with slope at least $h(E_2)$ in $\log\ell_-$,
evaluated at the original threshold. Decreasing $a$ costs extra.
The slope of the remaining terms of $U_{\rm cap}$ is at least
\[
 \pi\gamma R\ell_--\tfrac12\log(p\ell_-)-\theta\log 2
 +\chi_0\log(d_0\ell_-/y_\theta)
 -\tfrac{\theta}{2}\big(h(2R\ell_-/\theta)+h(4R\ell_-/\theta)\big).
\]
The last two terms come from differentiating the lower limits of
$\mathcal J(R)$ and $\mathcal J(2R)$ with their equal weights.
This bound increases since $\pi\gamma R\ell_->\theta/2$
at the original threshold. Adding $(1-\rho_F)h(E_2)$ gives a positive
lower bound there, as checked in the verifier. This proves the claim.

\subsection{The resulting length bound}
Write a bar for the arithmetic mean over both schedules.
Use $L_i,\widetilde\psi_i,L_{\rm der}$ from~\eqref{loss:exact}
and $F(t)=t^2(1-t)(1+(1-t)/12)$ as in~\eqref{as:gain}.
Set $m_0=x/(r^2c_r)$ and
\begin{align*}
 U&=U_{\rm cap}+C_{\rm tail}+\overline{\sum_{i=1}^{7}4^{i-1}L_i}-\chi,
 & B_0&=m_0 U,\\
 V&=C_{\rm tail}+\overline{\sum_{i=1}^{7}4^{i-1}L_{\rm der}(q_i)},
 &\eta&=m_0V,\\
 \Psi(t)&=m_0\left(C_{\rm tail}t(1-t)+\overline{\sum_{i=1}^{7}4^{i-1}\widetilde\psi_i(t)}
                   -\varrho F(t)\right).
\end{align*}
For any orthogonal projection $Q$ in the input coordinates let
\[
 \mathcal P_Q=\frac1n\int_0^\infty\tr(Q\Psi(C_b))\frac{\dd b}b,
 \qquad\mathcal P=\mathcal P_I .
\]

\begin{lemma}\label{radius}
For every $w\in\Vor(L)$ and the parameters of Appendix~\ref{arith},
\[
 \pi x H(L)[w]\le n(B_0+\mathcal P).
\]
Furthermore $\Psi$ is concave, $0\le\Psi(t)\le\eta t(1-t)$ and
$|\Psi'(t)|\le\eta$ on $[0,1]$.
\end{lemma}
\begin{proof}
By the optimization in Appendix~\ref{as:update}, the quadratic
$bR^2\zeta f_r(C)[w]$ is bounded by the loss~\eqref{account}
plus the right side of~\eqref{mid:variance}. Integrate against
$\dd b/b$. The two prefix differences and this right side together
cost at most $nU_{\rm cap}$ by the preceding calculation.
For the scalar losses use~\eqref{loss:exact} with $a=bp$.
For both tails apply~\eqref{inftail} at $j=7$, with $h=q_7/3$. Subtract~\eqref{as:gain} and multiply by $m_0$ to get the claim.
Integrals with cancelling rank terms are combined before taking limits.

For concavity we check
$2q_1^2(3-2\zeta)/\zeta^2>(23/6)\varrho>0$.
The left side bounds $-\widetilde\psi_1''$ from below by the
second derivative formula in Appendix~\ref{sec:parity}. Both
schedules share this term, the tail parabola and all later terms are concave and
$F''\ge-23/6$. Thus $\Psi$ is concave and vanishes at both
endpoints. Its derivative at zero is unchanged and its derivative
at one increases. This proves the derivative bound.
The upper envelope follows from the one for $\widetilde\psi_i$
and $F\ge0$. The integral exists by the Gaussian tails at both
ends, using Poisson summation at zero.\qed
\end{proof}

\section{Bounding mass and length together}\label{joint}
Write $H(L)=H_r(L)/(\pi c_r)$ and $K=H(L)^{1/2}L$.
The metric is positive definite and finite since
$0\prec C_b\preceq I$, $f_r(C_b)\preceq C_b/r$, and $C_b$ decays
exponentially at infinity. We will bound $G_K(\pi x)/n+\mathcal P$.
The two summands compete for the same covariance integral. We retain
this dependence by estimating them together on a section and on its
orthogonal quotient.

\subsection{Two uniform bounds}
\paragraph{A common variance bound.}
Write $d_*=4/9$ and $U(z)=z(1-z)$. We have
\begin{equation}\label{leak}
 \frac{1}{n}\int_0^\infty\tr U(C_b)\frac{\dd b}{b}
 \le 3d_*/4-d_*^2/8<.31,\qquad
 \mathcal P\le .31\eta .
\end{equation}
For $t\ge1$ let $u_+(t)$ be the average over the $n$ coordinates
in a basis adapted to the flag of the diagonal entries of
$C_{\pi t/\sigma_i^2}$ in their respective blocks $i$.
Define $u_-(t)$ using $I-C_{\pi/(t\sigma_i^2)}$ instead.
From the bounds on $S,T$, for $y\ge1$,
\[
 \int_y^\infty u_\pm(t)\frac{\dd t}t
 \le 2h(y)\le\frac{d_*}2e^{-(y-1)/d_*}
 =\int_y^\infty v(t)\frac{\dd t}t,\quad
 v(t)=\tfrac12t e^{-(t-1)/d_*}.
\]
Since $U(1-z)=U(z)$, spectral Jensen followed by averaging over
coordinates bounds the left side in~\eqref{leak} by
$\sum_\pm\int_1^\infty U(u_\pm(t))\dd t/t$.
The tangent inequality for $U$ at $v(t)$ and the displayed
tail comparison show that this does not exceed
$2\int_1^\infty U(v(t))\dd t/t=3d_*/4-d_*^2/8$.
Indeed $U'(v(t))=1-2v(t)$ increases from zero, so integrating
the tail comparison against its increments gives
$\int_1^\infty U'(v)(u_\pm-v)\dd t/t\le0$.
The claim for $\mathcal P$ follows from $\Psi\le\eta U$ by
the pointwise envelope of Appendix~\ref{sec:parity} and the
nonpositive correction $-m_0\varrho F(z)$ in $\Psi$.

\paragraph{The largest scale.}
If $r c_r\ge .90$,
every squared scale of $K=H(L)^{1/2}L$ is at most $1.5$.
Indeed take the preimage of the penultimate prefix of $K$,
and let $Q$ project onto the orthogonal complement of this
preimage. The last factor of $K$ is the image of $J'=QL$
under the metric obtained by minimizing $H(L)$ over the
preceding subspace. This metric is at most
\[
 QH(L)Q\preceq\frac1{\pi r c_r}\int_0^\infty C_{J'}(b)\dd b
\]
by $f_r(z)\le z/r$ and~\eqref{comparison}.
In a basis adapted to the filtration of $J'$, rescale coordinate
$i$ by $\sigma_i^{-1}$, so the resulting lattice has determinant
one. The corresponding metric is conjugated by the diagonal
matrix of the $\sigma_i$. Its normalized trace, by the substitution
$t=b\sigma_i^2/\pi$ in each coordinate, is at most
\[
 \frac{1+\int_1^\infty u_+(t)\dd t}{r c_r}
 \le \frac{1+2h(1)+2\int_1^\infty h(t)\dd t}{r c_r}
 \le\frac{1+d_*(1+d_*)/2}{r c_r}<1.5 ,
\]
where $u_+$ here refers to $J'$. The squared scale is the
geometric mean of the metric eigenvalues, proving the bound.

\subsection{The determinant normalization}
Let $M$ be any nonzero primitive section of $K$ with preimage $J$ in
$L$. Put $p=\dim J$ and $\delta=\log\det M$. On the span of $J$ take
an orthonormal eigenbasis $e_i$ of the compression of $H(L)$, with
eigenvalues $\lambda_i$. For each $i$ define
\[
 m_i(t)=\ip{e_i}{C_L(\pi t\lambda_i)e_i},\qquad
 m_i^J(t)=\ip{e_i}{C_J(\pi t\lambda_i)e_i}.
\]
We use three relations.
\begin{equation}\label{profiles}
 0\le m_i^J\le m_i\le1,\qquad
 \int_0^\infty f_r(m_i(t))\dd t\le c_r,\qquad
 -2\delta=\sum_i\int_0^\infty
    (m_i^J(t)-\mathbf1_{t\le1})\frac{\dd t}t .
\end{equation}
The first follows from~\eqref{comparison}. The second follows by
Jensen's inequality on the spectral measure of $C_L$ in direction $e_i$
and the substitution $a=\pi t\lambda_i$. For the last, integration of
$\tr C_J(a)=-2aG_J'(a)$ and Poisson summation give
\[
 \int_0^\infty(\tr C_J(a)-p\mathbf1_{a\le1})\frac{\dd a}a
           =p\log\pi-2\log\det J .
\]
Changing the cutoff in coordinate $i$ from $1$ to $\pi\lambda_i$
subtracts $\log(\pi\lambda_i)$. The resulting identity is~\eqref{profiles}
by the volume expansion of the map on $\operatorname{span}J$.

\begin{lemma}\label{weak}
The lattice $K$ is weakly stable.
\end{lemma}
\begin{proof}
For $m=m_i$, compare the two integrals in~\eqref{profiles} by writing
$m(t)=\int_0^1\mathbf1_{u\le m(t)}\dd u$. Since
$f_r'(u)=(1-(1-r)u)^{-2}$, we have
\begin{align*}
 \int_0^\infty(m(t)-\mathbf1_{t\le1})\frac{\dd t}t
 &\le 1+\int_0^1\int_0^\infty
 \left(\left(1-\frac{t f'_r(u)}{c_r}\right)_+-\mathbf1_{t\le1}\right)
                 \frac{\dd t}t\dd u\\
 &=\int_0^1\log(c_r/f'_r(u))\dd u=0 .
\end{align*}
Indeed subtract $\int f_r(m(t))\dd t/c_r$ at cost at most one,
then maximize the remaining indicator pointwise. One may first cut off
the integrals at $t=\rho>0$ and let $\rho$ decrease to zero. The last
equality is the definition of $c_r$. As $m_i^J\le m_i$, this gives
$\delta\ge0$. Every sublattice has at least the determinant of its
saturation, proving the claim.\qed
\end{proof}

\subsection{A weighted bound for the dual mass}\label{dualratio}

We bound one log mass by a positive combination of log masses at
nearby scales. This lets us average before maximizing over the
profiles. The following finite calculation uses fixed rational
coefficients.

\begin{lemma}\label{lem:ratio}
Let $N$ be weakly stable, $Z\ge Z_*=15/8$ and $F(t)=G_N(\pi Zt)$.
Put $t_j=1.14-.02(j-1)$ for $1\le j\le32$. Then
\[
 F(1)\le\sum_{j=1}^{32} b_j F(t_j),
\]
where $10^8(b_1,\ldots,b_{32})$, in row order, is
\[
\begin{array}{rrrrrrr}
139970&899457&2819627&1492859&792399&823195&855827\\
890446&927217&966324&1007969&1052377&1099799&1150512\\
1204826&1263088&1325685&1393051&1465672&1544096&1628940\\
1720899&1820761&1929434&2047869&2177403&2284575&1329532\\
472124&253914&99526&9821
\end{array}
\]
\end{lemma}
\begin{proof}
At $t\in[.5,1.14]$, let $t'_4=t$, $q_i=c_i/t$ with
$c_i=7/(100\cdot4^{i-1})$ for $1\le i\le4$, and
$t'_{i-1}=t'_i/(1+q_i)$. Put
\[
 W_i=t/t'_i,\qquad Q_i=4^{i-1}\frac{q_i^2}{1-q_i^2},
 \quad D_*=.53614/Z_*,
\]
and define
\[
 A=\max\left\{
 D_*+4t\sum_{i=1}^4\frac{Q_i}{W_i},\quad
 \frac{D_*t}{t'_0+.18D_*}
   +2t\sum_{i=1}^4 Q_i\left(\frac4{W_i}-\frac3{W_i^2}\right)
 \right\}.
\]
We use the rule only if $t'_0\ge.5$. Apply the iterated parity
inequality \eqref{eq:parity-iterate} to $N^*$ at precision
$\pi/(Zt'_0)$. Put $T=C_N(\pi Zt)$ and
$H=T(I-(1-1/W_0)T)^{-1}$. At the starting precision $\pi/(Zt)$ on $N^*$ the normalized
covariance is $I-T$. Thus the quadratic left after completing
the square for the shift is $-sH$ with $s=\pi/(Zt)$, since
$I-\Phi_{W_0}(I-T)=H/W_0$. Take a uniform representative $U$
minimizing $H$ modulo $N^*$. Averaging the shifted mass divided
by its centered value gives $e^{-F(t'_0)}$ by Poisson summation.
Since $s\norm H_{\op}\le\pi/(Zt'_0)\le16\pi/15<4$,
the lower bound on the shifted mass and~\eqref{eq:laplacerational} give
\[
F(t'_0)\le \frac{D}{2Zt}
 \tr\!\left(T(I-(1-1/W_0-.18D/(Zt))T)^{-1}\right)
 +\sum_{i=1}^4 4^{i-1}\widetilde D_i.
\]
The losses use $N^*$ at precisions $\pi/(Zt'_i)$. In each
eigendirection of $T$ of eigenvalue $u$, the defect of the inherited
matrix from the identity is $v=u/(W-(W-1)u)$ with $W=W_i$.
The logarithmic correction after Poisson summation at step $i$
is at most $q_i^2 v(2-v)/(1-q_i^2)$, using $\log(1+s)\le s$.
We retain the dependence on $W$ through the estimate
\[
 v(2-v)\le u\left(\frac2W+\frac{2W-3}{W^2}u\right).
\]
Indeed $v(2-v)=2u/W+2(W-1)uv/W-v^2$.
The right-hand quadratic decreases for $v\ge u/W$ since $W\le2$.
Substitute $u/W$ for $v$.
Combine these corrections with the trace term above. The total is
at most $-A F'(t)$ since $\tr T=-2tF'(t)$ and
\[
 \frac{D/Z}{1-(1-1/W_0-.18D/(Zt))u}
 +2t\sum_{i=1}^4 Q_i\left(\frac2{W_i}+\frac{2W_i-3}{W_i^2}u\right)
 \le A .
\]
Indeed the left side increases with $D/Z\le D_*$ and is convex in
$u\in[0,1]$. By Poisson summation the mass terms at step $i$ are
$2F(t'_{i-1})+2F(t'_i/(1-q_i))-4F(t'_i)$.
Telescoping with weights $4^{i-1}$ yields
\[
 256F(t)\le -A F'(t)+
 \sum_{i=1}^4 4^{i-1}\left(F(t'_{i-1})+
                                  2F(t'_i/(1-q_i))\right).
\]

For completeness we specify how to check the coefficients, using
$h=1/4000$, $R=10^{18}$ and grid $ih$, $2000\le i\le4560$.
The function $F$ is nonnegative and convex, by the variance formula
for its second derivative. At each grid point $t=ih$ replace
$-F'(t)$ by $(F(t-h)-F(t))/h$, move the negative term to the left
and divide by $256+A/h$. Skip a rule if any argument falls outside
the grid. Interpolate each right-hand value from above by the chord
through its two grid neighbors and combine equal arguments.
Rounding coefficients upwards to multiples of $1/R$ gives rules
$F(ih)\le\sum_k a_{ik}F(kh)$ with $a_{ik}\ge0$.

Start with coefficient one at $i=4000$ and zero elsewhere.
Perform 700 sweeps from $4560$ down to $2000$. At each available
rule, replace only the weight in excess of
\[
 R^{-1}\left\lfloor\frac{R\,i^{-2}/2}
 {\sum_{k=2000}^{4560}k^{-2}}\right\rfloor
\]
by its upper bound from the rule, rounding each added coefficient
up to a multiple of $1/R$. The caps simply spread the weights over
several scales. Finally interpolate by chords on the coarser grid
$t_j$, temporarily including $t_{33}=.50$, and round upwards
to multiples of $10^{-8}$. The final weight at $.50$ is zero.

This gives the displayed integers. The script \texttt{ratio.py}
implements these rational operations. Every replacement preserves
the upper bound, so convergence of the sweeps is immaterial.\qed
\end{proof}

\subsection{The section and quotient estimates}\label{schur}
Choose $.50\le x\le .52$, $d,\lambda>0$ with $e^{-d}/x\ge15/8$,
and suppose $r c_r\ge .90$. Put $k=32$ and take $t_j,b_j$ from
Lemma~\ref{lem:ratio}. Define
\[
 y_j=x/t_j\quad(1\le j\le k),\quad y_0=0,\quad y_{k+1}=1,
 \qquad b=1-\sum_{j=1}^k b_j .
\]
Thus $0<y_1<\cdots<y_k\le1$. Set $A=1/4$ and require
$2\eta<A\le b^2/(2(b+\eta))$.
For $0\le u\le1$ and $1\le j\le k+1$ put
\[
 H(u)=f'_r(u)/\lambda,\qquad
 W_j(u)=1+2\Psi'(u)-\sum_{i=j}^k b_i .
\]
Let $A_j$ be $W_j/H$ clipped to $[y_{j-1},y_j]$ for $j\le k$,
and put $A_{k+1}=\max(y_k,W_{k+1}/H)$. Define
\begin{equation}\label{prefix}
 \begin{aligned}
 \Phi(u)&=\sum_{j=1}^{k+1}\left(W_j(u)\log\frac{A_j(u)}{y_j}
                    -H(u)(A_j(u)-y_{j-1})\right),\\
 P_*&=\tfrac12\left(c_r/\lambda+\int_0^1\Phi(u)\dd u\right).
 \end{aligned}
\end{equation}
For the quotient put
\[
 Z(u)=1+2\Psi'(u)/A,\qquad
 I_A=\int_0^1 Z(u)\log\frac{c_r Z(u)}{f'_r(u)}\dd u,\qquad
 S_*=h(xe^d)+\tfrac12\log x+\tfrac A2(d+I_A).
\]
\begin{lemma}
Under these assumptions,
\begin{equation}\label{jointresult}
 \frac1n G_K(\pi x)+\mathcal P
      \le-\tfrac12\log x+\max(P_*,S_*).
\end{equation}
\end{lemma}
\begin{proof}
Let $M$ be the prefix of the filtration of $K$ with squared scales
at most $e^d$. Keep $J,p,\delta$ from~\eqref{profiles} and let $P$
project onto $\operatorname{span}J$ in the original metric, $Q=I-P$.
Use empty sums and products for zero-dimensional spaces.
Define the nonnegative discrepancy
\begin{equation}\label{bal}
 \mathcal D_J=\int_0^\infty(\tr(PC_a)-\tr C_J(a))\frac{\dd a}a
  =\sum_i\int_0^\infty (m_i(t)-m_i^J(t))\frac{\dd t}t .
\end{equation}
The equality follows by changing variables in each coordinate.

\paragraph{The prefix.}
Write $g(t)=G_{M^*}(\pi/t)$. Since $N=e^{d/2}M^*$ is weakly stable
by dualizing the flag, $g(t)=G_N(\pi e^{-d}/t)$ and
Lemma~\ref{lem:ratio} gives $g(x)\le\sum_{j=1}^k b_jg(y_j)$ by
taking $Z=e^{-d}/x$, since $F(t_j)=g(y_j)$ and $F(1)=g(x)$.
For any $y>0$ we also have
\[
  2G_M(\pi y)\le\sum_i\int_y^\infty m_i^J(t)\frac{\dd t}t .
\]
Indeed, in the coordinates $e_i$ start with precision
$\operatorname{diag}(\pi y\lambda_i)$ on $J$. Increase its diagonal
entries along $a\mapsto\max(a,\pi y\lambda_i)$ from $a=0$ to infinity.
The negative log mass derivative is the sum of the variances on
coordinates currently increasing. Each is at most the variance at
scalar precision $a$, since squares of linear forms have nonnegative
covariance by Section~\ref{geom}. Integrating gives the inequality.
Poisson summation and~\eqref{profiles} now yield
\[
 2g(y)=2G_M(\pi y)+p\log y+2\delta
       \le\sum_i\int_0^y(1-m_i^J(t))\frac{\dd t}t .
\]

Consequently $2(g(x)-\delta)+2n\mathcal P_P+b\mathcal D_J$
is bounded above by the sum over prefix coordinates of
\begin{equation}\label{profileintegral}
 \int_0^\infty\left(m-\mathbf1_{t\le1}
       +\sum_{j=1}^k b_j\mathbf1_{t\le y_j}(1-m)
       +2\Psi(m)\right)\frac{\dd t}t,\qquad m=m_i(t).
\end{equation}
Indeed, replacing $m_i^J$ by $m_i$ in the first three terms
gains at least $b\mathcal D_J$ in total, since the coefficient
is at least $b$. For the last term apply concavity on the spectral
measure in direction $e_i$.

Subtract $\lambda^{-1}\int f_r(m)\dd t$ at cost at most $c_r/\lambda$.
For a lower cutoff $\rho<y_1$, write each function of $m$ as its value
at zero plus the integral of its derivative from $0$ to $m$. The
coefficient of $\mathbf1_{u\le m}$ on interval $j$ is
$W_j(u)-tH(u)$, where the final interval extends from $y_k$ to
infinity. Its positive part extends up to $A_j(u)$. In particular
$W_1>0$, since $\Psi'(1)\ge-\eta$ and $\Psi'$ is decreasing. For sufficiently
small $\rho$, the first interval contributes
$W_1\log(A_1/\rho)-H(A_1-\rho)$ and the others give the same formula
with $y_{j-1}$ in place of $\rho$. The terms independent of $m$
contribute $\log\rho+\sum_{j=1}^k b_j\log(y_j/\rho)$.
After integrating in $u$ the $\log\rho$ terms cancel because
$\int_0^1 W_1=1-\sum_j b_j$. The remaining logarithms telescope to
the expression in~\eqref{prefix} by $W_{j+1}-W_j=b_j$.
Letting $\rho\downarrow0$ bounds~\eqref{profileintegral} by $2P_*$.
By Poisson summation $G_M(\pi x)=-p\log(x)/2-\delta+g(x)$, so
\begin{equation}\label{jointprefix}
 G_M(\pi x)+n\mathcal P_P+\tfrac b2\mathcal D_J
   \le p(-\tfrac12\log x+P_*).
\end{equation}

\paragraph{Accounting for the change of metric.}
Write $H_P,H_Q$ for the compressions of $H(L)$ to the two subspaces.
By~\eqref{comparison}, $H(L)\succeq H(J)\oplus0$ since
$f_r(C)=((I-(1-r)C)^{-1}-I)/(1-r)$ preserves matrix order. Put
\[
 M_0=H(J)^{1/2}J,\qquad
 \Delta=\tfrac12\log(\det H_P/\det H(J))\ge0 .
\]
We can replace the saving $b\mathcal D_J/2$ in~\eqref{jointprefix}
by $b\Delta-\eta\mathcal D_J$. Indeed $G_M(\pi y)\le G_{M_0}(\pi y)$
by metric order. With $g_0(y)=G_{M_0^*}(\pi/y)$, Poisson summation
gives $g(y)\le g_0(y)+\Delta$. Use this comparison \emph{after}
applying Lemma~\ref{lem:ratio} to $e^{d/2}M^*$, obtaining
\[
 g(x)-\delta\le\sum_j b_jg_0(y_j)-\log\det M_0-b\Delta .
\]
The first two terms are exactly the already weighted expression
estimated by~\eqref{profileintegral} on $J$ as the entire lattice.
This step requires no stability of $M_0^*$. Replacing the profile
integral of $J$ by $n\mathcal P_P$ costs at most $\eta\mathcal D_J$.
Indeed, writing $C_P$ for the compression of $C_a$,
\[
 \tr(P\Psi(C_a))\le\tr\Psi(C_P)
 \le\tr\Psi(C_J(a))+\eta\tr(C_P-C_J(a))
\]
by spectral Jensen in an eigenbasis of $C_P$ and eigenvalue order
$C_P\succeq C_J(a)$ with $|\Psi'|\le\eta$.
Taking this second bound with weight $A/b$ and~\eqref{jointprefix}
with weight $1-A/b$ gives the simultaneous saving
$A\Delta+(A/2)\mathcal D_J$, since $2A(b+\eta)\le b^2$.

\paragraph{The quotient.}
The metric on $QL$ giving the orthogonal quotient $T=K/M$
is the Schur complement $S=H_Q-R^{\mathsf T}H_P^{-1}R$,
where $R=PH(L)Q$ is the off-diagonal block.
Minimizing over the second block instead in
$H(L)\succeq H(J)\oplus0$ gives
$H_P-RH_Q^{-1}R^{\mathsf T}\succeq H(J)$.
The two determinant identities therefore give
$\Delta_Q=\tfrac12\log(\det H_Q/\det S)\le\Delta$.
Choose an eigenbasis of $H_Q$ and use the profiles $m_i$ of
$L$ as in~\eqref{profiles}. We have
\[
 \sum_{i=1}^{n-p}\int_0^\infty(m_i(t)-\mathbf1_{t\le1})\frac{\dd t}t
 = -2\log\det T-2\Delta_Q-\mathcal D_J .
\]
Indeed at common scalar cutoff $\pi$ subtract the section trace
identity from the full trace identity and use~\eqref{bal}. The new
cutoffs contribute $-\log\det H_Q$, and
$\det T=(\det L/\det J)\sqrt{\det S}$.

The positive-part argument of Lemma~\ref{weak}, with coefficient
$Z(u)>0$ in place of one, yields in each such direction
\[
 \int_0^\infty
 \left(m_i-\mathbf1_{t\le1}+2\Psi(m_i)/A\right)\frac{\dd t}t
 \le I_A .
\]
Indeed the cutoff is $c_r Z(u)/f'_r(u)$ and
$\int_0^1 Z(u)\dd u=1$. Sum over the directions and apply spectral
Jensen as in~\eqref{profileintegral} to obtain
\[
 n\mathcal P_Q\le(n-p)AI_A/2+A\log\det T+
                 A\Delta+(A/2)\mathcal D_J .
\]
The prefix saving absorbs the last two terms. Each squared scale
$e^v$ of $T$ lies in $[e^d,1.5]$, where $h(xe^v)+Av/2$ decreases.
Indeed $xe^v\le .78$ and for $0<y\le1$,
$-yh'(y)=1/2+h'(1/y)/y\ge1/4$.
To see the last inequality, for $t\ge1$ put
$\phi(t)=(t-1)/d_*+(t-1)^2/(30t)$. Then
$-th'(t)=d_* t\phi'(t)e^{-\phi(t)}/4$ decreases from $1/4$,
since $1/t+\phi''/\phi'-\phi'\le1+d_*/15-1/d_*<0$.
Summing the factor bounds of Lemma~\ref{lem:newtheta} gives
$G_T(\pi x)+A\log\det T\le (n-p)(h(xe^d)+Ad/2)$.
Finally $G_K(\pi x)\le G_M(\pi x)+G_T(\pi x)$ by summing
centered upper bounds on the fibers. Combining the estimates
proves~\eqref{jointresult}.\qed
\end{proof}

\paragraph{Finite upper bounds on the integrals.}
Assume $Z_0=\lambda(1+2\eta)>1$ and set
\[
 z_0=\min\{y_1,\lambda r^2(1-2\eta-\sum_j b_j)\}>0,\qquad
 L=\max(\log Z_0,-\log z_0).
\]
Since $|\Psi'|\le\eta$, we have $A_1\ge z_0$ and $A_{k+1}\le Z_0$.
At fixed $u$, $\Phi(u)$ maximizes its defining expression over
$z_0\le A_1\le y_1\le A_2\le\cdots\le y_k\le A_{k+1}\le Z_0$.
For any such fixed choices the second derivative in $u$ is bounded
below by $-K_*$, where
\begin{align*}
 R(q,w)&=\frac{4q^4(3+q^2)w^3}{(1-q^2)^3}
 +\frac{12q^2(1+q^2)w^2(w-1)}{(1-q^2)^2}
 +\frac{12q^2w(w-1)^2}{1-q^2},\\
 K_*&=\frac{6(1-r)^2(1+2\eta)}{r^4}
  +2m_0L\left(\overline{\sum_{i=1}^{7}4^{i-1}R(q_i,w_i)}+7\varrho\right).
\end{align*}
The bar denotes the mean over the two schedules and $7\varrho$
accounts for the quartic correction since $F'''(u)=-7+2u$. The first term follows by differentiating $H$ and using
$\sum_j(A_j-y_{j-1})\le A_{k+1}\le Z_0$. For the second,
$\log z_0\le\sum_j\log(A_j/y_j)\le\log Z_0$ by telescoping the
lower endpoints and using the upper endpoints, respectively.
The tail parabola has zero third derivative. The absolute third derivative of $\widetilde\psi_i$ is at most
$R(q_i,w_i)$ by the chain rule. In fact the first three derivatives
of $\log(1-q^2t^2)$ are largest in absolute value at $t=1$
and $|\Phi_w^{(k)}|\le k!\,w(w-1)^{k-1}$ for $k=1,2,3$.
Hence $\Phi(u)+K_*u^2/2$ is convex as a supremum
of convex functions. If $\mathcal T_m$ is the trapezoidal rule with
$m$ equal intervals on $[0,1]$, then
\begin{equation}\label{trap}
              \int_0^1\Phi(u)\dd u\le\mathcal T_m(\Phi)+K_* /(12m^2).
\end{equation}
Indeed the trapezoidal rule overestimates the integral of a convex
function, and its excess for $u^2$ is $1/(6m^2)$. We take $m=512$
in both parameter sets.

Use the same rule with $m=512$ for $I_A$. In the definition
of $\Phi$, omit all knots and weights, set $\lambda=c_r$ and
replace $\Psi$ by $\Psi/A$. The sole interval now has
$W_1=Z(u)>0$ and optimizer $c_r Z(u)/f'_r(u)$, so
\[
 \Phi(u)=Z(u)\log\frac{c_r Z(u)}{f'_r(u)}-Z(u),
 \qquad I_A=1+\int_0^1\Phi(u)\dd u .
\]
Thus~\eqref{trap} applies with $\eta,m_0$ replaced by
$\eta/A,m_0/A$ in $K_*$ and with
$z_0=c_r r^2(1-2\eta/A)>0$, $Z_0=c_r(1+2\eta/A)>1$ in $L$.

\subsection{Which inequality sets the time?}\label{equilibrium}
Fix both schedules, the precision parameters and $\lambda$. Set
$Z_*=15/8$, $d=-\log(xZ_*)$ and $E=U/(r^2c_r)$, where $U$ uses
the specified upper quadratures for $J_F,J_B$. Thus
$B_0=xE$ and $\Psi=x\psi$, with $E,\psi$ independent of $x$.
This is the largest admissible $d$ for these dual weights.
It minimizes the quotient expression at fixed $x$, since
$h(xe^d)+Ad/2$ decreases, and the section bound is independent of $d$.
By~\eqref{jointresult} the two complete-sum costs, in bits after
the square root, are
\begin{align}
 L(x)&=\frac{xE-\tfrac12\log x+P_*(x)}{2\log2},
 &R(x)&=\frac{xE+h(1/Z_*)+\tfrac A2(-\log(xZ_*)+I_A(x))}{2\log2}.
 \label{twofunc}
\end{align}
In this subsection the letters $L,R$ denote scalar functions.
The desired balance is
\begin{equation}\label{contact}
             P_*(x)=S_*(x),\qquad T_{\rm sum}=L(x)=R(x).
\end{equation}
The baseline contact lies between $.5045$ and $.5049$ in both cases. Here is why the contact
minimizes the upper bound for these fixed parameters.

First $L$ is convex. In~\eqref{prefix} write $A_j=x\alpha_j$
and $y_j=x/t_j$ for $j\le k$, and also write $A_{k+1}=x\alpha_{k+1}$.
The intervals for the $\alpha_j$ are fixed, including the unbounded
last one. The final logarithm contributes $W_{k+1}\log x$ in
addition to $W_{k+1}\log\alpha_{k+1}$. Its integral contributes
exactly $\log x$ since $\psi(0)=\psi(1)=0$. This cancels the
normalization. All remaining terms before maximization are affine
in $x$, so taking their supremum and integrating preserves convexity.

Next $R$ is strictly increasing. Writing $Z=1+2x\psi'/A$,
\[
 I_A'(x)=\frac2A\int_0^1\psi'(u)\log\frac{c_rZ(u)}{f'_r(u)}\dd u\ge0.
\]
Both factors are decreasing and the first has integral zero.
The sign follows by integrating the product of their differences
at two independent uniform points. Finally $E>.8>A/(2x)$.
For the remaining multiplier, the section objective is convex in
$1/\lambda$ by~\eqref{prefix}. An interior minimum for that variable
satisfies
\[
 \int_0^1 f'_r(u)\sum_j(A_j(u)-y_{j-1})\dd u=c_r .
\]
This follows by differentiation at the unique maximizing cutoffs,
including clipping by continuity. The computation uses fixed rational
multipliers and requires no exact stationarity.

The contact condition is specific to the upper bound. The use of a
maximum allows every dimension to incur the larger of the two costs.
There is no assertion that a lattice realizes either extremal profile.
\section{Parameters and numerical verification}\label{arith}

\paragraph{Exact inputs.}
The algorithm itself needs only $r,x$ and the time cap $T$,
besides the fixed list parameters in Section~\ref{search}. Compute
$q_i=q_4/4^{i-4}$ for $4\le i\le7$ and
$r=r_0(1+q_7/3)\prod_{i=1}^7(1+q_i)$ exactly. For the proof set
$q'_i=q_i$ for $i\ge4$, $q'_2=(1+q_2)(1+q_3)/(1+q'_3)-1$,
$d_0=\exp(1)/4$ and $d=-\log(15x/8)$.

The table gives the baseline parameters. For Theorem~\ref{main}
increase $x$ by $.0002$ and use the theorem's time caps, as proved in
Appendix~\ref{match}. All inputs are exact. The two cases use
$\gamma=.25597683$ and $\gamma=1/4$, respectively.
\begin{center}
\small
\begin{tabular}{@{}lrr@{\qquad}lrr@{}}
\hline
 & I & II & & I & II\\\hline
$r_0$&$.548285655248$&$.549046868491$&$x$&$.504814$&$.504742$\\
$q_1$&$.297890359307$&$.298117566482$&$\lambda$&$1.274760278151$&$1.271883639544$\\
$q_2$&$.110146211732$&$.110370375871$&$\theta$&$.456569637443$&$.449101563991$\\
$q_3$&$.031946957045$&$.032026027926$&$\delta$&$.118055648671$&$.095084374721$\\
$q_4$&$.008083440528$&$.008108758791$&$T$&$.57322$&$.57026$\\
$q'_3$&$.031006897579$&$.031121759497$&$A$&$.25$&$.25$\\
\hline
\end{tabular}
\end{center}

\begin{proof}[Proof of Lemma~\ref{geometryinterface}]
Take $\mathcal B=B_0+\mathcal P$. The length bound is
Lemma~\ref{radius}. By~\eqref{leak}, $\mathcal B$ lies between
$B_0$ and $B_0+.31\eta$. Lemma~\ref{weak} gives weak stability
of $K$ and hence~\eqref{guarantee3} by Lemma~\ref{lem:newtheta}.
Finally~\eqref{jointresult} gives
\[
 \frac{\mathcal B+G_K(\pi x)/n}{2\log 2}\le
 \frac{B_0-\tfrac12\log x+\max(P_*,S_*)}{2\log 2} .
\]
The following outward bounds are obtained using the stated
quadratures. The last row uses the unrounded intermediate intervals.
\begin{center}
\begin{tabular}{@{}lrr@{}}
\hline
Quantity & I & II\\\hline
$B_0$ & $[.44249714,.44249715]$ & $[.43842062,.43842063]$\\
$\eta$ & $.106755213$ & $.106834073$\\
$B_0+.31\eta$ & $.475591265$ & $.471539189$\\
$P_*$ & $.010357554$ & $.010261744$\\
$S_*$ & $.010358265$ & $.010262760$\\
Complete tuples, in bits divided by two & $.573210174$ & $.570252136$\\
\hline
\end{tabular}
\end{center}
This proves the two strict inequalities, uniformly in $L$.\qed
\end{proof}

\setlength{\arraycolsep}{5pt}
\paragraph{Certifying the contact.}
We enclose the exact integrals in~\eqref{twofunc} from both sides.
If $F(u)+Ku^2/2$ is convex, the midpoint rule on $m$ equal
panels gives $\int_0^1 F\ge\mathcal M_m(F)-K/(24m^2)$
by Jensen's inequality on each panel. Use $m=256$ for this lower
bound, using the odd nodes of the upper rule~\eqref{trap}.
Write $x_0$ for the tabulated $x$ and $x_\pm=x_0\pm.000006$.
In both cases the verifier certifies
\[
 L(x_-)>R(x_-),\quad L(x_+)<R(x_+),\quad
 L(x_+) > L(x_0+.002).
\]
Convexity makes $L$ strictly decreasing up to $x_+$.
Together with increasing $R$, this proves a unique minimizing
contact in $[x_-,x_+]$ on the admissible interval.
The maximum of $L(x_+)$ and $R(x_-)$ bounds its value from below.
The value at $x_0$ bounds it from above. Outward rounding gives
\[
 \begin{array}{c|c|c}
  &\min_x\max(L,R)& L(1/2)\\\hline
 {\rm I}&[.5732088,.5732102]&[.5733368,.5733376]\\
 {\rm II}&[.5702505,.5702522]&[.5704062,.5704070]
 \end{array}
\]
Thus setting $x=1/2$ would lose precision even before the last
refinement. The loss is for this fixed certificate only.
\paragraph{Reproduction.}
Run \texttt{python3 check.py} in the source directory.
The scripts use only the Python standard library.
The checks of the transport test, the determinant remainder, the
signed integral weights, both parameter sets and the final two
quadratures are in \texttt{verify.py}. The scripts
\texttt{laplace\_check.py}, \texttt{thermal.py}, \texttt{ratio.py}
and \texttt{lists.py} check the auxiliary entropy estimate, the
mass bound, the 32 dual coefficients and the list inequalities.
The additional schedule in Appendix~\ref{qramsmall} is checked by
\texttt{qram.py}. The test of the limitation on the transport method uses \texttt{lawcert.py}. The scripts certify scalar inequalities. The analytic arguments
and the algorithm are outside the scope of these checks.

\paragraph{Gaussian mass bound.}
Bisect $s=1/y\in[0,1]$ until the upper endpoint of the final bound
in Appendix~\ref{heat} is strictly below $1-.0001$. Use $r=1/5$ throughout.
For $s\le.04$ use $0\le t\le y e^{-(y-1)}\le25e^{-24}<10^{-8}$.
To reduce cancellation write $E(z)=e^z-1-z$, evaluating it at
the endpoints and also at zero when present. Put
$w=\ell q(L(tsq)-1)$. For $y-q\ge1$ use
\[
 P_s(r)=E\big(q(1/c+b-bs^2/(1-sq))\big)-bq^2s^3/(1-sq)-w .
\]
This form has no singularity at $s=0$. For $y-q\le1$ put
$x=y-1$, $d=q-x\ge0$, $X=x(1/c+b(1-s))$ and
$Y=X-d(1/c+bd)/(1-d)$. Expanding the reciprocal formula gives
\[
 P_s(r)=E(Y)-bx^2s^2-db(1-s^2)-\frac{d^2(1/c+b)}{1-d}
       +\frac{2d}{c}(L(d)e^X-1)-w .
\]
At crossings enclose both branches, restricting $d$ to nonnegative
values in the second. For $|u|\le1/4$, approximate $L(u)$ by
$\sum_{k=0}^{18}u^k/(k+1)$ with error at most $4/(3\cdot20\cdot4^{19})$
by the geometric series. Subdivide if a range check fails.
The calculation accepts 577 dyadic intervals.

\paragraph{Interval arithmetic.}
Following the inclusion principle of interval arithmetic~\cite{MKC},
\texttt{thermal.py} and \texttt{verify.py} round outwards on a grid of spacing $10^{-36}$.
For $\exp(x)$ the first script divides by 256, evaluates the
degree-14 Taylor polynomial on $[-1/4,1/4]$ with absolute error at
most $2/(4^{15}15!)$ and squares eight times. The second divides
nonnegative arguments by 16, uses degree 56 on $[0,1]$ with remainder
at most $2/57!$, and squares four times. It uses reciprocals for
negative arguments. In the evaluations of $h$ it first halves the
exponent and then squares the result to stay within this range.
For $\log z$, put $v=(z-1)/(z+1)$ and use
\[
 \left|\log z-2\sum_{k=0}^{m-1}\frac{v^{2k+1}}{2k+1}\right|
 \le\frac{2|v|^{2m+1}}{(2m+1)(1-v^2)} .
\]
The script \texttt{verify.py} scales $z$ by powers of two to $[1,2]$ and uses $m=48$,
$|v|\le1/3$. It computes $\pi=16\arctan(1/5)-4\arctan(1/239)$
with 48 alternating terms and the first omitted term as error bound.

\section{Two spectral paths for the first covariance shift}\label{match}

The cost of complete tuples can be reduced further. We use the
same search and the same two parity schedules. The change concerns
one of the 120 rows of the length proof, namely the primed row at
level two. It has multiplicity one and the largest shift $d=q_1^2$.
For this row only, put $z=\zeta$, $N=\Phi_z(C)$ and
$I=[t_1,t_0]=[\log(z(1-d)),\log z]$. The symbol $I$ also denotes
the identity when used as a matrix.

\subsection{Changing the path, keeping the endpoints}
The earlier path $I-sN$ moves all eigenvalues for the entire
interval $0\le s\le d$. Instead, move each eigenvalue at unit
speed until it reaches its destination. This gives
\[
 X(s)=I-\min(sI,dN),\qquad
 X(0)=I,\qquad X(d)=I-dN ,
\]
where the minimum is spectral. The gain we have to estimate depends
only on the endpoints. With $u=1-s$ and $t=\log(zu)$, let
$P_s=\mathbf1_{dN>sI}$. At almost every $s$, $X'(s)=-P_s$.
On $\operatorname{im}P_s$ the matrix $X(s)$ agrees with $uI$,
so $P_sR_{X(s)}=P_sR_{uI}$ by the resolvent formula. In contrast,
$S_{X(s)}$ need not commute with the projection. We only use
$S_{X(s)}\preceq S_{uI}$, which follows from $X(s)\succeq uI$
and covariance monotonicity. Thus
\[
 -u\frac{\dd}{\dd s}\mathcal D(X(s))
 \ge \tr P_s(\Phi_{e^t}(C)-C_{bu}).
\]
In the positive part of this row the weight $W_+(c)$ becomes
\[
 W_{\rm cl}(c)=\mathbf1_{p>s/d},\qquad p=\Phi_z(c),\qquad
 \bar W_{\rm cl}=\frac{z(d-s)}{zd-(z-1)s}.
\]
Indeed the threshold in $c$ is $s/(zd-(z-1)s)$. The primitive
of the indicator is the positive part above this threshold.
Its supporting line gives the trace inequality of
Appendix~\ref{sec:radius} by the same eigenbasis argument, also
at the kink. We keep $t\bar W_{\rm cl}$ but lose the positive
remainder $D(t)/(2z)$. For the moment leave the reflected interval $J$ unchanged.

\paragraph{The constant term.}
In the notation of~\eqref{as:gain}, the signed density and constant
are now $w_{\rm cl}=w-z^{-1}\mathbf1_I$ and $\chi+\Delta_+$,
where we take the following explicit lower bound for the increment.
Let $h_+=(t_0-t_1)/65536$, $t_j'=t_1+jh_+$ and use $s=1-e^t/z$
when evaluating either weight. Set
\[
 \Delta_+=h_+\sum_{j=0}^{65535} t_j'\bar W_{\rm cl}(t_j')
 -\int_I\left(t\bar W_+(t)-\frac{K(t)t^2}{2z}\right)\dd t .
\]
The left endpoint sum is a lower bound since both nonnegative
factors increase with $t$. The term containing $K$ occurs because
the signed density multiplies $V(t)=D(t)+K(t)t^2$.

\paragraph{The scalar term.}
Here write $x'=1-c$, $\delta=1-1/z$, $r_s=1-1/(z(1-s))$ and
$f(s)=r_s/(1-s)$. The clipped scalar contribution per eigenvalue is
\[
 cx'\int_0^{dp}\frac{f(s)}{1-r_s x'}\dd s .
\]
Let $\rho_I=\int_0^d f(s)\dd s$ and
$D_i=((i+1)/z-1)d^{i+1}/(i+1)$ for $i=1,2$.
We claim that this contribution is at least
$c^2x'(\rho_I+\sigma_I x')$, where
\[
 \sigma_I=\delta\rho_I+\int_0^d f(s)r_s\dd s
                          +\frac{D_1+2D_2}{z}.
\]
Indeed, both $f$ and $r_s$ are decreasing and nonnegative. Expanding
the denominator to first order bounds the integral from below by
$\int_0^{dp} f(s)\dd s+x'p\int_0^d f(s)r_s\dd s$.
The convergent series
\[
 f(s)=\delta-\sum_{i\ge1}((i+1)/z-1)s^i
\]
gives
\[
 \int_0^{dp} f(s)\dd s-p\rho_I
 \ge p(1-p)\big(D_1+D_2(1+p)\big),
\]
since every omitted term in the difference is nonnegative.
Now $p/c\ge1+\delta x'$ and
$p(1-p)/(cx')=z(1-\delta p)^2$ in the interior.
The product of this last ratio and $D_1+D_2(1+p)$ is decreasing
by $D_2<2\delta(D_1+D_2)$, checked for both parameter sets.
Its value at $p=1$ gives the claim. The endpoints follow by continuity.

Replacing the distinguished positive integral in the quartic test
following~\eqref{as:gain} by $\sigma_I$ makes the sum at least
$\varrho/4$. The new scalar function is therefore
$F_{\rm cl}(c)=c^2(1-c)(1+(1-c)/4)$.

\subsection{Two weights for the reflected shift}
There is a smaller saving on $J=[h_1,h_0]$ in the same row.
Write $e=d'$, $v=g+s$, $h=-\log(zv)$, and choose $s_*=eg/(2g+e)$.
This cuts $[0,e]$ into two intervals of equal measure for
$\dd s/v^2$. The new weight is larger on the first interval,
where $h$ is larger. Put
\[
 b(c)=p+ep^2(1-p),\quad D_*(c)=zc-b(c),\quad
 G_*(c)=\min\{D_*(c),z-1-D_*(c)\},
\]
and take $W(s,c)=b(c)+G_*(c)$ up to $s_*$ and $b(c)-G_*(c)$
afterwards. The derivative estimate for $W_-$ at $s=e/2$ gives
$b'\le z$, while $b'\ge(1-e)/z>z/2$.
Thus $D_*$ increases from zero to $z-1$. The two weights are
$\min(zc,2b(c)-zc+z-1)$ and $\max(2b(c)-zc,zc-z+1)$.
Both increase from zero to one with slopes at most $z$.
In particular the same upper Taylor bound applies, with unchanged
coefficient of $D(h)$.

To justify this choice, let $k=1-(1-g)p$ and define a path
$gI+\ell(s,C)$ by spectral calculus, with
\[
 \frac{\ell(s,c)}{k(k+p\ell(s,c))}
   =\int_0^s\frac{W(t,c)}{(k+tp)^2}\dd t.
\]
The left side increases with $\ell$ and equals the integral with
weight one up to $\ell$, so $0\le\ell(s,c)\le s$. In the reflected
tangent comparison use $E=sI-\ell(s,C)$. The multiplier $M_-$ has
eigenvalue $(k+sp)/(k+p\ell)$, whose square times $\partial_s\ell$
is precisely $W(s,c)$. This gives the required derivative estimate.

We check the endpoint and the scalar gain together. Relative to the
reference measure $\dd s/v^2$, the density $v^2/(k+sp)^2$ increases
since $k-gp=1-p\ge0$. Hence the first interval carries at most
half the weight in the path integral. The weighted average of $W$
is at most $b(c)\le p(k+ep)/(k+ep^2)$, where the last inequality
uses $e<1-g$ and $k+ep^2\le1$. Consequently $\ell(e,c)\le ep$.
Complete the path by a line segment to $gI+eN$. Its contribution is
nonnegative because $\nabla\mathcal D\preceq0$ along that segment.
For the scalar term the measure is
$(c-\Phi_{zv}(c))\dd s/v$. Its density relative to $\dd s/v^2$ is
\[
 \frac{c(1-c)v(1-zv)}{1-c+zvc}.
\]
It decreases since $2zg>1$. The first interval now contributes at
least half the mass, so the average weight is at least $b(c)\ge p$.
This preserves the earlier scalar estimate, which only used $p$
as a lower bound for $W_-$.

Put $h_*=-\log(z(g+s_*))$. The new value of $2\int_J h\bar W\dd h$
is
\[
 (h_0^2-h_1^2)\bar b+(h_0^2+h_1^2-2h_*^2)\bar G_* .
\]
The coefficient of $\bar G_*$ is positive. We use $\bar G_*\ge.0295$,
verified on 512 equal panels by taking the smaller of $D_*$ at the
left endpoint and $z-1-D_*$ at the right. Compute $\bar b$ from the
same two primitives as in Appendix~\ref{sec:radius}.
Denote the resulting lower bound minus $2\int_J h\bar W_-\dd h$
by $\Delta_-$. The increase in the constant term from the two
paths is $\Delta_\chi=\Delta_++\Delta_-$. In case II these terms
are approximately $.000899$ and $.000045$, respectively.

All other rows and $\varrho$ are unchanged. Before estimating the
signed remainder, we have proved
\begin{equation}\label{clgain}
 \int_0^\infty \mathcal G_b\frac{\dd b}b
 \ge n(\chi+\Delta_\chi)
   +\varrho\int_0^\infty\tr F_{\rm cl}(C_b)\frac{\dd b}b
   +\frac n2\int_0^\infty w_{\rm cl}(t)V(t)\dd t .
\end{equation}
The last integral can no longer be discarded by the first moment
argument. For both sets of parameters $\int t w_{\rm cl}(t)\dd t<0$.

\subsection{Controlling the signed remainder}
Use $m=160$, $s=.001$, $a_0=.15$ and
\[
 v_i=-\frac{m-i}{m^2}\quad(1\le i\le m).
\]
In particular $v_m=0$. We verify the scalar inequality
\[
 L(z'):=\int (t-z')_+ w_{\rm cl}(t)\dd t
       \ge a_0\sum_{i=1}^m v_i(is-z')_+\qquad (z'\ge0).
\]
For $z'\ge.15$ the left side vanishes and the right side is
nonpositive. Otherwise use a grid of spacing $s$, subdividing
the first interval into four equal parts. To evaluate $L$,
each interval $[l,r]$ of density $b$ contributes
$b((r-z')_+^2-(l-z')_+^2)/2$. The right side is affine on each
panel. At both ends of a panel of length $h$ the difference exceeds
$h^2/8$ times the sum of all positive densities meeting that panel.
This covers the chord error, since $L'$ is absolutely continuous
and $L''=w_{\rm cl}$ almost everywhere.
Integrating the inequality against $V''$ and using
$V(0)=V'(0)=0$ yields
\[
 \int w_{\rm cl}(t)V(t)\dd t\ge a_0\sum_{i=1}^m v_i V(is).
\]

Throughout the rest of this appendix recompute the quantities
of Lemma~\ref{radius} and Appendix~\ref{joint} with
$\chi+\Delta_\chi$ and $F_{\rm cl}$ in place of $\chi$ and $F$.
The scalar properties of $\Psi$ remain valid, since
$F_{\rm cl}''\ge-7/2$, and the third derivative bound now uses
$|F_{\rm cl}'''|\le9$. Denote the original quantities by a superscript
$\mathrm{old}$ when needed. The length estimate obtained from
\eqref{clgain} is
\[
 \pi x H(L)[w]\le n(B_0+\widehat{\mathcal P}),\qquad
 \widehat{\mathcal P}
 =\mathcal P-\frac{\sigma}2\left(B+\frac{\mathcal Q(M)}n\right),
\]
where $M(y)=C_{\exp y}$ and
\[
 \sigma=a_0 m_0,\qquad B=\sum_i v_i K(is)(is)^2,\qquad
 \mathcal Q(X)=\sum_i v_i\int\|X(y+is)-X(y)\|_{\rm F}^2\dd y .
\]
Since $v_i\le0$, the correction increases the bound. It must be
included when using the new $B_0$ and $\Psi$.

\paragraph{Why a triangular sequence?}
Write $S_t X(y)=X(y+t)$ and $R=\sum_i v_i(2I-S_{is}-S_{-is})$.
For square-integrable $E$, expansion of squares gives
\[
 \mathcal Q(E)+\|E\|_2^2
 =\left\|\frac1m\sum_{i=0}^{m-1}S_{is}E\right\|_2^2\ge0 ,
\]
where the norms integrate squared Frobenius norms over the line.
Indeed the moving average contains $m-i$ pairs at separation $i$.
For any diagonal step function $U$ in the combined prefix and
quotient bases, equal to $I$ far to the left and zero far to
the right, take $E=M-U$. Then
\[
 \mathcal Q(M)\ge
 \int\tr\big((RU)(2M-U)-(M-U)^2\big)\dd y .
\]
To see this, expand the differences and move shifts to the other
factor in the cross terms. All first differences of $U$ have
bounded support and $E$ has Gaussian tails by duality. Neither
$M$ nor $U$ needs to be square-integrable.

\paragraph{Scalar bounds.}
In direction $e_i$ use the log coordinate $z=y-\log(\pi\lambda_i)$.
The diagonal entry of $U$ is $u_j$ for $js\le z<(j+1)s$,
using one sequence per block. Let $\omega_j=\sum_i v_i(2u_j-u_{j+i}-u_{j-i})$.
In the two blocks choose
\[
\begin{array}{c|cccc}
 &a&\beta&k&\tau(z)\\\hline
 P&1&1-A/b&1/\lambda&\sum_{i:\, y_i\ge e^z}b_i\\
 Q&A&1&A/c_r&0 .
\end{array}
\]
Let $J_P,J_Q$ be the respective integrals over $z\in\mathbb R$ of
the maximum over $0\le u\le1$ of
\begin{align*}
 &\beta\big((a-\tau(z))u+\tau(z)-a\mathbf1_{z<0}
                     +2\Psi(u)-k e^z f_r(u)\big)\\
 &\qquad +\sigma\big((u-u_j)^2-\omega_j(2u-u_j)\big).
\end{align*}
In~\eqref{jointresult} with $\widehat{\mathcal P}$ the following
constants suffice.
\begin{align*}
 \widehat P&=(1-\beta_P)P_*+
           (\beta_P c_r/\lambda+J_P-\sigma B)/2,\\
 \widehat S&=S_*+\big(A(1-I_A)+J_Q-\sigma B\big)/2 .
\end{align*}
To see this, leave the second prefix estimate, of weight $A/b$,
unchanged. In the first estimate and in the quotient, retain the
spectral measure of $C_{\exp y}$ in each direction instead of
applying Jensen. The linear profile term then averages $u$, the
profile correction averages $\Psi(u)$ and the subtracted term
averages $f_r(u)$. Its normalization is exact by the definition
of the metric eigenvalue. The bound for $\mathcal Q(M)$ contributes
the second line above because $U$ and $RU$ are diagonal in these
coordinates. In particular
$\langle e_i,(M-U)^2e_i\rangle$ is the spectral average of
$(u-u_j)^2$, including the contributions from off-diagonal entries
of $M$. The full $\Psi$ is used here with both schedules, including
their common first term. All row multiplicities enter $w_{\rm cl}$ before
the kernel comparison. Maximizing over the spectral variable now gives the
displayed integrals. The discrepancy and determinant charges in
Appendix~\ref{joint} are unchanged.

\paragraph{Reproducing the finite bounds.}
Take $N=1024$. In each block use $u_j=1$ for $j<-2500$ and
$u_j=0$ for $j\ge1000$. On the remaining grid intervals take
$u_j=i/N$ by binary search for the largest $i\in\{1,\ldots,N\}$
with
\[
 a-\tau(js)+2\Psi'(i/N)>ke^{js}f_r'(i/N)
\]
and zero by default. This is just a choice of reference function,
so the test need not be exact when its two sides nearly coincide.
Check that the first and last $m$ entries are constant as in
the adjoining tails. Thus $\omega_j=0$ outside the grid even
after all shifts by up to $m$ positions. At every interior index
the formula for $\omega_j$ uses the stated extension by ones to
the left and zeros to the right. With $d_0'=\max(2\eta,\sigma/\beta)$
also check
\[
 a-\tau(-2.5)-d_0'>ke^{-2.5}/r^2,\qquad
 ke>a+d_0'.
\]
These checks make $1$ and $0$ maximizers on the left and right
tails respectively, by $\Psi(u)\le\eta u(1-u)$ and
$1\le f'_r\le1/r^2$. The tails therefore add $-\beta ke^{-2.5}/r$
and zero.

Split $[-2.5,1]$ at the grid and the knots $\log y_i$. On each
panel use one-sided endpoint values, maximizing on the $u$-grid,
and apply the trapezoid rule in $z$. Compute $\Psi(i/N)$ by
integrating $\Psi'$ from zero by trapezoids. If $R_3=m_0(\overline{\sum_{i=1}^{7}4^{i-1}R(q_i,w_i)}+9\varrho)$ bounds
$|\Psi'''|$ as above, put $M_1=\beta ke/r$ and
$M_2=2\beta(2\eta+R_3/2)+2M_1(1-r)/r^2$. Add to each integral
\[
 3.5\left(\frac{2\beta R_3}{12N^2}
       +\frac{M_2}{8N^2}+\frac{M_1s^2}{12}\right).
\]
The first term covers integration of $\Psi'$. The next
covers linear interpolation in $u$ since the second derivative
is at least $-M_2$. Here $|\Psi''|\le 2\eta+R_3/2$ by comparison
with its mean. Finally the second derivative in $z$ at fixed $u$
is at least $-M_1$, so adding $M_1 z^2/2$ before maximizing gives
a convex function. This proves the last error bound.
\paragraph{Completing the improved time bound.}
Write $x_c=x_0+.0002$ with the $x_0$ of Appendix~\ref{arith}.
Use $x_c$ throughout the algorithm, including the list construction.
At this common $x$ take
\[
 \mathcal B=\min\{B_0^{\rm old}+\mathcal P^{\rm old},
                       B_0+\widehat{\mathcal P}\}.
\]
Both terms bound the energy per dimension. For the first, the
earlier length bound simply scales with $x$. This gives
$\mathcal B\le B_0^{\rm old}+.31\eta<.48$. For the lower bound,
$B_0^{\rm old}\ge B_0>.41$, both scalar profiles are nonnegative,
and $\widehat{\mathcal P}\ge\mathcal P$.
In the following let $E=(U^{\rm old}-\Delta_\chi)/(r^2c_r)$,
so $B_0=xE$. Using the second estimate to bound the number of
complete sums proves Lemma~\ref{geometryinterface} with the new
time cap provided
\begin{equation}\label{matchtime}
 \max(\widehat L,\widehat R)
 =\frac{xE-\tfrac12\log x+\max(\widehat P,\widehat S)}{2\log2}<T,
\end{equation}
where $\widehat L$ uses $\widehat P$ and $\widehat R$ uses $\widehat S$.
At $x_c$ the unrounded estimates give the following upper bounds.
\[
 \begin{array}{c|c|c|c|c}
 &x_c&\widehat P&\widehat S&\max(\widehat L,\widehat R)\\\hline
 {\rm I}&.505014&.010473024&.010472540&.572858363\\
 {\rm II}&.504942&.010377850&.010376861&.569898714
 \end{array}
\]
This proves the time bounds of Theorem~\ref{main}.
The reflected change alone subtracts
$x_c\Delta_-/(2r^2c_r\log2)$ from both costs in~\eqref{matchtime}.
In case II, keeping the original reflected path and the same clipped
positive path would give an upper estimate of $.569919$.
Appendix~\ref{qramsmall} reduces the size of the tables read coherently.

\paragraph{Size of the three entropy improvements.}
For a comparison at fixed parameters, keep $x=x_c$, the metric,
the two schedules and the covariance correction unchanged. In the
notation of Appendix~\ref{as:update}, put
\[
 a_c=\frac{x_c}{2(\log 2) r^2c_r},\qquad
 H_B=2P_{\chi_0} h(\alpha_1)+(1-\theta)
 \int_0^s h(\alpha_1 e^v)\dd v.
\]
Here $s=\log(y_\theta/\ell_-)$ locally. Each increment to $U_{\rm cap}$
adds $a_c$ times that increment to both terms of~\eqref{matchtime}.
The table shows how much the indicated refinements subtract from
that expression, rounded to the nearest $10^{-8}$ using the same
upper quadratures as in Appendix~\ref{as:update}.
\begin{center}
\small
\begin{tabular}{@{}llrr@{}}
\hline
Refinement & Decrease in the estimate & I & II\\\hline
Second midpoint & $a_c(\mathcal J(R)-\mathcal J(2R))/2$
 & $.00061553$ & $.00048785$\\
Joint middle and outer mass & $a_c H_B$
 & $.00016019$ & $.00016168$\\
Shifted prefix mass & $a_c\rho_F J_F$
 & $.00004922$ & $.00007077$\\
\hline
\end{tabular}
\end{center}
To see the first comparison, stop after one midpoint. Conditional
on $\Pi$, the expected squared norm of the half-difference equals
half the variance trace. Bound the entropy of $X_B$ given $\Pi,X_T$
directly on translates of $2L_B$ at precisions $bR/(2\mu_i)$.
This would give $\mathcal J(R)$ in place of its average with
$\mathcal J(2R)$. For the second comparison, first use the joint
estimate without transferring the prefix. Bounding each remaining
$\phi$ in the middle correction by $h$, using $T(1/v)\le h(v)$,
would add $H_B$ to the cap. The linear bound
in the proof of~\eqref{momtests} absorbs that correction. Finally
the transfer reduces the separate charge $J_F$ to $(1-\rho_F)J_F$.
These are differences of explicit bounds at one choice of parameters.
Optimizing the parameters separately changes those differences.

\paragraph{Locating the final contact.}
Keep the reference sequences computed at $x_c$ and translate their
logarithmic coordinate by $\ell=\log(x/x_c)$. In the integrals write
$z=z'+\ell$. The knots now stay fixed in $z'$ since $y_i=x/t_i$.
The cutoff term $-a\mathbf1_{z<0}$ contributes $\beta a\ell$
relative to the cutoff at $z'=0$. In the section this logarithm
cancels the $\beta_P$ fraction of the normalization and the remaining
fraction cancels as in Appendix~\ref{equilibrium}. In the quotient
the term $A\ell$ cancels the varying part of $Ad$.
All other terms at fixed $u$ are affine in $x$ because $e^z$,
$\sigma$ and $\Psi$ scale linearly. Thus both cost functions are
convex. Here the integrals defining the correction are exact, with
the same fixed upper estimate of $U$ as before.

For a lower bound at $x_c$, test one constant $u$ per panel.
Use the endpoint average of $e^z$ as an upper bound on its mean,
since its coefficient is negative. Maximize over the grid, subtract
the integration error for $\Psi'$ and use the midpoint bound for $P_*$.
At $x_c\pm.002$ use only upper bounds, replacing $k$ by $kx/x_c$
throughout the quadrature and tail checks and adding $\beta a\ell$
to each integral.

For either cost $F$ let $[l,h]$ enclose $F(x_c)$ and
$H_\pm$ bound $F(x_c\pm.002)$ from above.
Convexity implies for $0\le t\le1$
\[
 (1+t)l-tH_\mp\le F(x_c\pm.002t)\le(1-t)h+tH_\pm .
\]
At $x_\pm=x_c\pm.000006$ these inequalities give
\begin{align*}
 \widehat L(x_-) &> \widehat R(x_-), &
 \widehat L(x_+) &< \widehat R(x_+),\\
 \widehat L(x_+) &> \widehat L(x_c+.002),&
 \widehat R(x_-) &> \widehat R(x_c-.002).
\end{align*}
Thus $\widehat L$ decreases up to $x_+$ and $\widehat R$ increases
from $x_-$ onwards. The unique minimizing contact
$\boxed{\widehat P(x)=\widehat S(x)}$ satisfies $|x-x_c|<.000006$.
Bound the minimum below by $\max\{\widehat L(x_+),\widehat R(x_-)\}$
and above by the cost at $x_c$. For $x=1/2$ extrapolate the secant
from $x_c$ to $x_c+.002$ to the left.
\[
\begin{array}{c|c|c}
 &\min_x\max(\widehat L,\widehat R)&\widehat L(1/2)\text{ exceeds}\\\hline
 {\rm I}&[.5728573,.5728584]&.57294\\
 {\rm II}&[.5698976,.5698988]&.57001
\end{array}
\]
These intervals hold for fixed schedules, multiplier and translated
reference functions. They give no time lower bound for CVP.
\section{Smaller quantum-addressable tables}\label{qramsmall}
The batch sampler still uses $2^{n/2+o(n)}$ classical space.
Only the completed lists need coherent access. Here we give a
variant of Section~\ref{search} which reduces their common
exponent to $q=.48$ at the same total time bounds. Use the
following upper limits on $B$ and exponents $\tau$ for list
preparation and internal search.
\[
 \begin{array}{c|ccc}
 &B_{\max}&\tau&T\\\hline
 {\rm I}&.477&.57219&.57286\\
 {\rm II}&.4721&.56984&.5699
 \end{array}
\]
Indeed, at $x_c$ the upper estimate $B_0^{\rm old}+.31\eta$ is below
$.475780$ and $.471727$, respectively. Use every multiple of $1/n$
in $[.40,B_{\max}]$ and include $B_{\max}$ itself, so there is still
a guess within $1/n$ from above. Keep the complete-tuple term
in~\eqref{randomtime} unchanged. We give the changes to the
argument, since the simpler bound based on a factor two per
shared label would be insufficient at this list size.

Take $z=.5141$ and $c=.4911$.
Use eighteen lists with $M=2^{\lceil qn+\sqrt n\rceil}$ labels each.
Set $\alpha=(1-c)/(1-z^{13}+48z^{17})$ and take
\[
 t_1=c,\quad t_i=\alpha(1-z)z^{i-2}\ (2\le i\le14),
 \quad t_{15}=\cdots=t_{18}=12\alpha z^{17}.
\]
Take $e(i)=\min(i,16)$, $\sigma=2\tau-B/\log 2$ and
\[
 D_i=iq+\sigma,\quad d_i=.85t_i\quad(1\le i\le15),\qquad
 D_{16}=18q-B/\log 2,\quad d_{16}=t_{18}/4.
\]
All indices have exponent above $.29$. As in~\eqref{dualaverage},
with $.29$ replacing $.35$, the exponent at $d_i$ is below $-.04$.
The minimum width $s\sqrt{t_i/2}$ exceeds $.006$, and
$\min t_i=4d_{16}$. Write $\delta_h$ for the rejection height, to distinguish it from the first weight $c$. Use
$\delta_h=2^{-\lceil(\tau-q)n+\sqrt n\rceil}$ on the first fifteen lists,
with the same number $2^{\lceil(\tau-1/2)n+3\sqrt n\rceil}$ of batches
per list as before. For the unwanted dual fibers we have
$\tau-q<.10$ and
\[
 B+h(1/t_i)-\tfrac12\log(2t_i)-(i-1)q\log2<(3\tau-1)\log 2
 \qquad(1\le i\le15).
\]
Indeed, substitute $D_i$ at $d=t_i/2$ and multiply by the height.
Here $h(2x/t_i)\le h(1/t_i)$ and $1/p=O(\delta_h)$ for every
nontrivial character order $p$ in the sampling argument.
The expected number accepted across the batches is at least
$\Omega(2^{qn+2\sqrt n})$ on the good event, so the binomial tail
estimate still supplies all $M$ entries.
The internal prefix bound is
$M^{18-i}\Delta_{16}/\Delta_i=2^{2\tau n+o(n)}$ for $1\le i\le15$.
Both free levels are smaller. As before we average the ideal
laws over all shifts, charging failures of the coupling separately.
The single-tuple kernel and the shell test apply with $16$ in place
of $10$, since $\min t_i=4d_{16}$. The expected number of hits and the
bound on complete tuples retain their original exponents.

For overlaps use the same $F$ and $u$ as before. Write $b_i$ for
the full suffix weight from $i$ and call a position free if the
two labels differ. For $1\le i\le15$ we have
\[
 \frac{b_i}{t_i}<2^{4\tau},\qquad
 \frac{b_{i+1}}{b_i}\ge\frac{d_i}{2t_i},\qquad
 \frac{b_{i+1}}{b_i}\ge 2^{-2q}\quad(i\ge2).
\]
Suppose first that the last free position is $\ell\le15$.
Telescoping as before gives
\[
 F/u\le(b_\ell/t_\ell)
 \prod_{\substack{i<\ell\\i\ {\rm shared}}}b_i/b_{i+1}.
\]
The shared positions after $\ell$ pay for the first factor and the
determinant ratio, since $D_{16}-D_\ell=(18-\ell)q-2\tau$.
Otherwise, let $j$ of the last three positions be free. Their weights
are equal and all their difference merges have inflation one.
Start the telescoping at position $16$ with the factor
$b_{16}/(jt_{18})=3/j\le2^{2q(3-j)}$. This is covered by the
$3-j$ shared labels there, and the determinant ratio is one. Indeed
$d_{16}/(2q_j)\le1/4$ at each merge of two of the last three
positions when free, with $q_j$ as in Section~\ref{search}.
In both cases every remaining shared label except the first covers
its own factor. If position one is shared, then $1-u\ge c$, and
\[
 -\tfrac12\log(1-c)<q\log 2+(.5-B)c .
\]
Thus the shell test pays for the excess with strict slack.
All nonempty proper overlaps again contribute negligibly and disjoint
pairs have $F=1$. The numerical inequalities above are verified
using rational arithmetic in \texttt{qram.py}.

Thus $18M$ labeled records, together with the polynomial-size
lattice and shift data, suffice for coherent queries. The larger
classical sampling workspace can be released before backtracking.

\clearpage
\section{From a batch to one Gaussian sample at any width}\label{bitbatch}

We prove Lemma~\ref{lem:sample}. The key point is that we may try
several superlattices without knowing which satisfy the smoothing
condition. Even a trial below smoothing can contribute a valid sample.

\paragraph{The batch theorem.}
Write $\eta_\epsilon(J)$ for the least $u>0$ with
$\rho_{1/u}(J^*)\le1+\epsilon$. For the batch algorithm of Aggarwal et al.%
~\cite[Theorem~2]{ADRS} we need a guarantee even below smoothing.
Definition~5.1 and Theorem~5.11 of the full version identified
on the first page of~\cite{ADRS} give the following precise statement.
All subsequent references to~\cite{ADRS} in this appendix use that numbering. On a rank-$m$ lattice at width $b>0$, with
$\kappa=m^3$, the output list is within $e^{-\Omega(\kappa)}$ in total
variation of the following experiment. Choose a random length and
then draw that many independent samples from $D_{J,b}$.
If $b>\sqrt2\,\eta_{1/2}(J)$, the ideal length is $2^{m/2}$
up to integer rounding. In particular, even outside the promise the
ideal length is independent of the sample sequence. The time bound
$2^{m/2+\operatorname{polylog}(\kappa)+o(m)}$ is $2^{m/2+o(m)}$
up to polynomial input factors. Concatenate two
independent calls and keep at most $\lceil2^{m/2}\rceil$ entries
to remove any rounding ambiguity. The strict inequality on the
width is equivalent to the dual mass condition in the lemma.

\paragraph{Filtering a batch.}
Put $J=F\Z^m$ and $H=\rho_{\sqrt2/b}(J^*)$. A computable upper bound is
\[
 H\le \rho_{\sqrt2\norm F_F/b}(\Z^m)
 \le (1+\sqrt2\norm F_F/b)^m ,
 \qquad \norm F_F^2=\tr(F\T F).
\]
Indeed $\norm{F^{-\mathsf T}z}\ge\norm z/\norm F_F$ and on each
coordinate the positive half of the sum away from zero is at most
the corresponding integral. Round $\sqrt2\norm F_F/b$ up to an
integer for the algorithm. Sweep powers of two $R$ starting at $2$
through the first power at least sixteen times this upper bound.
There are polynomially many levels in the input length.
At each level draw a prime $p\in[R,2R)$ and a fresh random
$\Gamma\supseteq J$ of index $p$ as in~\eqref{primebound}.
Use rejection until success for the prime and the finite-field
choices. This takes polynomial expected time and bounded polynomial
space. Run the batch procedure on $\Gamma$ at width $b$ and return
the first sample belonging to $J$, testing membership by $F^{-1}$.

Consider first the ideal batches. For each fixed $\Gamma$ and
length, conditioning a draw on membership in $J$ gives exactly
$D_{J,b}$. The first accepted draw has the same law whenever a
hit occurs. This holds for every attempted level, so stopping at
the first successful level introduces no bias.

At the first $R\ge16H$ we have $16H\le p<64H$.
By~\eqref{primebound} the expected nonzero dual mass of $\Gamma$ at
width $\sqrt2/b$ is at most $1/8$. Thus with probability at least
$3/4$ we have $\rho_{\sqrt2/b}(\Gamma^*)<3/2$ and a full ideal batch.
On this event Poisson summation gives
\[
 \frac{\rho_b(\Gamma)}{\rho_b(J)}
 =p\,\frac{\rho_{1/b}(\Gamma^*)}{\rho_{1/b}(J^*)}
 \le 96\,\frac{H}{\rho_{1/b}(J^*)}
 =96\cdot 2^{m/2}\frac{\rho_{b/\sqrt2}(J)}{\rho_b(J)}
 \le 96\cdot 2^{m/2}.
\]
The conditional probability of a hit is at least $1-e^{-1/96}$.
Consequently $m^3$ independent sweeps suffice, returning zero if
they all fail. Coupling each real batch to the ideal one increases
the error to at most $\operatorname{poly}(e,m)e^{-\Omega(m^3)}$
for input length $e$. For a uniform error bound run this single-sample procedure
in rank $m'=m+\lceil\log_2(e+1)\rceil$ on $J\oplus\Z^{m'-m}$ with
$m'$ in place of $m$ throughout. Projection recovers the desired
marginal by independence. The extra rank costs a polynomial input
factor and absorbs the polynomial prefactor in the error.

\paragraph{Bit implementation of the batch theorem.}
We give details to specify the precision and space needed here.
Use the tower of~\cite[Theorem~5.11]{ADRS} with the deterministic
basis reduction option of~\cite[Sect.~2.5]{ADRS}. For Schnorr's
algorithm~\cite{Schnorr} choose block size
$r=\lfloor m/\log^2m\rfloor$ for sufficiently large $m$.
Its cost is $2^{O(r\log r)}=2^{o(m)}$ up to polynomial input factors.
Use $\ell=\Theta(\log^5m)$ tower steps of index $2^a$ with
$a=m/2+\Theta(m/\log m)$ integral. The initial list size
$2^a(C\kappa^4)^{\ell+1}$ is still $2^{m/2+o(m)}$.

Let $J_0$ be the initial lattice and $b_0=2^{-\ell/2}b$.
Return an empty list if any Gram--Schmidt length of the reduced
basis of $J_0$ exceeds $b_0/m^2$. This is permitted off the promise.
On the promise, $J_0\supseteq 2^{-\lfloor\ell a/m\rfloor}J$ gives
\[
 \frac{b_0}{\eta_{3/4}(J_0)}
 \ge 2^{\lfloor\ell a/m\rfloor-\ell/2}
 \frac{b}{\eta_{1/2}(J)}
 \ge 2^{\Omega(\log^4m)} .
\]
Apply the first-vector guarantee successively in the orthogonal
quotients, taking primitive vectors and size-reducing their lifts.
Every nonzero quotient contains a nonzero vector of length at most
the last successive minimum $\lambda_m(J_0)$, by projecting $m$
independent vectors. Thus each Gram--Schmidt length is at most
$r^{O(m/r)}\lambda_m(J_0)$. The proof of
\cite[Lemma~2.8]{ADRS} gives
$\lambda_m(J_0)\le500\sqrt m\,\eta_{.99}(J_0)$.
Thus the test passes for all sufficiently large $m$.

When the test passes, sample the basis coefficients in reverse order
by randomized nearest plane. Each scalar Gaussian has center $c$
determined by the later coefficients and width $w\ge m^2$. Poisson
summation gives
\[
 \sum_{j\in\Z}e^{-\pi(j-c)^2/w^2}
 =w\left(1+2\sum_{k\ge1}e^{-\pi w^2k^2}\cos(2\pi kc)\right)
 =w(1+O(e^{-\pi m^4}))
\]
uniformly in $c$. The product of the unnormalized weights is the
desired lattice weight by orthogonality. The product of the
normalizers therefore changes the distribution by $e^{-\Omega(m^4)}$
in total variation. Propose a uniform integer with $|j-c|\le m^2w$
and accept with a dyadic approximation in $[0,1]$ to
$e^{-\pi(j-c)^2/w^2}$ of absolute error at most $2^{-m^4}$.
The exponent lies in $[-\pi m^4,0]$, so polynomial precision suffices. The omitted tail and rounding error are
$e^{-\Omega(m^4)}$ after normalization. The acceptance probability
is $\Omega(m^{-2})$, so $m^6$ trials suffice with the same error.
Centers and squared widths are rational. The interval endpoints
can be rounded using integer square roots. Tower indices have polynomial bit length.
The size-reduced lifts have length at most
$\sqrt m\,r^{O(m/r)}\lambda_m(J_0)$, so their coordinates in the
original basis have polynomial bit length. Complete each primitive
prefix afresh by Hermite normal form. Determinant bounds for rational
Gram--Schmidt and the coefficient cutoffs then give polynomial-bit
sample coordinates. Subsequent combinations add or halve these coordinates
only polynomially many times along a path.

Finally, in the list routines of~\cite[Proposition~3.1
and Theorems~3.3 and~5.4]{ADRS}, generate a Poisson variable of
positive mean $\lambda$ as a sum of $\lceil\lambda\rceil$ independent
Poisson variables of mean $u=\lambda/\lceil\lambda\rceil$.
Truncate each small law at $m^4$ using rational weights $u^j/j!$.
Its discarded tail is $e^{-\Omega(m^4)}$. For a list of size $M$
the doubling procedure can stop with failure before the first mean
above $2(M+m^4)$, since such a draw fits in the list with probability
at most $e^{-\Omega(m^4)}$ by the Poisson lower tail bound.
The earlier means sum to $O(M+m^4)$ by geometric growth.
The other passes use total mean at most the input list size per pass. Rational choices, including the truncated
coin procedure in Claim~5.2 of the same reference, use polynomial-bit
integers and uniform rejection from the next power of two. Allowing
$m^4$ attempts for each such choice adds error $e^{-\Omega(m^4)}$
per choice. A union bound over $2^{O(m)}$ elementary random choices
preserves the batch error $e^{-\Omega(m^3)}$. These caps bound the
storage on every run, including calls below smoothing.\qed

\end{document}